\documentclass[11pt,reqno]{amsart}

\usepackage[numbers]{natbib}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{hyperref}
\usepackage[margin=1.03in,headheight=14pt]{geometry}

\hypersetup{
    pdftitle={The Sharp Exponent for Fooling Gaussian Polynomial Thresholds},
    pdfauthor={Ren Asagiri and Bo Chen},
    hidelinks
}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator*{\E}{{\mathbb{E}}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\op}{op}

\title[Fooling Gaussian Polynomial Thresholds]{The Sharp Exponent for Fooling\\Gaussian Polynomial Thresholds}
\author[]{Ren Asagiri}
\author[]{Bo Chen}
\makeatletter
\renewcommand{\@setauthors}{\begingroup
  \trivlist
  \centering\normalfont\normalsize
  \@topsep26\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \makebox[12em]{\scshape Ren Asagiri}\hspace{2em}\makebox[12em]{\scshape Bo Chen}\\
  \makebox[12em]{\footnotesize Stanford University}\hspace{2em}\makebox[12em]{\footnotesize University of Hong Kong}
  \endtrivlist
  \endgroup
}
\makeatother
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
We prove that $O_d(\varepsilon^{-2})$-wise independence suffices to
$\varepsilon$-fool Gaussian polynomial thresholds of any fixed
degree $d$, which together with the $\Omega(\varepsilon^{-2})$ lower
bound gives the sharp order $\Theta_d(\varepsilon^{-2})$. This
improves Kane's bound
$O_d(\varepsilon^{-2^{O(d)}})$ and settles the quadratic case for
arbitrary rank and spectrum. We also prove the upper bound
$O(d^2/\varepsilon^2)$ with an absolute constant for
$1\le d\le\varepsilon^{-\alpha}$ whenever $0<\alpha<2/3$ is fixed and
$\varepsilon$ is sufficiently small, matching the conjectured order
$\Theta(d^2/\varepsilon^2)$.

More generally, let $\mu$ be a probability measure on $\R^n$ matching
standard Gaussian measure $\gamma$ through degree $2M$. For a
polynomial $P$ of degree $d\ge1$, put $D=\log(ed)$. We prove
\[
  \bigl|\mu\{P\ge0\}-\gamma\{P\ge0\}\bigr|
  \le C\,\frac{dD}{\sqrt{M\log(eD)}} .
\]
For $M\ge C_0d^5D^{480}$ this improves to $Cd/\sqrt M$, which is sharp
up to constants even in dimension one. The same bounds hold for the
squared $L^2(\mu)$ error of the degree-$M$ Gaussian Hermite projection
of $\sgn P$, with arbitrary measurable values in $[-1,1]$ on $\{P=0\}$.
If the degree-$M$ orthonormal Hermite Gram matrix of $\mu$ lies
within $\xi\le1/2$ of the identity in operator norm, these estimates
persist with an additive $O(\xi)$ term.

We control the discrepancy and squared error via a self-adjoint
operator on Gaussian space. At intermediate orders we use finite
propagation of Gaussian waves. At high orders we combine tangential
estimates on complex level curves with transport in the normal
direction.

\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $k(d,\varepsilon)$ be the least $k$ for which
\[
 \big|\Pr[P(X)\ge0]-\Pr[P(G)\ge0]\big|\le\varepsilon
\]
whenever $P$ is a real polynomial of degree at most $d$,
$G\sim\gamma=\mathcal N(0,I_n)$, and $X$ has $k$-wise independent
standard Gaussian coordinates, in any dimension $n$.

Kane~\cite[Theorem~1 and Section~10]{Kane} proved that
$k(d,\varepsilon)=O_d(\varepsilon^{-2^{O(d)}})$ and asked whether
the exponent of $1/\varepsilon$ could be polynomial in $d$.
We prove that $k(d,\varepsilon)=O_d(\varepsilon^{-2})$ for every fixed
$d$, which together with the $\Omega(\varepsilon^{-2})$ lower bound
shows that the optimal exponent is two. This resolves the fixed-degree
case of the problem recorded by O'Donnell~\cite[p.~9]{Open}, and in
particular closes the gap from the $O(\varepsilon^{-8})$ upper bound of
Diakonikolas, Kane and Nelson~\cite{DKN} down to
$\Theta(\varepsilon^{-2})$ for quadratic thresholds (see also
Shmalo~\cite[Open problem~1]{Shmalo}).

Kane suggested the stronger estimate $k(d,\varepsilon)=\Theta(d^2/\varepsilon^2)$
with absolute constants. With $D=\log(ed)$, we prove
\[
 k(d,\varepsilon)\lesssim\frac{d^2D^2}{\varepsilon^2\log(eD)}
 \qquad (d\ge1,\ 0<\varepsilon<1)
\]
and $k(d,\varepsilon)\lesssim d^2/\varepsilon^2$ when
$\varepsilon d^{3/2}D^{240}\le c$ for an absolute constant $c>0$.
Combined with the lower bound $\Omega(d^2/\varepsilon^2)$ of
Shmalo~\cite{Shmalo}, this yields the conjectured order
$\Theta(d^2/\varepsilon^2)$ in that regime. In particular, for any fixed
$0<\alpha<2/3$ and all sufficiently small $\varepsilon$, the sharp bound
holds uniformly up to degree $\varepsilon^{-\alpha}$.

\subsection{Moment comparison and a common approximant}

Every monomial of degree at most $k$ involves at most $k$ coordinates.
Thus $\E q(X)=\E q(G)$ for $\deg q\le k$. This identity survives
orthogonal changes of variables, even when diagonalizing a quadratic
form destroys $k$-wise independence.

Write $\rho f=\int f\,d\rho$. A Borel probability measure $\mu$ on
$\R^n$ \emph{matches $\gamma$ through degree $m$} if it has finite
moments of order $m$ and $\mu q=\gamma q$ whenever $\deg q\le m$.

We use natural logarithms. For integers $d,M\ge1$ set
\[
 D=\log(ed),\qquad h=M^{-1/2},\qquad
 B_d(M)=\min\left\{1,\frac{dD}{\sqrt{M\log(eD)}}\right\}.
\]
We use $c,C$ for positive absolute constants that may change from line
to line, and $\lesssim$ suppresses an absolute factor.

\begin{theorem}[Gaussian moment comparison]\label{thm:main}
Let $P$ be a nonconstant real polynomial on $\R^n$ of degree
$d=\deg P\ge1$. For each integer $M\ge1$ there is a polynomial
$Q=Q_{P,M}$ of degree at most $M$ with the following property.
For every $\mu$ matching $\gamma$ through degree $2M$, and every
Borel function $s\colon\R^n\to[-1,1]$ equal to $\sgn P$ off
$\{P=0\}$, put
\[
    \mathcal E_\mu(s,Q)=
         |(\mu-\gamma)s|+\gamma|s-Q|^2+\mu|s-Q|^2 .
\]
Then, for absolute constants $C,C_0$,
\begin{align}
   \mathcal E_\mu(s,Q)&\le C B_d(M) &&\text{for all }M,\label{main:all}\\
   \mathcal E_\mu(s,Q)&\le C d/\sqrt M
                 &&\text{if }M\ge C_0 d^5D^{480}.\label{main:sharp}
\end{align}
One can take $Q$ to be the smooth Hermite cutoff of $s$ defined by
\eqref{loc:cutoff}.
\end{theorem}

The cutoff is a linear spectral multiplier. Since $\gamma\{P=0\}=0$,
the same $Q$ works for all choices of $s$ on $\{P=0\}$, even when $\mu$
charges it, and ordinary Hermite projection costs at most a factor of
two. We make no attempt to optimize the exponent of $D$ in
\eqref{main:sharp}. Theorem~\ref{thm:stability} extends \eqref{main:all}
and \eqref{main:sharp} with an additive $C\xi$ error whenever the
degree-$M$ orthonormal Hermite Gram matrix of $\mu$ lies within
$\xi\le1/2$ of the identity in operator norm.

\begin{corollary}[Hermite projection and transfer of approximation error]\label{cor:projection}
Let $\eta$ denote either applicable bound in Theorem~\ref{thm:main}.
For the Gaussian orthogonal projection $R=\Pi_{\le M}^{\gamma}s$ onto
polynomials of degree at most $M$, we have
$\mathcal E_\mu(s,R)\le2\mathcal E_\mu(s,Q)\le 2\eta$.
Moreover, every polynomial $p$ of degree at most $M$ satisfies
\[
 \left|\|s-p\|_{2,\mu}-\|s-p\|_{2,\gamma}\right|\le\sqrt{2\eta}.
\]
\end{corollary}

\begin{proof}
Moment matching and orthogonality give
\[
 \|Q-R\|_{2,\mu}^2=\|Q-R\|_{2,\gamma}^2
 =\|s-Q\|_{2,\gamma}^2-\|s-R\|_{2,\gamma}^2 .
\]
The first assertion follows on substituting this identity into
$\|s-R\|_{2,\mu}^2\le2\|s-Q\|_{2,\mu}^2+2\|Q-R\|_{2,\mu}^2$.
For the second, $\|Q-p\|_{2,\mu}=\|Q-p\|_{2,\gamma}$. The reverse
triangle inequality therefore bounds the difference of the two
errors by $\|s-Q\|_{2,\mu}+\|s-Q\|_{2,\gamma}\le\sqrt{2\eta}$.
\end{proof}

\begin{corollary}[Mass on a polynomial zero set]\label{cor:zeros}
With $\eta$ as in Corollary~\ref{cor:projection}, we have $\mu\{P=0\}\le\eta$.
Both strict and weak threshold probabilities differ from their Gaussian
values by at most $\eta/2$.
\end{corollary}

\begin{proof}
Choose $s$ to be $+1$ or $-1$ on the zero set. Subtracting the two
signed discrepancies gives $2\mu\{P=0\}$. Each discrepancy is twice
the corresponding probability difference.
\end{proof}

\subsection{Independence and pointwise approximation}

\begin{corollary}[Bounded independence]\label{cor:independence}
For $d\ge1$ and $0<\varepsilon<1$,
\[
  k(d,\varepsilon)\lesssim
   \min\left\{
    \frac{d^2D^2}{\varepsilon^2\log(eD)},\
    \max\left\{d^5D^{480},\frac{d^2}{\varepsilon^2}\right\}
    \right\}.
\]
In particular, $k(2,\varepsilon)=O(\varepsilon^{-2})$ and
$k(d,\varepsilon)=O_d(\varepsilon^{-2})$ for each fixed $d$.
Moreover, with an absolute implicit constant,
$k(d,\varepsilon)\lesssim d^2/\varepsilon^2$ for
$0<\varepsilon\le c d^{-3/2}D^{-240}$.
\end{corollary}

\begin{proof}
Take $M=\lfloor k/2\rfloor$ and $s=2\,\mathbf{1}_{\{P\ge0\}}-1$
in Theorem~\ref{thm:main}. The discrepancy in expectation is twice
that in probability. Both degree bounds increase with $d$, and
constant polynomials have zero discrepancy. Rounding changes only
the absolute constant.
\end{proof}

\begin{corollary}[Bounded independence for growing degrees]\label{cor:growing}
Fix $0<\alpha<2/3$. For all sufficiently small $\varepsilon>0$ depending
on $\alpha$, uniformly in integers $1\le d\le\varepsilon^{-\alpha}$,
\[
 k(d,\varepsilon)\lesssim d^2/\varepsilon^2
\]
with an absolute implicit constant.
\end{corollary}

\begin{proof}
The condition in Corollary~\ref{cor:independence} holds throughout
this range since
\[
 \varepsilon d^{3/2}D^{240}
 \le\varepsilon^{1-3\alpha/2}(1+\alpha\log(1/\varepsilon))^{240}
 \longrightarrow0 .
\]
\end{proof}

These upper bounds match known lower bounds up to constants. In the
moment problem, for any fixed degree $d\ge1$, the classical
$(M+1)$-point Gauss--Hermite quadrature rule on $\R$ matches $2M+1$
Gaussian moments and places mass $\Theta(M^{-1/2})$ at a node closest
to the origin, giving discrepancy $\Omega(M^{-1/2})$ already for a
linear threshold (and hence requiring $\Omega(\varepsilon^{-2})$
matching moments). For growing degrees in the moment problem, the order
$d/\sqrt M$ in \eqref{main:sharp} is already necessary on the line:
among laws matching $2M$ Gaussian moments and thresholds of degree at
most $d=o(\sqrt M)$, the largest possible discrepancy for a closed
threshold event is
$(\sqrt{\pi/8}+o(1))d/\sqrt M$~\cite[Theorem~6.1]{Shmalo}.

For $k$-wise Gaussian independence, Shmalo~\cite[Theorem~5.1]{Shmalo}
proved that for any $d=d(\varepsilon)\ge1$,
\[
   \liminf_{\varepsilon\downarrow0}
      \frac{\varepsilon^2 k(d,\varepsilon)}{d^2}\ \ge\ \frac{\pi}{4}.
\]
A sequence of exceptions to a uniform lower bound for small
$\varepsilon$ would supply a choice of $d(\varepsilon)$ contradicting
this inequality. Combining this lower bound with
Corollaries~\ref{cor:independence} and~\ref{cor:growing} yields
$k(2,\varepsilon)=\Theta(\varepsilon^{-2})$ and
$k(d,\varepsilon)=\Theta_d(\varepsilon^{-2})$ for each fixed $d$
as $\varepsilon\downarrow0$, as well as
$k(d,\varepsilon)=\Theta(d^2/\varepsilon^2)$ with absolute implicit
constants for $0<\varepsilon\le c d^{-3/2}D^{-240}$ (for a sufficiently
small absolute constant $c>0$), and in particular uniformly for
$1\le d\le\varepsilon^{-\alpha}$ for any fixed $0<\alpha<2/3$ and all
sufficiently small $\varepsilon$.

Applying moment duality to the same $Q$ for every matching law
gives pointwise bounds (Section~\ref{sec:assembly}).

\begin{corollary}[Pointwise polynomial bounds]\label{cor:pointwise}
With the notation of Theorem~\ref{thm:main}, let $\eta$ be either
applicable right-hand side of \eqref{main:all} or \eqref{main:sharp}.
There are polynomials $p_-,p_+,W$ of degree at most $2M$ such that,
simultaneously for all allowed choices of $s$,
\[
 p_-\le s\le p_+,\qquad |s-Q|^2\le W
              \qquad\text{on }\R^n,
 \qquad \gamma(p_+-p_-)\le2\eta,\quad \gamma W\le\eta .
\]
\end{corollary}

\section{Technical overview}\label{sec:overview}

The Hermite cutoff in Theorem~\ref{thm:fixed} suffices for the
fixed-degree result. We sharpen the dependence on $d$ by estimating
the same operator near the zero set of $P$ at two different scales.
\[
\begin{array}{lll}
 \text{Argument} & \text{Range} & \text{Error up to an absolute factor}\\[2pt]
 \text{Hermite localization (\S\ref{sec:localization})}
   & \text{all }M & dD/\sqrt M\\
 \text{Gaussian waves (\S\ref{sec:slopes})}
   & C d^2\le M,\ \log M\le D^4 & dD/\sqrt{M\log(eD)}\\
 \text{Normal transport (\S\S\ref{sec:jets}--\ref{sec:transport})}
   & M\ge C_0 d^5D^{480} & d/\sqrt M
\end{array}
\]
For large $d$ the last two ranges overlap. For bounded $d$ the first
estimate already gives both rates up to absolute constants.
Section~\ref{sec:assembly} combines them, derives the pointwise bounds,
and extends the comparison to approximate Gaussian moments.

\subsection{A self-adjoint comparison on Gaussian space}

A law with the right moments may charge the zero set of $P$.
For example,
\[
 \mu=\tfrac23\delta_0+\tfrac16\delta_{-\sqrt3}+\tfrac16\delta_{\sqrt3}
\]
matches the first five Gaussian moments, yet $\mu\{x\ge0\}=5/6$
and $\mu\{x>0\}=1/6$.

For $\deg Q\le M$, moment matching determines the last term in
\[
 \mu|s-Q|^2=\mu(s^2)-2\mu(sQ)+\mu(Q^2),
\]
but gives no formula for $\mu(sQ)$. Even a squared error of at most
$\eta$ under each law gives only $|(\mu-\gamma)s|\le2\sqrt\eta$
by Cauchy--Schwarz. At $\eta\asymp M^{-1/2}$ this would
require $M\asymp\varepsilon^{-4}$. For the discrepancy, the first
commutator already recovers the fixed-degree exponent two in the proof
of Theorem~\ref{thm:fixed}. Self-adjoint pairing below yields an
$O(\eta)$ discrepancy and preserves the finer dependence on $d$ in
Section~\ref{sec:assembly}.

Let $L=x\cdot\nabla-\Delta$ be the nonnegative Ornstein--Uhlenbeck
operator. We take $Q=\chi_*(L)s$ for a smooth cutoff $\chi_*$.
Write $K_\rho\colon L^2(\rho)\to L^2(\gamma)$ for integration against
its Hermite kernel, with $\rho=\mu$ or $\gamma$. For both choices,
$K_\rho^*f$ is the same low-degree polynomial evaluated under $\rho$.
Moment matching identifies the squared norms of this polynomial
under the two laws. Since $0\le\chi_*\le1$, both operators are
contractions and $K_\mu K_\mu^*=K_\gamma K_\gamma^*$.

Insert multiplication by $s$, denoted by $M_s$, between the two
factors. For $D_\rho=K_\rho M_s-M_sK_\rho$ the preceding identity gives
\[
 S=K_\mu M_sK_\mu^*-K_\gamma M_sK_\gamma^*
   =D_\mu K_\mu^*-D_\gamma K_\gamma^* .
\]
The kernel of $D_\rho$ is the Hermite kernel multiplied by
$s(y)-s(x)$. The identities
\[
 D_\rho^*1=s-Q,\qquad \langle1,S1\rangle_\gamma=(\mu-\gamma)s
\]
reduce both the approximation error and the discrepancy to estimates
for this kernel.

Suppose $\|\mathbf{1}_{E_i}D_\rho\|\le b_i$ for both choices of
$\rho$, where $\gamma(E_i)=m_i$. Since $S$ is self-adjoint, we can
apply the better of the two bounds at the endpoints, giving
\[
 |\langle\mathbf{1}_{E_i},S\mathbf{1}_{E_j}\rangle_\gamma|
    \le 2\min\{b_i,b_j\}\sqrt{m_i m_j}.
\]
If the norm is $O(1)$ on a set of measure $\eta$ and $O(\eta)$
elsewhere, the exceptional set paired with itself contributes
$O(\eta)$ and each mixed term contributes $O(\eta^{3/2})$.
Thus the discrepancy is $O(\eta)$. Equation~\eqref{asm:aggregate}
sums the same estimate over all scales.

\subsection{Localization by a normalized polynomial jet}

To bound the part of the kernel that crosses the threshold, we
compare $P(x)$ with its derivatives at scale $H=C_*Dh$. We collect
them in the array
\[
 \mathcal J_H=(H^{j+2l}\nabla^jL^lP)_{0\le j\le d,\ 0\le l\le2d},
 \qquad a_*=\frac{P}{|\mathcal J_H|}.
\]
Where the other entries are small compared with $P$, the first
normalized entry $a_*$ is close to the sign. Relative derivative
estimates give $\gamma(1-a_*^2)\lesssim dDh$. The commutator with
$a_*^2$ is the sum of the first commutator with $a_*$ multiplied on the
left and on the right by $a_*$. Since $|a_*|\le1$, the first commutator
bound transfers this mass estimate to the matching law. A second
commutator confines the more precise comparison to $E=\{|a_*|\le1/2\}$,
of measure $O(dDh)$. The error outside $E$ is already small enough for
the sharp bound.

We need to estimate commutators of the cutoff with polynomials of
different degrees.
Multiplication by a polynomial of degree $m$ maps Hermite level $i$
into levels from $i-m$ to $i+m$. Newton interpolation on these levels
therefore gives an exact expansion through order $2m$. Its first
terms determine the final rate, while its higher terms require
derivative bounds up to order $32d^2$.

To keep the low orders independent of $D$, we first smooth on four
intervals of fixed radius, then use intervals of radii $c/(jD)$ for
$5\le j\le32d^2$. Their total radius is bounded by $4c$ since
$\sum_{j=5}^{32d^2}1/j\le4D$. Differentiating one factor at a time
gives
\[
 \frac{\|\chi_*^{(j)}\|_\infty}{j!}
 \le (C/M)^jD^{(j-4)_+}.
\]
The first four orders have no logarithmic factor. At larger orders
the normalization at scale $H$ absorbs the powers of $D$.

\subsection{Intermediate orders and finite propagation}

The cutoff can transfer appreciable mass across the threshold
only on a small part of $E$. To identify it, we study $P$ on balls
of radius $\ell\asymp Dh/\sqrt{\log D}$ for sufficiently large $d$
(Section~\ref{sec:slopes}). Even on a ball where the sign is constant,
$|P|$ can grow rapidly. We estimate $\log|P|$ from above by affine functions at successive
scales. A logarithmic mean inequality controls the variation of their
slopes. Removing the linear trend leaves a ratio that admits a
low-degree polynomial correction.

Finite propagation connects this local information to the spectral
cutoff. A wave at time $t$ only couples points at distance at most
$|t|$. Short times thus use the growth bound on the ball, and the
frequency cutoff controls the remaining times. The correction must
fit within the polynomial degree available for moment matching.
Proposition~\ref{prop:waves} carries this out for $\log M\le D^4$.
Outside a set of Gaussian measure $O(d\ell)$, the localized operator
norm is $O(D^{-1/4})$. In the pairing above this makes the contribution
of the remaining $O(dDh)$ mass small enough.

\subsection{High orders and one direction of rapid variation}

For the sharp bound the exceptional measure must be $O(dh)$. At this
scale one direction can still have large derivatives. In
Section~\ref{sec:jets} we select a scalar coordinate $\Phi$ from a
random projection of a normalized jet. On the relevant set the
normal $e=\nabla\Phi/|\nabla\Phi|$ identifies the direction we need
to treat separately. The tangential projection is $\Pi=I-ee^\top$.
At normal scale $b=C_1Th$, the tangential estimates allow the larger
scale $ab$, where $a=D^{12}$. For each $T$ the excluded part of $E$
has measure $O(Tdh)$.

\paragraph{Intersection counts on level curves.}
Differentiating the moving projection repeatedly introduces rational
coefficients whose degrees grow with the order of differentiation.
To avoid this loss, we restrict $P$ to two Gaussian rotations and
continue the angles into a complex bidisk (Section~\ref{sec:tangent}). The level set of $\Phi$ through a good center
is locally a complex graph. On this graph Jensen's formula compares
the zero measure for the projected derivatives with that of a fixed
polynomial jet. The latter involves no moving direction.
In exponential coordinates the two polynomial equations have degrees
at most $8d$ and $4d$ after clearing negative powers. B\'ezout's theorem
bounds the isolated intersections by $32d^2$. Integration over the
levels gives the required tangential derivative estimates.

\paragraph{Removing the normal derivative.}
For fixed $x$ we evaluate $P$ at
\[
 y+h e(x)(v-t_x(y)),\qquad h\nabla_y t_x(x)=e(x).
\]
With $v$ fixed the differential at $x$ is $\Pi$. The chain rule
replaces the normal derivatives by tangential ones and by the
modified operator $L+\partial_e^2$, up to controlled errors.
Setting $v=t_x(y)$ restores $P(y)$, but doing so before differentiation
would undo the gain. Section~\ref{sec:transport} first estimates the
kernels at the $4d+1$ points $v=16T\xi$ with $\xi^{4d+1}=1$.
Discrete Fourier inversion recovers the coefficients in $v/(16T)$.
After cutting off to a region where $|t_x(y)|\le4T$ at cost
$O(T^{-4})$, Schur multipliers implement the substitution $v=t_x(y)$
with geometric decay. The resulting norm bound is $O(T^{-4})$ outside the
exceptional set of measure $O(Tdh)$. Summing over dyadic $T$ in
\eqref{asm:aggregate} gives $O(dh)$.

\section{Related Work}\label{sec:related}

Even on the line, finitely supported laws can match arbitrarily many
Gaussian moments. Table~\ref{tab:models} distinguishes the hypotheses
used in the comparison theorems below.

\begin{table}[ht]
\caption{Input models for Gaussian threshold comparison. Exact low-order
marginals imply exact moments of the same order.}
\label{tab:models}
\centering\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Model & Hypothesis & Examples\\
\midrule
Gaussian independence & Exact product marginals on $\le k$ coordinates
 & \cite{DKN,Kane,Open}\\
Exact moments & All mixed moments through degree $k$
 & \cite{Shmalo}, Theorem~\ref{thm:main}\\
Approximate moments & Moment or Hermite Gram tolerances
 & \cite{GKK,STW}, Theorem~\ref{thm:stability}\\
Independent blocks & Sum of independent vectors with limited & \cite{OST,YZ}\\
 & independence within each vector & \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Bounded independence.}
Gopalan, O'Donnell, Wu and Zuckerman~\cite{GOWZ} studied functions
of halfspaces under product measures, including Gaussian measures.
In the expanded version
of~\cite{DKN}, Diakonikolas, Kane and Nelson proved that
$O(\varepsilon^{-2})$-wise independence suffices for a single Gaussian
halfspace (Theorem~6.2) and that $O(\varepsilon^{-8})$ suffices for
an arbitrary quadratic inequality (Theorem~H.2 applied to two identical
inequalities).
Kane~\cite[Theorem~1]{Kane} proved the dimension-free bound
$k(d,\varepsilon)=O_d(\varepsilon^{-2^{O(d)}})$ for every fixed degree.

In a recent concurrent, unrefereed online manuscript,
Kolin~\cite[Theorem~1]{Huang} reports sandwiching polynomials of
degree $O(\varepsilon^{-2}\log^8(4/\varepsilon))$ with Gaussian mean
gap at most $\varepsilon$ for an arbitrary quadratic inequality.
Shmalo's recent preprint~\cite[Open problem~1]{Shmalo} asks whether
$k(2,\varepsilon)=O(\varepsilon^{-2})$ and whether
$k(d,\varepsilon)=O(d^2/\varepsilon^2)$ in general.
Corollaries~\ref{cor:independence} and~\ref{cor:pointwise} settle the
quadratic case in both formulations and match $O(d^2/\varepsilon^2)$ up
to $O(D^2/\log(eD))$, or up to an absolute constant in the
high-precision range of Corollary~\ref{cor:independence}.

\paragraph{Moment matching and extremal laws.}
Shmalo~\cite[Theorems~2.4 and~2.5]{Shmalo} proved that the worst
closed-event discrepancy over all dimensions is the same under
$k$-wise Gaussian independence and under matching moments through
degree $k$. He also showed that the worst errors at orders $2m$
and $2m+1$ coincide. His one-dimensional asymptotic gives the lower bound in
Section~\ref{sec:intro}. Theorem~\ref{thm:main} also bounds the
squared error of a single polynomial under every matching law.

For events determined by $r$ halfspaces, the recent preprint of Cao
and Xiao~\cite[Theorem~1.1]{CX}, combined with~\cite{Shmalo}, gives
an $O(r/\sqrt M)$ discrepancy bound. Such methods are restricted to
combinations of linear functions and do not apply to general
nonlinear polynomial thresholds, such as quadratic forms of arbitrary
rank.

\paragraph{Sandwiching and learning.}
Bazzi~\cite{Bazzi} used linear programming duality to relate
bounded independence to one-sided polynomial approximation on
the cube. Gollakota, Klivans and Kothari~\cite{GKK} developed a
moment-matching approach to testable learning, including a duality
for approximate moments. Such dualities are closely related to
optimization over laws with specified moments~\cite{BP}.
Slot, Tiegel and Wiedmer~\cite[Proposition~12]{STW} showed that
approximate matching of mixed moments through degree
$C_d\varepsilon^{-4d\cdot7^d}$ fools degree-$d$ Gaussian polynomial
thresholds. Theorem~\ref{thm:stability} gives a dimension-free
sufficient condition in terms of the degree-$M$ orthonormal Hermite Gram matrix
$G_\mu$, preserving the bounds of Theorem~\ref{thm:main} up to an
additive $O(\xi)$ whenever $\|G_\mu-I\|_{\op}\le\xi\le1/2$.

Klivans, Stavropoulos and Vasilyan~\cite[Theorem~8 and Lemma~33]{KSV}
gave $L^p$ sandwiching bounds for concepts of low intrinsic dimension.
For a degree-$d$ threshold on $r$ linear coordinates, their Gaussian
$L^1$ bound has degree $\widetilde O(d^6r^5\varepsilon^{-4})$.
Corollary~\ref{cor:pointwise} removes the dependence on intrinsic
dimension and reduces the Gaussian $L^1$ sandwiching degree to
$O(d^2D^2/(\varepsilon^2\log(eD)))$, and to $O(d^2/\varepsilon^2)$ in
the range of Corollary~\ref{cor:growing}. It also provides a
degree-$2M$ polynomial majorant controlling the squared error
$|s-Q|^2$ of the fixed spectral cutoff $Q$.

\paragraph{The Gaussian side of the comparison.}
For the Gaussian term $\gamma|s-Q|^2$ alone, Kane's noise sensitivity
theorem~\cite[Theorem~1]{KaneNoise} yields the bound $O(d/\sqrt M)$
for every $M$. Theorem~\ref{thm:main} provides a unified,
self-contained proof covering both sides of the comparison; the main
work lies in establishing the estimates for $|(\mu-\gamma)s|$ and
$\mu|s-Q|^2$ under the matching measure $\mu$, including when $\mu$
charges the zero set $\{P=0\}$.

\paragraph{Local estimates and independent blocks.}
Kane~\cite{KanePRG} used the size of a polynomial relative to its
derivatives to analyze a Gaussian pseudorandom generator.
O'Donnell, Servedio and Tan~\cite[Theorem~5 of the revised version]{OST}
proved a comparison theorem for a normalized sum of independent
vectors, each having bounded independence among its Gaussian
coordinates. Yao and Zhao~\cite[Theorem~16 and \S3.3]{YZ} extended this approach
to functions of several thresholds. Independence between the
summands allows replacement of one vector at a time. Here we compare
one matching law directly to the Gaussian by placing the two outer
variables of the operator in Gaussian space.

Our proof uses finite propagation for the Ornstein--Uhlenbeck wave
equation~\cite{Wave} at intermediate orders and Gaussian rotations with
algebraic intersection counts at high orders. While
Kane~\cite[Lemma~7]{KaneJac} combines a Jacobian integral with
B\'ezout's theorem on spherical restrictions, Section~\ref{sec:tangent}
counts intersections on local complex level curves.

\section{The fixed-degree theorem}\label{sec:localization}

The following dimension-free estimate gives the optimal dependence on
the accuracy for every fixed degree.

\begin{theorem}[Moment comparison by a Hermite cutoff]\label{thm:fixed}
Let $P$ be a nonconstant real polynomial of degree $d$ on $\R^n$ and
let $M\ge1$ be an integer. The smooth Hermite cutoff
$Q=\chi_*(L)s$ defined in \eqref{loc:cutoff} has degree less than $M/2$
and satisfies
\[
 |(\mu-\gamma)s|+\gamma|s-Q|^2+\mu|s-Q|^2
 \le C\min\left\{1,\frac{d\log(ed)}{\sqrt M}\right\}
\]
with an absolute constant $C$. The same $Q$ works for every law $\mu$
matching $\gamma$ through degree $2M$ and every Borel function
$s\colon\R^n\to[-1,1]$ equal to $\sgn P$ off $\{P=0\}$.
\end{theorem}

\begin{corollary}[Independence for fixed degrees]\label{cor:fixed}
For $d\ge1$ and $0<\varepsilon<1$, the independence order of
Corollary~\ref{cor:independence} satisfies
\[
 k(d,\varepsilon)\lesssim d^2\log^2(ed)/\varepsilon^2 .
\]
Moreover, $k(d,\varepsilon)\ge k(1,\varepsilon)\ge\frac12\varepsilon^{-2}-4$,
so $k(d,\varepsilon)=\Theta_d(\varepsilon^{-2})$ for each
fixed $d$ as $\varepsilon\downarrow0$. In particular,
$k(2,\varepsilon)=\Theta(\varepsilon^{-2})$ for quadratic thresholds
of arbitrary rank and spectrum.
\end{corollary}

\begin{proof}
Take $M=\lceil C_1 d^2\log^2(ed)/\varepsilon^2\rceil$ for a
sufficiently large absolute constant $C_1$ and apply
Theorem~\ref{thm:fixed} to $s=2\,1_{\{P\ge0\}}-1$, as in the proof of
Corollary~\ref{cor:independence}.

For the lower bound, $k(d,\varepsilon)\ge k(1,\varepsilon)\ge\frac12\varepsilon^{-2}-4$
is trivial for $\varepsilon\ge1/2$, so assume $0<\varepsilon<1/2$.
Since a point mass at $0$ gives discrepancy $1/2>\varepsilon$ for
$P(x)=x_1$, we have $k=k(1,\varepsilon)\ge1$. Let $m=2r+1$ be the least
odd integer with $2m-1\ge k$, so $k\ge2m-4$. We show that for every
$\eta>0$ there exist a dimension $n$, an affine functional $P$ on $\R^n$,
and a random vector $X$ with $k$-wise independent standard Gaussian
coordinates such that
\[
 \Pr[P(X)\ge0]-\Pr[P(G)\ge0]\ge\frac{1}{2\sqrt m}-\eta .
\]
Letting $\eta\downarrow0$ then gives $\varepsilon\ge(2\sqrt m)^{-1}$,
whence $m\ge\frac14\varepsilon^{-2}$ and
$k(d,\varepsilon)\ge k\ge2m-4\ge\frac12\varepsilon^{-2}-4$.

Let $\gamma_1$ be the standard Gaussian law on $\R$, and let
$(H_j)_{j\ge0}$ be its orthonormal Hermite polynomials, defined by
$\sum_{j=0}^\infty H_j(t)u^j/\sqrt{j!}=e^{ut-u^2/2}$. Let $\nu$ be the
$m$-point Gauss--Hermite quadrature for $\gamma_1$: its nodes are the
$m$ simple real roots of $H_m$, its weights are positive, and
$\nu(p)=\gamma_1(p)$ whenever $\deg p\le2m-1$. Since $m$ is odd and
$\gamma_1$ is even, $H_m$ is odd, so $0$ is a node (write $w_0$ for its
weight) and the nonzero nodes occur in opposite pairs with equal weights;
thus $\nu([0,\infty))=(1+w_0)/2$. The polynomial
$g(t)=H_m(t)/(tH_m'(0))$ has degree $m-1$, with $g(0)=1$ and $g=0$ at
every nonzero node. Expanding $g=\sum_{j=0}^{m-1}\beta_j H_j$ and using
quadrature exactness on $g^2$ gives
$w_0=\nu(g^2)=\gamma_1(g^2)=\sum_{j=0}^{m-1}\beta_j^2$, so
Cauchy--Schwarz yields
\[
 1=g(0)^2=\Bigl(\sum_{j=0}^{m-1}\beta_j H_j(0)\Bigr)^2
 \le w_0\sum_{j=0}^{m-1}H_j(0)^2 .
\]
Setting $t=0$ in the generating function gives $H_{2\ell+1}(0)=0$ and
$H_{2\ell}(0)^2=(2\ell)!/(4^\ell(\ell!)^2)=\prod_{j=1}^\ell(2j-1)/(2j)$.
Since $(2j-1)^2/(2j)^2<(2j-1)/(2j+1)$ for $j\ge1$, squaring telescopes
to $H_{2\ell}(0)^4\le(2\ell+1)^{-1}$, and therefore
\[
 \sum_{j=0}^{m-1}H_j(0)^2
 =\sum_{\ell=0}^r H_{2\ell}(0)^2
 \le 1+\int_0^r\frac{du}{\sqrt{2u+1}}=\sqrt m .
\]
Hence $w_0\ge m^{-1/2}$. Every univariate polynomial $p$ of degree at
most $k\le2m-1$ with $p\ge1_{[0,\infty)}$ on $\R$ thus satisfies
\[
 \gamma_1(p)=\nu(p)\ge\nu([0,\infty))\ge\frac12+\frac{1}{2\sqrt m} .
\]

To lift this bound to $k$-wise independent Gaussian coordinates, set
$\delta=\eta/3$. For an integer $q\ge2$, partition $\R$ into $q$
intervals $I_1,\ldots,I_q$ with $\gamma_1(I_a)=1/q$, and let $\rho_a$
be $\gamma_1$ conditioned on $I_a$, with mean $m_a$ and variance $v_a$.
Then $\frac1q\sum_{a=1}^q m_a=0$ and
$\sigma_q^2=\frac1q\sum_{a=1}^q m_a^2=1-\eta_q^2$, where
$\eta_q^2=\frac1q\sum_{a=1}^q v_a$. For any $T>0$, each
$I_a\subset[-T,T]$ has length at most $\sqrt{2\pi}\,e^{T^2/2}/q$, and
at most two intervals meet $\{-T,T\}$; approximating $x$ by a point of
$I_a$ on each $I_a\subset[-T,T]$ and by $0$ elsewhere shows
$\eta_q^2\le 2\pi e^{T^2}/q^2+2T^2/q+\int_{|x|>T}x^2\,d\gamma_1(x)$, so
$\eta_q\to0$ as $q\to\infty$. Fix $q$ with
$\eta_q^2\le\min(1/2,\delta^3)$, so $\sigma_q^2\ge1/2$.

For $n\ge k$, put $\Delta_n=\{c\in\Z_{\ge0}^q:\sum_{a=1}^q c_a=n\}$ and
let $C$ be the count vector of $n$ independent uniform draws
$B_1,\ldots,B_n$ from $\{1,\ldots,q\}$. Given a probability law $\pi$
on $\Delta_n$ matching all moments of $C$ through degree $k$, draw
$c\sim\pi$ and then $(A_1,\ldots,A_n)$ uniformly among strings in
$\{1,\ldots,q\}^n$ with counts $c$. For any
$(a_1,\ldots,a_k)\in\{1,\ldots,q\}^k$ with symbol multiplicities
$\alpha_1,\ldots,\alpha_q$,
\[
 \Pr[(A_1,\ldots,A_k)=(a_1,\ldots,a_k)]
 =\frac{1}{(n)_k}\,\E_\pi\Bigl[\prod_{a=1}^q(c_a)_{\alpha_a}\Bigr]
 =\frac{1}{(n)_k}\,\E\Bigl[\prod_{a=1}^q(C_a)_{\alpha_a}\Bigr]=q^{-k},
\]
where $(x)_j=\prod_{i=0}^{j-1}(x-i)$, because the product has degree $k$
in $c$. By symmetry, $(A_1,\ldots,A_n)$ is $k$-wise independent uniform
on $\{1,\ldots,q\}$. Drawing $X_i\sim\rho_{A_i}$ independently given
$A$, each $k$-tuple of coordinates of $X=(X_1,\ldots,X_n)$ is
independent with marginal $\frac1q\sum_{a=1}^q\rho_a=\gamma_1$. With
$S_A=n^{-1/2}\sum_{i=1}^n m_{A_i}$ and
$R=n^{-1/2}\sum_{i=1}^n(X_i-m_{A_i})$, conditional independence gives
$\E[R^2\mid A]=\frac1n\sum_{i=1}^n v_{A_i}$, so $\E[R^2]=\eta_q^2$.
Chebyshev's inequality therefore gives
\[
 \Pr\Bigl[n^{-1/2}\sum_{i=1}^n X_i+2\delta\ge0\Bigr]
 \ge\Pr[S_A\ge-\delta]-\frac{\eta_q^2}{\delta^2} .
\]

Since $S_A=S_c$ for $S_c=n^{-1/2}\sum_{a=1}^q m_a c_a$, let
$V_n=\max_\pi\Pr_\pi[S_c\ge-\delta]$ over laws $\pi$ on $\Delta_n$
matching $C$ through degree $k$. By finite-dimensional linear
programming duality on $\Delta_n$, there is a polynomial $P_n$ on
$\R^q$ of degree at most $k$ with $P_n(c)\ge1_{\{S_c\ge-\delta\}}$ on
$\Delta_n$ and $\E[P_n(C)]=V_n\in[0,1]$. Set
$H=\{z\in\R^q:\sum_{a=1}^q z_a=0\}$ and $u_n=(n/q,\ldots,n/q)\in\R^q$,
and define $Z_n=(C-u_n)/\sqrt{n/q}\in H$,
$L_n=\{(c-u_n)/\sqrt{n/q}:c\in\Delta_n\}$, and
$Q_n(z)=P_n(u_n+\sqrt{n/q}\,z)$ on $H$. Then
$Z_n=n^{-1/2}\sum_{i=1}^n W_i$ for independent bounded zero-mean
vectors $W_i\in H$ with $(W_i)_a=\sqrt q(1_{\{B_i=a\}}-1/q)$. For every
$u\in H$, $u\cdot W_i=\sqrt q\,u_{B_i}$ has second moment $|u|^2$, so
$Z_n$ converges in distribution to the standard Gaussian law
$\gamma_H=\mathcal N(0,I_H)$ on $H$. By Hoeffding's inequality for each
coordinate, all moments of $Z_n$ through degree $k$ converge to those
of $Z\sim\gamma_H$. Moreover, $L_n$ becomes dense in $H$: for any
$z\in H$, taking $c_a=\lfloor n/q+\sqrt{n/q}\,z_a\rfloor$ for $a<q$ and
$c_q=n-\sum_{a<q}c_a$ yields $c\in\Delta_n$ for large $n$ with
$(c-u_n)/\sqrt{n/q}\to z$.

The polynomials $Q_n$ stay bounded in the finite-dimensional space
$\mathcal P_k(H)$ of polynomials of degree at most $k$ on $H$:
otherwise, normalizing $Q_n/\|Q_n\|$ along a subsequence would yield a
nonzero polynomial $\widetilde Q\ge0$ on $H$, hence
$\widetilde Q\ge c_0>0$ on a compact ball $\overline B\subset H$,
giving $\frac{c_0}{2}\Pr[Z_n\in B]\le\E[Q_n(Z_n)]/\|Q_n\|\le\|Q_n\|^{-1}\to0$
for its open interior $B$, contradicting
$\liminf_{n\to\infty}\Pr[Z_n\in B]\ge\gamma_H(B)>0$. Passing to a
convergent subsequence $Q_{n_j}\to Q\in\mathcal P_k(H)$ realizing
$\liminf_{n\to\infty}V_n$, write $S_c=\sigma_q(e\cdot z)$ with the unit
vector $e\in H$ given by $e_a=m_a/(\sigma_q\sqrt q)$. By density of
$L_n$, we have $Q\ge0$ on $H$ and $Q(z)\ge1$ whenever
$\sigma_q(e\cdot z)>-\delta$, in particular whenever $e\cdot z\ge0$.
Moment convergence gives $\E[Q(Z)]=\liminf_{n\to\infty}V_n$. Writing
$Z=t e+Z_\perp$ with $t\sim\gamma_1$ independent of
$Z_\perp\in e^\perp\cap H$, the polynomial
$p(t)=\E_{Z_\perp}[Q(t e+Z_\perp)]$ has degree at most $k$, satisfies
$p\ge1_{[0,\infty)}$ on $\R$, and has $\gamma_1(p)=\E[Q(Z)]$. The
Gauss--Hermite bound therefore yields
$\liminf_{n\to\infty}V_n\ge\frac12+(2\sqrt m)^{-1}$.

Choosing $n$ large enough that $V_n\ge\frac12+(2\sqrt m)^{-1}-\delta$,
and taking $P(x)=n^{-1/2}\sum_{i=1}^n x_i+2\delta$ with the law of $X$
induced by an optimal $\pi$, we have
$\Pr[P(G)\ge0]=\frac12+\int_0^{2\delta}(2\pi)^{-1/2}e^{-u^2/2}\,du\le\frac12+\delta$
and $\eta_q^2/\delta^2\le\delta$, hence
\[
 \Pr[P(X)\ge0]-\Pr[P(G)\ge0]\ge\frac{1}{2\sqrt m}-3\delta=\frac{1}{2\sqrt m}-\eta .
\]
\end{proof}

Write $D=\log(ed)$ and $h=M^{-1/2}$. The proof of Theorem~\ref{thm:fixed}
uses a smooth substitute $a_*$ for the sign. We choose it so that
$|s-a_*|\le 1-a_*^2$ and show first
that $\gamma(1-a_*^2)\lesssim dDh$. To transfer this estimate to
$\mu$ we commute $a_*$ with the Hermite cutoff. A weight
$(1-a_*^2)^{1/2}$ on each side of the commutator gives the product of
two $L^2$ norms needed to retain the order $dDh$ in the mean.
A second commutator controls the part of the error integral where
the Gaussian variable lies outside $\{|a_*|\le1/2\}$.

\subsection{Relative derivative estimates}

For $\rho\in\{\gamma,\mu\}$ write $\|f\|_{2,\rho}=(\rho |f|^2)^{1/2}$.
The inner product on $L^2(\rho)$ is conjugate linear in the first argument.
All derivative tensors have ordered indices and Hilbert norms.
We use the nonnegative Ornstein--Uhlenbeck operator
$L=x\cdot\nabla-\Delta$ componentwise. Set
\[
 R_b=(b^j\nabla^jP)_{0\le j\le d},\qquad
 V_b=|R_b|,\qquad u_b=R_b/V_b,\qquad
 \theta_b^2=1-P^2/V_b^2 \quad (b>0).
\]
For $H>0$ define
\begin{equation}\label{loc:jet}
 \mathcal J_H=(H^{j+2l}\nabla^jL^lP)_{0\le j\le d,\ 0\le l\le2d},
 \qquad a_*=\frac{P}{|\mathcal J_H|},\qquad
 \theta_*^2=1-a_*^2 .
\end{equation}
We take both square roots nonnegative and use $H=C_*Dh$ unless
another scale is specified.
The constant nonzero tensor $\nabla^dP$ makes both denominators positive.

\begin{lemma}\label{lem:jet}
For every polynomial vector $F$ of degree at most $d$ and every $v>0$,
\begin{equation}\label{loc:weak}
 \gamma\{|\nabla F|>v|F|\}
       +\gamma\{|LF|>v^2|F|\}\lesssim d/v .
\end{equation}
In particular, $\gamma\theta_b^2\lesssim db$ and
$\gamma\theta_*^2\lesssim dH$. If $B$ is the norm of the array
$\mathcal J_H$ with its initial scalar removed, then
$\gamma\min(1,B/|P|)^2\lesssim dH$, with the minimum set to one at zeros.
\end{lemma}

\begin{proof}
Let $p$ be a nonzero real trigonometric polynomial of degree at most $d$.
We use normalized angular measure. Factor $e^{idt}p(t)$ as a polynomial
in $e^{it}$. In computing its modulus on the circle we can replace
each root outside the unit disk by its reflected root, up to a constant
factor. Denote the resulting roots with multiplicity by $z_1,\ldots,z_N$,
where $N\le2d$. The function
\[
 U(z)=\sum_{j=1}^N\frac{1+\overline z_j z}{1-\overline z_j z}
\]
has nonnegative real part on the open disk. At every nonzero value of $p$,
logarithmic differentiation gives $|p'/p|=|\operatorname{Im}U(e^{it})|/2$.
The function $U/(U+v)$ has modulus at most one and nonnegative real
part. Its real part is at least $1/2$ wherever $|U|\ge v$, since
$2\operatorname{Re}(U/(U+v))-1=(|U|^2-v^2)/|U+v|^2$.
Since $U(0)=N$, taking circle means and passing to radial limits gives
\[
 \Pr_t\{|p'|>v|p|\}\le 2N/(N+v).
\]
This also covers roots on the unit circle. If $|p''|>v^2|p|$, then
$|p'|>v|p|$ or $|p''|>v|p'|$. Apply the first estimate to $p$ and to
$p'$ when the latter is nonzero.

For a real scalar polynomial $F$, let $X,Y$ be independent with law
$\gamma$ and apply the angular estimates to
$p(t)=F(X\cos t+Y\sin t)$. An identically zero restriction contributes
no strict inequality. The joint law of the value and the first two
derivatives is independent of the angle. At zero the derivatives are
\[
 \nabla F(X)\cdot Y,\qquad
 Y^\top\nabla^2F(X)Y-X\cdot\nabla F(X).
\]
Conditionally on $X$, the first derivative is Gaussian with standard
deviation $|\nabla F(X)|$. The second has mean $-LF(X)$ and, after
diagonalization, its centered part is a linear combination of the
independent variables $Y_i^2-1$. Both fourth moments are bounded by
an absolute multiple of the corresponding squared second moment.
For the quadratic term, separate the mean using $|a+b|^4\le8(|a|^4+|b|^4)$.
In the fourth power of the centered sum, only pairs and fourth powers
contribute, with $\E(Y_i^2-1)^2=2$ and $\E(Y_i^2-1)^4=60$.
By the Paley--Zygmund inequality applied to the square, each nonzero
derivative exceeds half its conditional $L^2$ norm in modulus with
probability bounded below. The angular estimates with parameters $v/2$
and $v/\sqrt2$, respectively, now give \eqref{loc:weak} for scalars.

For a real vector $F$, project its values against an independent
standard Gaussian vector. At each point the second moment of the projected
derivative norm is its original squared Hilbert norm and the fourth moment
is at most three times the square of this quantity. This holds for either
derivative in \eqref{loc:weak}. The projected derivative has norm at
least half the original norm with probability at least $3/16$.
The projected value exceeds $10|F|$ in modulus with probability at
most $1/100$. Thus each violation is detected by the corresponding
scalar test at parameter $v/20$ with probability at least $3/16-1/100$.
Integrating the scalar bound over the projection proves \eqref{loc:weak}.
Complex vectors can be viewed as real vectors with twice as many coordinates.

Every positive spatial slot of $\mathcal J_H$ is $H$ times the gradient
of its predecessor. Each remaining noninitial slot is $H^2$ times $L$
on its predecessor. Both shifts are injective on their respective slots.
It follows that
\[
 B\le H|\nabla\mathcal J_H|+H^2|L\mathcal J_H|,\qquad
 \theta_*=\frac{B}{|\mathcal J_H|}.
\]
For $0<t<1$, \eqref{loc:weak} gives
$\gamma\{\theta_*>t\}\lesssim dH(t^{-1}+t^{-1/2})$.
Integrate against $2t\,dt$ and use
$\min(1,B/|P|)\le\sqrt2\,\theta_*$. The spatial shift alone gives
the estimate for $\theta_b$.
\end{proof}

\subsection{The Hermite cutoff and exact Newton interpolation}

Let $\Pi_j$ denote the polynomials of total degree at most $j$, and
let $E_i$ denote Gaussian orthogonal projection onto Hermite degree $i$.
Thus $L E_i=i E_i$ on polynomials. These identities follow by expanding
$\exp(t\cdot x-|t|^2/2)$ in $t$. The Gaussian inner product of two such
generating functions is $\exp(t\cdot u)$ for real parameters $t,u$,
and applying $L$ to the first gives its Euler derivative in $t$.
In particular, for every $q\in\Pi_M$,
\begin{equation}\label{loc:bernstein}
 \|\nabla^j q\|_{2,\gamma}\le M^{j/2}\|q\|_{2,\gamma}.
\end{equation}
For one derivative this follows by Gaussian integration by parts from
$\|\nabla q\|_{2,\gamma}^2=\langle q,Lq\rangle_\gamma$.
Iteration gives all orders and also covers vector values.

For $\rho=\gamma,\mu$ the inner products on $\Pi_M$ coincide.
For $f\in L^2(\rho)$ let $f^{[M]}\in\Pi_M$ be defined by
\[
 \langle q,f^{[M]}\rangle_\gamma=\langle q,f\rangle_\rho
                    \quad(q\in\Pi_M).
\]
Then $\|f^{[M]}\|_{2,\gamma}\le\|f\|_{2,\rho}$.
A real multiplier $\chi$ vanishing on $[M/2,\infty)$ defines the
symmetric polynomial kernel
\[
 K_\chi(x,y)=\sum_{0\le i<M/2}\chi(i)
                  \sum_{\nu}H_{i,\nu}(x)H_{i,\nu}(y),
\]
where $(H_{i,\nu})_\nu$ is a real orthonormal basis for Hermite degree $i$.
Integrating against $f\,d\rho$ gives $\chi(L)f^{[M]}$.

Multiplication by a polynomial of degree $m$ shifts a Hermite degree
by at most $m$. Thus for each input degree, Newton interpolation at
$2m+1$ consecutive integers gives an exact formula for the effect of
the multiplier. Its coefficients are divided differences through
order $2m$. We construct one cutoff for $m\le16d^2$, so the highest
derivative we need to bound has order $32d^2$.

We use four convolutions of fixed radius to keep the first four
derivative bounds independent of $D$ in relative degree units.
This includes the leading terms of both commutators. For higher
orders we use radii proportional to $1/(iD)$. The factor $1/D$
keeps their sum bounded, while the factor $1/i$ gives the factorial
growth canceled by the denominator in a divided difference.

Write $\nu_r$ for the uniform probability on $[-r,r]$. With $c=1/256$,
fix a smooth probability density $\eta$ supported on $[-c,c]$ and put
\begin{equation}\label{loc:cutoff}
 \widetilde\chi=\mathbf 1_{(-\infty,3/8]}*\eta*\nu_c^{*4},
 \qquad
 \chi_*(z)=
 \left(\widetilde\chi*\nu_{c/(5D)}*\cdots*\nu_{c/(32d^2D)}\right)(z/M).
\end{equation}
The total convolution radius in relative degree is at most $9c$ since
$\sum_{i=5}^{32d^2}i^{-1}\le \log(8d^2)\le4D$.
Thus $0\le\chi_*\le1$, with value one up to $M/4$ and zero from
$(3/8+9c)M=105M/256$ on. The gap to $M/2$ allows us to translate
the multiplier by up to $M/16$ degrees in either direction.
Differentiating each of the first $k$ uniform measures once gives
\begin{equation}\label{loc:cutoffder}
 \frac{\|\chi_*^{(k)}\|_\infty}{k!}
 \le (C/M)^k D^{(k-4)_+}\qquad(0\le k\le 32d^2).
\end{equation}
The derivative of $\nu_r$ has total variation $1/r$, so the product
of the first $k$ variations is $c^{-k}$ for $k\le4$ and
$c^{-k}D^{k-4}k!/4!$ otherwise.
Write $K_*(x,y)$ for the kernel of $\chi_*(L)$ and
$K_{*,\rho}f(x)=\int K_*(x,y)f(y)\,d\rho(y)$.
It follows that $K_{*,\rho}:L^2(\rho)\to L^2(\gamma)$ is contractive
and fixes $\Pi_{\lfloor M/4\rfloor}$. Its adjoint maps a Gaussian input
$g$ to the same polynomial $K_{*,\gamma}g$ evaluated under $\rho$.

The expansion below expresses the operator in terms of derivatives of
the polynomial factor on the diagonal $y=x$. The coefficients may
depend on the output point $x$, which stays fixed during differentiation.

\begin{lemma}\label{lem:normal}
Let $1\le m\le M/16$ be an integer. Let $\chi$ be smooth and real on
$\R$, zero on $[M/2,\infty)$, with
$A_k=\|\chi^{(k)}\|_\infty/k!<\infty$ for $0\le k\le2m$.
Let $K_\chi$ be its polynomial kernel. For each $x$ let $F_x(y)$ be
a polynomial of degree at most $m$ in $y$, with finite measurable
coefficients in $x$. For every $f\in L^2(\rho)$ the integral
\[
 \int K_\chi(x,y)F_x(y) f(y)\,d\rho(y)
\]
equals pointwise a sum over $0\le k\le2m$ with at most $3^k$ terms
at index $k$. Each term has the form
\begin{equation}\label{loc:normal}
 b_{k,j,l}\,
 \big\langle (\nabla_y^jL_y^l F_x)(x),
                   \nabla^j c_k(L) f^{[M]}(x)\big\rangle_{\mathrm{bil}},
 \qquad
 |b_{k,j,l}|\le 2^j(5m)^w .
\end{equation}
Here $j,l,w$ are nonnegative integers with $j+l+w=k$, and the brackets
contract the derivative indices bilinearly. The term at $k=0$ is
$F_x(x)\chi(L)f^{[M]}(x)$.
At $k>0$ each nonzero term has $j+l\ge1$.
The coefficient can depend on the sequence of steps.
All terms at index $k$ use the same real multiplier $c_k$, with
$\|c_k\|_\infty\le A_k$. If $w=0$ the coefficient is $(-2)^j$.

Suppose $\chi=\chi_*$ and $m\le16d^2$. On any measurable output set
$X$ where the supremum below is finite, the corresponding term
multiplied by $1_X$ maps $L^2(\rho)$ to $L^2(\gamma)$ with norm at most
\begin{equation}\label{loc:normalcost}
 C^kD^{(k-4)_+}(m/M)^w
 \sup_{x\in X} h^{j+2l}|(\nabla_y^j L_y^l F_x)(x)|.
\end{equation}
\end{lemma}

\begin{proof}
The product of the kernel with $F_x$ has input degree at most
$M/2+m\le M$. Testing the definition of $f^{[M]}$ against the conjugate
of this product replaces $f\,d\rho$ by $f^{[M]}\,d\gamma$.
Fix the coefficients of $F_x$ and write $F$ for this polynomial.
Then $E_r F E_i=0$ for $r>i+m$ by degree, and for $r<i-m$ by
applying the same argument to the adjoint $E_i\overline F E_r$.

Let $\beta_0=0$ and enumerate the remaining integers in $[-m,m]$
as $\beta_1,\ldots,\beta_{2m}$. Define $c_k(z)$ to be the divided
difference of $\chi$ at $z+\beta_0,\ldots,z+\beta_k$.
The divided difference mean value theorem gives
$\|c_k\|_\infty\le A_k$. For $|r-i|\le m$, Newton interpolation gives
\[
 \chi(r)=\sum_{k=0}^{2m}c_k(i)\prod_{v=0}^{k-1}(r-i-\beta_v)
\]
exactly, since $r$ is one of the interpolation nodes.
On the block from degree $i$ to degree $r$, commutation with $L$
amounts to multiplication by $r-i$. More precisely, if
$\operatorname{ad}_L B=LB-BL$, then
\[
 E_r[(\operatorname{ad}_L-\beta)B] E_i=(r-i-\beta) E_rBE_i .
\]
Combining the two identities on all nonzero blocks of $F$ yields
\begin{equation}\label{loc:newton}
 \chi(L)(Fq)=\sum_{k=0}^{2m}
 \left[\prod_{v=0}^{k-1}(\operatorname{ad}_L-\beta_v)\right](F)
                    \,c_k(L)q
\end{equation}
for any polynomial $q$, with $F$ in brackets denoting multiplication.

For $B_{j,l}q=\langle\nabla^j L^l F,\nabla^j q\rangle_{\mathrm{bil}}$
the product rule and $L\nabla^j=\nabla^j(L-j)$ give
\begin{equation}\label{loc:order}
 (\operatorname{ad}_L-\beta)B_{j,l}
        =B_{j,l+1}-2B_{j+1,l}-(2j+\beta)B_{j,l}.
\end{equation}
Starting at $B_{0,0}$ and applying \eqref{loc:order} in increasing
order of $v$ gives at most $3^k$ terms. The scalar term in the first
step vanishes since $\beta_0=0$. Each later scalar coefficient has
modulus $|2j+\beta_v|\le5m$ since $j\le2m$ and $|\beta_v|\le m$.
Taking $q=f^{[M]}$ and evaluating at $x$ now gives \eqref{loc:normal}.
By \eqref{loc:bernstein},
\[
 \|\nabla^j c_k(L)f^{[M]}\|_{2,\gamma}
           \le M^{j/2} A_k\|f\|_{2,\rho}.
\]
Use the supremum on $X$, \eqref{loc:cutoffder} at $k\le2m\le32d^2$,
and $m^wM^{j/2-k}=(m/M)^w h^{j+2l}$ to obtain \eqref{loc:normalcost}.
All identities also apply to polynomial vectors and to a contraction
of $F$ with a vector input. In the latter case take the common
multipliers componentwise and contract all input and derivative
indices by Cauchy--Schwarz.
\end{proof}

\subsection{Weighted commutators with the normalized coordinate}

The expansion \eqref{loc:normalcost} assigns a factor $h$ to each
gradient and $h^2$ to each application of $L$. Scaling the derivatives
in $\mathcal J_H$ by $H$ and $H^2$ leaves a ratio $\tau=h/H$ for each
spatial derivative. We choose $H=C_*Dh$ so that $D\tau=1/C_*$ absorbs
the growth of the high-order divided differences.

For $p=1,2$ and $\rho\in\{\gamma,\mu\}$ define $\mathcal C_{p,\rho}$
by the kernel $(a_*(x)-a_*(y))^p K_*(x,y)$, integrated against $\rho$.
These are the first and second commutators of the normalized scalar
with the cutoff. The first commutator compares the two laws on $a_*$
and $a_*^2$. The second controls pairs of opposite signs, since on
those pairs $|a_*(x)-a_*(y)|\ge|a_*(x)|$.

\begin{lemma}[Weighted commutator bounds]\label{lem:comm}
Let $C_*$ be a sufficiently large absolute constant and let $C_2$ be
sufficiently large in terms of $C_*$. If $M\ge C_2 d^2$, with
$H=C_*Dh$ and $\tau=h/H$, then for $\rho\in\{\gamma,\mu\}$,
$p\in\{1,2\}$, $g\in L^2(\gamma)$ and $f\in L^2(\rho)$,
\begin{equation}\label{loc:comm}
 |\langle g,\mathcal C_{p,\rho} f\rangle_\gamma|
 \lesssim \tau^p
    \|\theta_*g\|_{2,\gamma}\|\theta_* f\|_{2,\rho}.
\end{equation}
\end{lemma}

\begin{proof}
For $C_*$ sufficiently large and $C_2$ sufficiently large in terms of
$C_*$, the assumption $M\ge C_2 d^2$ implies $6d\le M/16$ and
$dH^2\le\delta_0=1/32$. This is possible because $D^2/d$ is bounded.
Put
\[
 R=\mathcal J_H=(P,Z),\qquad V=|R|,\qquad B=|Z|,\qquad
 A=V^2,\qquad \theta_*=B/V .
\]

\paragraph{Derivatives of the weights.}
For $j+l\ge1$ we have
\begin{equation}\label{loc:derR}
 |\nabla^jL^l R|\le C^{j+l} H^{-j-2l} B.
\end{equation}
To verify this, extend the time index of \eqref{loc:jet} to all
$l\ge0$ and call the extended vector $J$. At each spatial order $j$,
the Hermite decomposition gives
\[
 J_{j,l}=H^j\sum_{i=0}^d(iH^2)^l\nabla^j E_iP .
\]
Since $iH^2\le\delta_0$, this defines a polynomial in a Hilbert direct sum.
For $l>2d$, interpolate $z^l$ at these $d+1$ nodes. The constant
coefficient vanishes since zero is a node. A divided difference
of order $v$ has modulus at most $\binom lv \delta_0^{l-v}$.
The corresponding Newton product has absolute coefficient sum at most
$(1+\delta_0)^v$. The interpolant thus has absolute coefficient sum at most
\[
 2^l(1+\delta_0)^d \delta_0^{l-d}\le 2^{-l}
\]
for the chosen $\delta_0$. Thus
$|J_{j,l}|\le 2^{-l}\max_{1\le i\le d}|J_{j,i}|$ for $l>2d$.
Summing the squares shows that $J$ without its initial scalar has norm
at most $2B$.

The map from $J$ to $H\nabla J$ shifts the spatial index by one,
exposing one derivative index. The map to $H^2LJ$ shifts the time index
by one and subtracts $jH^2$ on spatial slot $j$.
These constant linear maps have norms at most $1$ and $1+\delta_0$,
respectively, and both annihilate the initial basis vector.
For any constant bounded map $U$ on the slots,
\[
 H\nabla(UJ)=(U\otimes I)H\nabla J,\qquad H^2L(UJ)=U H^2LJ .
\]
Thus any sequence of $j$ scaled gradients and $l$ scaled number
operators acts by composing the two maps, extended by identities on
derivative indices. The rightmost map kills the initial scalar and the
product has norm at most $(1+\delta_0)^l$. Restriction to the original
slots proves \eqref{loc:derR} in any order of differentiation.

For $W=B$ or $BV$ take $T=Z$ or $Z\otimes R$, respectively, so that
$W=|T|$. The product rule and \eqref{loc:derR} give
\begin{equation}\label{loc:derT}
 |\nabla^jL^l T|\le C^{j+l} H^{-j-2l} W
                   \qquad (j,l\ge0).
\end{equation}
To see the dependence on derivative order, expand the product rule
one operation at a time. A gradient acts on one factor, while $L$
either acts on one factor or contracts the gradients of two distinct
factors with coefficient $-2$. For products of at most six factors,
as used below, there are at most six choices of a single factor and
fifteen choices of a pair. Each undifferentiated $R$ has norm $V$.
After scaling, each differentiated $R$ is bounded by $B$ times the
exponential factor in \eqref{loc:derR}. The same bound holds for
$Z$, even without differentiation.
Each contraction joins distinct factors. Merging two factors and
contracting all their shared indices at once bounds the resulting
Hilbert norm by the product of their norms. Iteration gives a bound
independent of the tensor dimensions.

\paragraph{Weighted estimates for the divided differences.}
Use the nodes in Lemma~\ref{lem:normal} with $m=6d$ and $\chi=\chi_*$.
For $0\le k\le12d$ and $0\le v\le4d$,
\begin{equation}\label{loc:diff}
 \frac{\|c_k^{(v)}\|_\infty}{v!}
 \le (C/M)^{k+v}D^{(k+v-4)_+}.
\end{equation}
Differentiating in the translation variable gives the same divided
difference of $\chi_*^{(v)}$. Use \eqref{loc:cutoffder} at order
$k+v\le16d\le32d^2$ and $\binom{k+v}{k}\le 2^{k+v}$.
For $z\ge M/2$ even the smallest node is at least
$M/2-6d>105M/256$, so $c_k(z)=0$.

Since $V\ge B\ge H^d|\nabla^dP|>0$, both choices of $W$ have bounded
reciprocal for fixed $P,H$. For $f\in L^2(\rho)$ put
$u=(W^{-1}f)^{[M]}$. We claim that
\begin{equation}\label{loc:weighted}
 \|W\nabla^j c_k(L)u\|_{2,\gamma}
 \le C^{1+k}M^{j/2-k}D^{(k-4)_+}\|f\|_{2,\rho}
                       \qquad (0\le j\le k).
\end{equation}
First take $j=0$. The polynomial vector $T c_k(L)u$ has degree at most
$M/2+2d\le M$. It suffices to test it against vector polynomials $q$
of degree at most $M$ with $\|q\|_{2,\gamma}=1$. We have
\[
 \langle q,Tc_k(L)u\rangle_\gamma
     =\langle c_k(L)(T^\top q),u\rangle_\gamma
     =\langle W^{-1}c_k(L)(T^\top q),f\rangle_\rho .
\]
Although $T^\top q$ may have degree $M+2d$, applying $c_k(L)$ reduces
the degree to at most $M/2$ before we use the definition of $u$.

Expand $c_k(L)(T^\top q)$ by \eqref{loc:newton}--\eqref{loc:order}
with polynomial degree $2d$ and multiplier $c_k$. Denote the divided
difference of this multiplier at index $v\le4d$ by $c_{k,v}$.
For each term put $w'=v-j'-l'$. The differentiated input has degree
at most $M$, so matching, \eqref{loc:bernstein} and \eqref{loc:diff} give
\[
 \|\nabla^{j'}c_{k,v}(L)q\|_{2,\rho}
 =\|\nabla^{j'}c_{k,v}(L)q\|_{2,\gamma}
 \le M^{j'/2}(C/M)^{k+v}D^{(k+v-4)_+}.
\]
Bound $W^{-1}\nabla^{j'}L^{l'}T$ pointwise by \eqref{loc:derT}.
Including the coefficient bound $2^{j'}(10d)^{w'}$ from \eqref{loc:normal},
the $L^2(\rho)$ norm of this term after division by $W$ is at most
\[
 C^{1+k+v}M^{-k}D^{(k-4)_+}
 (D\tau)^{j'}(D\tau^2)^{l'}(Dd/M)^{w'}.
\]
Here $(k+v-4)_+\le(k-4)_++v$ and $d/M=dH^2\tau^2\le\delta_0\tau^2$.
Since $D\tau,D\tau^2,Dd/M$ are all at most $1/C_*$, summing the
$3^v$ bounds over $v$ introduces at most $\sum_{v\ge0}(3C/C_*)^v$.
Taking $C_*>6C$ gives \eqref{loc:weighted} at $j=0$.
For the derivatives write $p=c_k(L)u$ and use
\begin{align*}
 \|W\nabla^{j+1}p\|_{2,\gamma}
 &\le \|\nabla(T\otimes\nabla^j p)\|_{2,\gamma}
             +\|\,|\nabla T|\,|\nabla^j p|\,\|_{2,\gamma}\\
 &\le (\sqrt M+C/H)\|W\nabla^j p\|_{2,\gamma}.
\end{align*}
Here $T\otimes\nabla^j p$ has degree at most $M/2+2d$.
The factor $M^{j/2}(1+C\tau)^j$ from iteration fits
\eqref{loc:weighted} since $j\le k$.

\paragraph{Polynomial differences.}
Let $F_x$ have measurable coefficients and degree at most $6d$ in $y$.
Suppose it vanishes at $y=x$ and satisfies the following estimate
for an absolute $C$ fixed before $C_*$.
\begin{equation}\label{loc:diag}
 |(\nabla_y^j L_y^l F_x)(x)|
 \le C^{j+l}H^{-j-2l} W(x)^2
                         \qquad (j+l\ge1).
\end{equation}
Then the kernel
\[
 K_*(x,y)\frac{F_x(y)}{W(x)W(y)}
\]
has operator norm $O(\tau)$ from $L^2(\rho)$ to $L^2(\gamma)$.
If also $(\nabla_y F_x)(x)=0$, its norm is $O(\tau^2)$.
Apply the pointwise identity of Lemma~\ref{lem:normal} to $W^{-1}f$.
The zero-order term vanishes. Division by $W(x)$ leaves one factor
$W(x)$ in \eqref{loc:diag}, which supplies the weight on the left
of \eqref{loc:weighted}. Thus each term at order $k\ge1$ has norm at most
\[
 C^k D^{(k-4)_+}\tau^{j+2l}(d/M)^w
 \le C^k D^{(k-4)_+}\tau^k
\]
since $w=k-j-l$ and $d/M\le\delta_0\tau^2$.
For $k\ge2$ this is at most $C^k\tau^2(D\tau)^{k-2}$, so the sum
over all such terms is $O(\tau^2)$ for sufficiently large $C_*$.
At $k=1$ the term containing $L_y F_x$ has norm $O(\tau^2)$.
The remaining term has norm $O(\tau)$ and contains $(\nabla_y F_x)(x)$,
so it vanishes under the additional hypothesis.

\paragraph{Cancellation in the numerator.}
Use subscripts for evaluation, and put
$\delta P=P_y-P_x$, $\delta A=A_y-A_x$, $\delta V=V_y-V_x$ and
$z=V_y/V_x$. To remove denominators involving $1+z$, take a smooth
function $\psi$ compactly supported in $(0,\infty)$ and equal to one
near one. For $p=1,2$ write
\[
 (1+z)^{-p}=h_p(z)+(z^2-1)k_p(z),\qquad
 h_p(z)=1-(1-2^{-p})\psi(z).
\]
The quotient defining $k_p$ has a removable singularity at one.
Both $h_p(z)$ and $k_p(z)$ are Schur multipliers of bounded norm.
To see this, note that $h_p(e^t)-1$ is smooth with compact support.
The function $k_p(e^t)$ and its first two derivatives are $O(e^t)$
as $t\to-\infty$ and $O(e^{-2t})$ as $t\to+\infty$.
Thus $h_p(e^t)-1$ and $k_p(e^t)$ have integrable Fourier transforms
by two integrations by parts. In Fourier inversion each phase
$z^{i\xi}=V_x^{-i\xi}V_y^{i\xi}$ acts by isometries on the two spaces.
Adding the constant multiplier for $h_p$ gives the asserted bound.

For the first commutator the normalized difference is
\begin{align*}
 \frac{a_*(x)-a_*(y)}{\theta_*(x)\theta_*(y)}
 &=\frac{P_xV_y-V_xP_y}{B_x B_y}\\
 &=\frac{P_x\delta A-2A_x\delta P}{2V_x B_x B_y}
    -\frac{P_x}{2V_x}\frac{(\delta V)^2}{B_x B_y}.
\end{align*}
The numerator $P_x\delta A-2A_x\delta P$ equals
\[
 P_x\big((\delta P)^2+|Z_y|^2-|Z_x|^2\big)-2B_x^2\delta P .
\]
After division by $2V_x$ this satisfies \eqref{loc:diag} with $W=B$.
Each surviving derivative of $(\delta P)^2$ differentiates both
factors, while each copy of $Z$ already has norm $B_x$ at $x$.
Thus \eqref{loc:derR} supplies two factors of $B_x$ in the parentheses,
and $|P_x|,B_x\le V_x$ handles the remaining coefficients.
For the term involving $(\delta V)^2$, use
\begin{equation}\label{loc:square}
 (\delta V)^2=\frac{(\delta A)^2}{A_x}h_2(z)
                         +\frac{(\delta A)^3}{A_x^2}k_2(z).
\end{equation}
Each factor $\delta A$ vanishes at $y=x$. Its scaled derivatives
of positive order are bounded by $C^{j+l}V_xB_x$ by \eqref{loc:derR}
and the product rule for $A=|R|^2$. The corresponding bounds for the
two polynomial coefficients in \eqref{loc:square}, up to $C^{j+l}$,
are $B_x^2$ and $B_x^3/V_x\le B_x^2$, giving \eqref{loc:diag} with $W=B$.

For the second commutator we have
\[
 \frac{(a_*(x)-a_*(y))^2}{\theta_*(x)\theta_*(y)}
 =\frac{V_x^2(\delta P)^2-2P_xV_x\delta V\delta P+
                       P_x^2(\delta V)^2}{B_xV_x B_yV_y}.
\]
Use \eqref{loc:square} and the identity
\[
 V_x\delta V\delta P
   =\delta A\,\delta P\,h_1(z)
           +\frac{(\delta A)^2\delta P}{A_x}k_1(z).
\]
Suppress the subscript $x$ on fixed coefficients. After separating
the multipliers, the five polynomials in the numerator are
\[
 V^2(\delta P)^2,\quad -2P\,\delta A\,\delta P,\quad
 -2P(\delta A)^2\delta P/A,\quad
 P^2(\delta A)^2/A,\quad P^2(\delta A)^3/A^2 .
\]
Each surviving term differentiates every difference at least once.
By the estimates for $\delta P$ and $\delta A$, the scaled diagonal
derivatives are bounded, up to $C^{j+l}$, by
\[
 V^2B^2,\quad 2|P|VB^2,\quad 2|P|B^3,\quad P^2B^2,\quad P^2B^3/V ,
\]
respectively. Since $|P|,B\le V$, this gives \eqref{loc:diag} with
$W=BV$. Each polynomial contains at least two vanishing factors,
so its first spatial derivative vanishes on the diagonal.
The largest degree in either calculation is at most $6d$.
The polynomial difference estimates now bound the operator with kernel
\[
 \frac{(a_*(x)-a_*(y))^p}{\theta_*(x)\theta_*(y)} K_*(x,y)
\]
by $O(\tau^p)$ for $p=1,2$. The kernel identities hold first on
bounded sets in both variables and extend by continuity. Applying
the resulting bound to $\theta_*g$ and $\theta_*f$ gives \eqref{loc:comm}.
\end{proof}

\subsection{From the normalized coordinate to the sign}

Let
\[
 E=\{|a_*|\le1/2\},\qquad
 D_\rho(x,y)=(s_y-s_x)K_*(x,y),\qquad \Delta_*=dDh .
\]
Like $K_{*,\rho}$, the operator $D_\rho$ maps $L^2(\rho)$ into
$L^2(\gamma)$. Contractivity of the cutoff and $|s|\le1$ imply
$\|D_\rho\|\le2$.

\begin{lemma}\label{lem:localization}
If $M\ge C_2 d^2$, then
\begin{equation}\label{loc:mass}
 (\gamma+\mu)\theta_*^2\lesssim\Delta_*,
 \qquad (\gamma+\mu)(E)\lesssim\Delta_*.
\end{equation}
For $\rho=\gamma,\mu$ and $f\in L^2(\rho)$,
\begin{equation}\label{loc:outside}
 |\langle 1_{E^c},D_\rho f\rangle_\gamma|
       \lesssim D^{-2}\sqrt{\Delta_*}\,\|\theta_* f\|_{2,\rho}.
\end{equation}
\end{lemma}

\begin{proof}
Both the cutoff and its adjoint fix constants. The kernel with
multiplier $a_*(x)^2-a_*(y)^2$ is the sum of the first commutator
multiplied on the left and on the right by $a_*$. Testing against
constants and using Lemma~\ref{lem:comm} gives
\[
 |(\mu-\gamma)\theta_*^2|
     \lesssim \tau\|\theta_*\|_{2,\gamma}
                           \|\theta_*\|_{2,\mu}.
\]
It follows that $\mu\theta_*^2\lesssim\gamma\theta_*^2$.
Lemma~\ref{lem:jet} now proves \eqref{loc:mass}, since
$\theta_*^2\ge3/4$ on $E$.

For \eqref{loc:outside}, split the output into the two signs of $P_x$
on $E^c$, and the input into its two signs and the zero set.
Only rectangles with opposite signs or $P_y=0$ contribute. On each,
$|a_*(x)-a_*(y)|=|a_*(x)|+|a_*(y)|\ge1/2$. We can therefore
use the kernel of $\mathcal C_{2,\rho}$ and
divide by the squared difference using
\[
 \frac1{(|a_*(x)|+|a_*(y)|)^2}
    =\int_0^\infty t\,e^{-t|a_*(x)|}e^{-t|a_*(y)|}\,dt.
\]
The output exponential is at most $e^{-t/2}$. Each term of $s_y-s_x$
is a bounded multiplier on one variable, including arbitrary values
on the input zero set. Apply Lemma~\ref{lem:comm} with $p=2$ and use
$\|\theta_*\|_{2,\gamma}\lesssim\sqrt{\Delta_*}$ from \eqref{loc:mass}.
Integrating $t e^{-t/2}$ gives \eqref{loc:outside} since
$\tau^2\lesssim D^{-2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Take $Q=K_{*,\gamma}s$. The cutoff vanishes from degree $M/2$ on,
and $\gamma\{P=0\}=0$ makes $Q$ independent of the values of $s$ there.
First suppose $M\ge C_2 d^2$. Since $|s-a_*|\le\theta_*^2$ everywhere,
including on $\{P=0\}$, Lemma~\ref{lem:comm} applied to
$\langle 1,\mathcal C_{1,\mu}1\rangle_\gamma$ and \eqref{loc:mass} give
\begin{align*}
 |(\mu-\gamma)s|&\le (\mu+\gamma)\theta_*^2+|(\mu-\gamma)a_*|\\
 &\lesssim \Delta_*+\tau\|\theta_*\|_{2,\gamma}\|\theta_*\|_{2,\mu}
 \lesssim\Delta_* .
\end{align*}
For the squared errors use $D_\rho^*1=s-Q$. By duality in
\eqref{loc:outside} and the bound $\|D_\rho\|\le2$,
\[
 \|D_\rho^*1\|_{2,\rho}
 \le \|D_\rho^*1_{E^c}\|_{2,\rho}+\|D_\rho^*1_E\|_{2,\rho}
 \lesssim D^{-2}\sqrt{\Delta_*}+2\sqrt{\gamma(E)} .
\]
Since $\gamma(E)\lesssim\Delta_*$, the two estimates combine to give
\begin{equation}\label{loc:broad}
 |(\mu-\gamma)s|+\gamma|s-Q|^2+\mu|s-Q|^2
     \lesssim\Delta_*=dDh .
\end{equation}
For every $M$, matching and contractivity give
$\|Q\|_{2,\mu}=\|Q\|_{2,\gamma}\le1$, so the left side is at most
$2+4+4=10$. This also yields \eqref{loc:broad} when $M<C_2d^2$,
because $dDh\ge1/\sqrt{C_2}$ in that range.
\end{proof}

\section{Refinement by finite propagation of Gaussian waves}\label{sec:slopes}

Section~\ref{sec:localization} confines the comparison to a set $E$ of
Gaussian measure $O(\Delta_*)$, where $\Delta_*=dDh$. For large $d$
and $\log M\le D^4$, we can reduce the measure on which we need the
trivial operator bound by a factor of order $\sqrt{\log D}$. Write
\[
  \sigma=c_*\sqrt{\log D},\qquad \ell=Dh/\sigma,\qquad
  \delta=d\ell=\Delta_*/\sigma ,
\]
where $c_*>0$ is a small absolute constant and $d$ is large enough
that $1\le\sigma\le D$. Proposition~\ref{prop:waves} bounds $D_\rho$
on all but $O(\delta)$ Gaussian mass. Section~\ref{sec:assembly}
uses this estimate on $E$ in the intermediate range of moment orders.

The link between the spectral cutoff and the geometry of $P$ is the
wave $\cos(th\sqrt L)$, which propagates at most $h|t|$ in space.
To estimate the contribution of times $|t|\le 2^k$, we bound the
growth of $\log|P|$ on balls of radius $2^k h$ after subtracting a
linear function. Its slope can vary with $k$. We control the changes
of slope by a single gradient energy, then use polynomial corrections
to cancel the linear terms while preserving moment matching.

\subsection{Logarithmic growth on real balls}

Let $v=\log V_\ell$, where $V_\ell$ is the norm of the spatial jet
in Section~\ref{sec:localization}. We smooth $v$ at the radius of
each ball. For a constant $C_{\mathrm r}\ge1$ set
\[
 \Lambda_k=2^k,\qquad \varrho_k=h\Lambda_k\quad(k\ge0),\qquad
 J=\lfloor\log_2(C_{\mathrm r} d)\rfloor .
\]
With $T_t=e^{-tL}$ the Ornstein--Uhlenbeck semigroup, let
$w_k=T_{\varrho_k^2}v$ and $g_k=\nabla w_k$ for $0\le k\le J$.
Beyond $J$, polynomial growth alone will suffice, so set $w_k=g_k=0$.
For $P(x)\ne0$ define the error in the linear upper bound by
\[
 U_k(x)=\log\sup_{\substack{z\in\R^n\\ |z|\le \varrho_k}}
     \left(\frac{|P(x+z)|}{|P(x)|}
                      \exp(-\langle g_k(x),z\rangle)\right).
\]
This function is nonnegative by the choice $z=0$ and continuous on
$\{P\ne0\}$ by compactness of the ball. The weight $1/\Lambda_k$
below is the radius of a convolution that damps the wave at times
comparable to $\Lambda_k$.

\begin{lemma}\label{lem:slopes}
The slopes satisfy $|\nabla v|\le\ell^{-1}$, $|g_k|\le\ell^{-1}$ and
\begin{equation}\label{sl:energy}
 \gamma|\nabla v|^2+\sum_{k=0}^J\gamma|g_{k+1}-g_k|^2
       \lesssim d/\ell .
\end{equation}
For every $\kappa>0$ there is a choice of $C_{\mathrm r}$ depending
only on $\kappa$ such that, outside a set of Gaussian measure at most
$C_\kappa\delta$,
\begin{equation}\label{sl:exception}
  P(x)\ne0,\qquad v(x)-\log|P(x)|\le1,\qquad
                \sum_{k\ge0}\frac{U_k(x)}{\Lambda_k}\le\kappa .
\end{equation}
\end{lemma}

\paragraph{A harmonic average for the logarithm.}
The slopes come from Gaussian smoothing, but the upper bound on a
whole ball requires a pointwise estimate of $v$ by an average.
Harmonic measure gives such an estimate with an additive error linear
in the smoothing radius.

For $-1\le b\le1$ write
\[
 \mathcal T_b f(x)=\E_Y f(bx+\sqrt{1-b^2}\,Y),\qquad Y\sim\gamma .
\]
This Gaussian contraction on $L^2(\gamma)$ replaces the parameter
$\xi$ of the Hermite generating function by $b\xi$. Its multiplier
on level $j$ is therefore $b^j$, so $T_t=\mathcal T_{e^{-t}}$.
For $0<t\le1$ take $\lambda=1/\cosh t$ and choose $\alpha$ according to harmonic
measure on the unit circle viewed from $e^{-t}$.  Its density is
\[
 \frac{1-e^{-2t}}{1-2e^{-t}\cos\alpha+e^{-2t}}\,
          \frac{d\alpha}{2\pi}.
\]
Define
\[
 \mathcal H_t=\E_\alpha\mathcal T_{\lambda\cos\alpha},\qquad
 \widetilde{\mathcal H}_t=\E_\alpha\mathcal T_{\sqrt\lambda\cos\alpha}.
\]
The identity $\mathcal T_b\mathcal T_{b'}=\mathcal T_{bb'}$ gives
$\mathcal H_t=\mathcal T_{\sqrt\lambda}\widetilde{\mathcal H}_t$.
The outer factor smooths at time comparable to $t^2$, allowing us to
take a supremum over translations while retaining the smoothing of
the inner factor. We first show that
\begin{equation}\label{sl:mean}
 v(x)\le \mathcal H_t v(x)+dt,\qquad \gamma|\mathcal H_t v-v|\le2dt .
\end{equation}

The top spatial derivative of $P$ is a nonzero constant tensor.
Hence $V_\ell$ is bounded away from zero for the given polynomial,
and $v$ is smooth and belongs to $L^2(\gamma)$.  For fixed $x$
project the polynomial vector $R_\ell$ onto $u_\ell(x)$, giving
a scalar polynomial $p$ with $p(x)=V_\ell(x)$ and
$|p(y)|\le V_\ell(y)$ at all real $y$.  For each fixed $Y$ consider
\[
 F(b)=p(bx+\sqrt{1-b^2}\,Y)\,p(bx-\sqrt{1-b^2}\,Y).
\]
Replacing $\sqrt{1-b^2}$ by an indeterminate $u$ gives a polynomial
even in $u$, with monomials $b^i u^{2j}$ satisfying $i+2j\le2d$.
Substituting $u^2=1-b^2$ thus gives $\deg F\le2d$. Consequently
\[
 \mathcal F(z)=z^{2d}F\bigl(\lambda(z+z^{-1})/2\bigr)
\]
extends to a polynomial at the origin.  Since
$\lambda\cosh t=1$, its value at $e^{-t}$ is $e^{-2dt}V_\ell(x)^2$.
The Poisson integral inequality for $\log|\mathcal F|$ yields
\[
 2v(x)-2dt\le \E_\alpha\log|F(\lambda\cos\alpha)|.
\]
Boundary zeros are allowed by applying the inequality to the
subharmonic functions $\tfrac12\log(|\mathcal F|^2+\eta)$ and letting
$\eta\downarrow0$ by monotone convergence from a fixed upper bound.
Before averaging in $Y$, bound the logarithm of the absolute value of
each factor of $F$ by $v$ at its argument. Both bounds are integrable
and have mean $\mathcal H_t v(x)$ by symmetry, giving the first part of
\eqref{sl:mean}. Since $\mathcal H_t$ preserves $\gamma$, the difference
$\mathcal H_t v-v$ has mean zero and negative part at most $dt$,
which gives the $L^1(\gamma)$ estimate.

\begin{proof}[Proof of Lemma~\ref{lem:slopes}]
Differentiating the vector $R_\ell$ adds one spatial index.  With
the Hilbert norm on ordered tensors this gives
\[
 |\nabla R_\ell|^2=\ell^{-2}(V_\ell^2-P^2),\qquad
       |\nabla v|^2\le \ell^{-2}\theta_\ell^2 .
\]
Lemma~\ref{lem:jet} now gives $\gamma|\nabla v|^2\lesssim d/\ell$.
The pointwise bounds follow from $\theta_\ell\le1$ and
$\nabla\mathcal T_b v=b\mathcal T_b\nabla v$.

If $f_j$ denotes the component in Hermite level $j$,
the squared Gaussian norms of $\nabla f$ and $\nabla^2 f$ are
\[
 \sum_{j\ge1} j\|f_j\|_{2,\gamma}^2
 \qquad\text{and}\qquad
 \sum_{j\ge2} j(j-1)\|f_j\|_{2,\gamma}^2 ,
\]
respectively.  These formulas follow by differentiating normalized
Hermite polynomials and summing over ordered indices.  They extend
to the functions here by Gaussian integration by parts and Parseval's
identity, since $v$ and its derivatives have at most polynomial
growth.  On level $j$ the multipliers taking $v$ to $w_k$ decrease from
$e^{-j\varrho_0^2}$ to zero, including the last step from $J$ to $J+1$.
Thus the sum of the squares of their successive differences is at
most one.  Applying the first norm identity to each difference
proves \eqref{sl:energy}.

For \eqref{sl:exception} assume $\delta\le C_{\mathrm r}^{-1}$,
since otherwise the whole space may be excluded. We apply
\eqref{sl:mean} at the smaller radius $\tau_k=\varrho_k/\sigma$ for
$k\le J$, so $\tau_k\le C_{\mathrm r}\delta/D\le1$. This reduces the
additive error $d\tau_k$ by a factor $\sigma$. We must compare the two
slopes and control the Hessian on a ball of radius $\sigma\tau_k$.

On level $j$ the multiplier of $\mathcal H_t$ is
\[
 q_j(t)=\lambda^j\E_\alpha\cos^j\alpha
       =\lambda^j\E\exp(-t|S_j|),
\]
where $S_j$ is a sum of $j$ independent uniform signs. The second
equality uses $\cos^j\alpha=\E\exp(iS_j\alpha)$ and the Fourier
coefficient $e^{-t|m|}$ of the Poisson density at $m$. Thus
\[
 0\le q_j(t)\le e^{-cjt^2},\qquad
  1-q_j(t)\lesssim jt^2+t\sqrt j .
\]
Here $\log\cosh t\asymp t^2$ for $0<t\le1$ and
$\E|S_j|\le\sqrt j$.  For each $j\ge1$ these inequalities give
\[
 \sum_{k=0}^J |q_j(\tau_k)-e^{-j\varrho_k^2}|^2\lesssim 1+\log\sigma .
\]
The difference is $O(\varrho_k\sqrt j)$ when $\varrho_k\sqrt j<1$
and $O(e^{-cj\tau_k^2})$ when $\tau_k\sqrt j>1$. Geometric spacing bounds
both square sums, leaving at most $1+\log_2\sigma$ indices between
the two ranges. Applying the gradient norm identity gives
\begin{equation}\label{sl:compare}
 \sum_{k=0}^J\gamma|\nabla\mathcal H_{\tau_k}v-g_k|^2
           \lesssim (1+\log\sigma)\gamma|\nabla v|^2 .
\end{equation}

Next write
\[
 B_k(x)=\sup_{|z|\le \varrho_k}|\nabla^2\mathcal H_{\tau_k}v(x+z)|.
\]
For any square-integrable Hilbert-valued field $f$ and $0<b<1$,
\begin{equation}\label{sl:shift}
 |\mathcal T_b f(x+z)|
 \le \exp\left(\frac{b^2|z|^2}{2(1-b^2)}\right)
          \bigl(\mathcal T_b|f|^2(x)\bigr)^{1/2}.
\end{equation}
To see this, shift the standard Gaussian variable by
$u=bz/\sqrt{1-b^2}$ and apply Cauchy--Schwarz to the density ratio
$\exp(\langle u,Y\rangle-|u|^2/2)$, whose $L^2(\gamma)$ norm is
$\exp(|u|^2/2)$. The average on the right is independent of $z$.
Apply \eqref{sl:shift} to $f=\nabla^2\widetilde{\mathcal H}_{\tau_k}v$
with $b=(\cosh\tau_k)^{-1/2}$. Differentiating through the outer
$\mathcal T_b$ twice contributes $b^2\le1$. Since $1-b^2\asymp\tau_k^2$
and $\varrho_k=\sigma\tau_k$, Gaussian invariance gives
\begin{equation}\label{sl:hessian}
\begin{aligned}
 \sum_{k=0}^J \varrho_k^2\gamma B_k^2
   &\lesssim \sigma^2 e^{C\sigma^2}\sum_{k=0}^J
                   \tau_k^2\gamma|\nabla^2\widetilde{\mathcal H}_{\tau_k}v|^2\\
   &\lesssim \sigma^2 e^{C\sigma^2}\gamma|\nabla v|^2 .
\end{aligned}
\end{equation}
For the last step, the multiplier of $\widetilde{\mathcal H}_t$ on level $j$ has
absolute value at most $\lambda^{j/2}\le e^{-cjt^2}$.
By geometric spacing $\sum_{k=0}^J \tau_k^2 e^{-cj\tau_k^2}\lesssim 1/j$
for $j\ge1$, as is seen by splitting at $\tau_k=j^{-1/2}$.
This reduces the weight $j(j-1)$ in the Hessian norm to at most
a constant times $j$.

Put $\eta_\ell(x)=v(x)-\log|P(x)|$, with $\eta_\ell(x)=+\infty$ at zeros.
The identity $1-e^{-2\eta_\ell(x)}=\theta_\ell(x)^2$ and
Lemma~\ref{lem:jet} imply, for every $u>0$,
\begin{equation}\label{sl:ratio}
 \gamma\{\eta_\ell>u\}\lesssim \frac{\delta}{1-e^{-2u}} .
\end{equation}
For $P(x)\ne0$ use $\log|P|\le v$ and \eqref{sl:mean} at
$x+z$, then apply Taylor's formula to $\mathcal H_{\tau_k}v$ at $x$.
For $0\le k\le J$ this gives
\[
 U_k\le \eta_\ell+d\tau_k+|\mathcal H_{\tau_k}v-v|
      +\varrho_k|\nabla\mathcal H_{\tau_k}v-g_k|+\tfrac12 \varrho_k^2 B_k .
\]
We sum with weights $1/\Lambda_k$.  The first term contributes
at most $2\eta_\ell$, controlled by \eqref{sl:ratio}.  The next two have
total $L^1(\gamma)$ norm bounded by
\[
 \sum_{k=0}^J\frac{d\tau_k+\gamma|\mathcal H_{\tau_k}v-v|}{\Lambda_k}
      \le 3(J+1)dh/\sigma\lesssim_{C_{\mathrm r}}\delta ,
\]
using \eqref{sl:mean} and $J+1\lesssim_{C_{\mathrm r}}D$.
For the remaining terms use
Cauchy--Schwarz in $k$, $\varrho_k/\Lambda_k=h$,
\eqref{sl:compare} and \eqref{sl:hessian} to obtain
\[
\begin{aligned}
 &\left\|h\sum_{k=0}^J
      \bigl(|\nabla\mathcal H_{\tau_k}v-g_k|+\varrho_k B_k\bigr)\right\|_{2,\gamma}^2\\
 &\quad\lesssim_{C_{\mathrm r}} D h^2 (1+\log\sigma+\sigma^2 e^{C\sigma^2})\,d/\ell\\
 &\quad= \delta\,\frac{\sigma^2}{D}(1+\log\sigma+\sigma^2 e^{C\sigma^2})
    \lesssim\delta .
\end{aligned}
\]
This is where the choice $\sigma=c_*\sqrt{\log D}$ enters.
Taking $Cc_*^2<1/2$ keeps the exponential from the Gaussian shift
below $\sqrt D$. Markov's inequality and \eqref{sl:ratio} therefore
bound the weighted sum through $J$ by $\kappa/2$ outside a set of
Gaussian measure at most $C_\kappa\delta$.

Finally, on $\eta_\ell(x)\le1$ each derivative satisfies
$|\nabla^j P(x)|\le e\ell^{-j}|P(x)|$.
For $k>J$ the slope vanishes, and Taylor's formula with
$h\le\ell$ gives
\[
 U_k(x)\le 1+\log\sum_{j=0}^d\frac{\Lambda_k^j}{j!}
          \lesssim d\bigl(1+\log(\Lambda_k/d)\bigr).
\]
The last term is the largest because $\Lambda_k\ge d$, and
$d!\ge(d/e)^d$. Summing the resulting geometric tail gives
\[
     \sum_{k>J} U_k(x)/\Lambda_k
                  \lesssim (1+\log C_{\mathrm r})/C_{\mathrm r} .
\]
Choose $C_{\mathrm r}$ large enough in terms of $\kappa$ that this
is at most $\kappa/2$. Together with \eqref{sl:ratio} at $u=1$,
the two ranges yield \eqref{sl:exception}.
\end{proof}

\subsection{From local growth to a Gaussian operator bound}\label{sec:waves}

We now use Lemma~\ref{lem:slopes} to control the kernel
$(s_y-s_x)K_*(x,y)$ from Section~\ref{sec:localization}. The wave
equation acts on Gaussian space, whereas the input law $\rho$ may
be singular. To pass between the two, we first estimate polynomial
expressions in $y$ involving a corrected ratio of $P(y)$ to $P(x)$.
Their degrees allow us to transfer the input to Gaussian space
before decomposing the cutoff into waves. We recover the sign
difference at the end.

\begin{proposition}\label{prop:waves}
Suppose that $d$ is sufficiently large and $\log M\le D^4$.
There is a measurable set $X$ with
\begin{equation}\label{wv:goal}
 \gamma(X^c)\lesssim\delta,\qquad
 \|\mathbf 1_X D_\rho\|_{L^2(\rho)\to L^2(\gamma)}
       \lesssim D^{-1/4}\qquad(\rho=\gamma,\mu).
\end{equation}
\end{proposition}

To absorb row-dependent wave growth we will replace $K_*=\chi_*(L)$ by
an operator whose spectral cutoff varies with the output point $x$. The
next lemma bounds the resulting difference for both $\gamma$ and $\mu$,
so that we can return to $K_*$ once the row-dependent operator is
controlled.

\begin{lemma}[Comparison of row-dependent cutoffs]\label{lem:exchange}
Let $\phi(u)=\chi_*(M u^2)$, so that $K_*$ is the kernel of
$\phi(h\sqrt L)$. For each $x\in\R^n$, let $\phi_x\colon[0,\infty)\to\R$
be continuously differentiable on $[0,1]$ and vanish on
$[1/\sqrt 2,\infty)$, with $(x,u)\mapsto\phi_x'(u)$ measurable and
bounded on $\R^n\times[0,1]$. Let $\mathcal K(x,y)$ be the kernel of
$\phi_x(h\sqrt L)$ evaluated at the row $x$, freezing the cutoff
parameter. Then as integral operators against $\rho\in\{\gamma,\mu\}$,
\[
 \|\mathcal K-K_*\|_{L^2(\rho)\to L^2(\gamma)}
 \le \sup_{x\in\R^n,\,u\in[0,1]}|\phi_x'(u)-\phi'(u)| .
\]
\end{lemma}

\begin{proof}
For $0\le u\le1$ let $\mathcal P_{\rho,u}$ integrate the Gaussian
Hermite projection kernel through level $\lfloor M u^2\rfloor$ against
$\rho$. Its norm from $L^2(\rho)$ to $L^2(\gamma)$ is at most one by
matching, since $\lfloor M u^2\rfloor\le M$. Both $\phi_x$ and $\phi$
vanish on $[1/\sqrt 2,\infty)$, because $\chi_*$ vanishes on
$[105M/256,\infty)$ by \eqref{loc:cutoff}. Integrating the derivative
on each Hermite level therefore gives, for every $f\in L^2(\rho)$,
\[
 ((\mathcal K-K_*)f)(x)=
 -\int_0^1(\phi_x'(u)-\phi'(u))(\mathcal P_{\rho,u}f)(x)\,du .
\]
The dependence on the row now enters only through a bounded scalar
factor. Minkowski's inequality gives the claimed bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:waves}]
We may assume $\delta$ is below a small absolute constant, since
otherwise $X=\varnothing$ suffices. Thus $M\ge d^2D^2/\sigma^2$
and $d=o(M)$. We abbreviate the operator norm in \eqref{wv:goal}
by $\|\cdot\|_{\rho\to\gamma}$ and multiply kernels by scalar
functions of $(x,y)$ pointwise.

\subsubsection*{Finite propagation and Schur multipliers}

Let $C_t=\cos(th\sqrt L)$ on $L^2(\gamma)$. It is a contraction, and
\begin{equation}\label{wv:support}
 \mathbf 1_A C_t\mathbf 1_B=0
 \quad\text{if}\quad \operatorname{dist}(A,B)>h|t|.
\end{equation}
For finite propagation of Ornstein--Uhlenbeck waves see
\cite[Theorems~4.7 and~5.4]{Wave}. We include the energy argument to fix the speed
in our normalization. For $f\in C_c^\infty(\R^n)$ let
$u(\tau)=\cos(\tau\sqrt L)f$ and let $r$ be the distance to $\supp f$.
Then $u_{\tau\tau}+Lu=0$ and $u_\tau(0)=0$. Choose a bounded
nondecreasing smooth function $\zeta$ with bounded derivative, zero on
$(-\infty,0]$ and positive on $(0,\infty)$. For $\tau\ge0$,
\begin{align*}
 &\frac{d}{d\tau}\int \zeta(r-\tau)(|u_\tau|^2+|\nabla u|^2)\,d\gamma\\
 &\quad=-\int \zeta'(r-\tau)\bigl(|u_\tau|^2+|\nabla u|^2
       +2\Re(\overline{u_\tau}\nabla r\cdot\nabla u)\bigr)\,d\gamma
 \le 0 .
\end{align*}
Here $|\nabla r|\le1$ almost everywhere. The spectral formula gives
$Lu\in L^2(\gamma)$ and $u,u_\tau$ in the form domain of $L$, so
Gaussian integration by parts with the bounded Lipschitz weight is valid.
Since the energy starts at zero, $\partial_\xi u(\xi)$ vanishes on $\{r>\tau\}$
for $0\le \xi\le\tau$. Integrating in time gives the same conclusion
for $u(\tau)$. Equation~\eqref{wv:support} follows by evenness in
time and approximation of inputs supported in $B$ by smooth functions
compactly supported in arbitrarily small open enlargements of $B$.

To convert a scalar estimate on the propagation region into an
operator bound we use Schur multipliers. Write
$\|F\|_{\mathcal A}$ for the total variation of the finite measure
$\nu$ in $F(u)=\int e^{i\xi u}\,d\nu(\xi)$. A factor
$F(b(y)-b(x))$ for a real scalar field $b$ acts on an operator by
integrating the input phase $e^{i\xi b(y)}$ and output phase
$e^{-i\xi b(x)}$ against $\nu$. The resulting norm is at most
$\|F\|_{\mathcal A}$ times the initial norm, even for distinct input
and output measures. For several factors the multiplier norm is
bounded by the product of their $\mathcal A$ norms.
For smooth $F$ with $F,F''\in L^1(\R)$,
Fourier inversion gives
\[
 \|F\|_{\mathcal A}\lesssim \|F\|_1+\|F''\|_1
\]
by integrating separately on $|\xi|\le1$ and $|\xi|>1$.
Translations and nonzero dilations of the argument preserve
$\|\cdot\|_{\mathcal A}$. Constants belong to this algebra, and the power
series gives $\|\exp F\|_{\mathcal A}\le\exp(\|F\|_{\mathcal A})$.

A wave need not have a function as its kernel. Each multiplier
in \eqref{wv:multipliers} below is a finite sum $Z(x,y)=\sum_\nu u_\nu(x)v_\nu(y)$ with
$u_\nu$ continuous off $\{P=0\}$ and $v_\nu$ polynomial. On polynomial
inputs $q$ we define
\[
            (Z C_t)q=\sum_\nu u_\nu C_t(v_\nu q).
\]
We estimate this expression using bounded Schur multipliers that agree
with $Z$ near the pairs allowed by \eqref{wv:support}.

To justify this replacement, first restrict both variables to compact
sets away from $\{P=0\}$ and split according to the signs of $P$.
On each rectangle the scalar fields in the Fourier representations
are continuous. Partition each side into finitely many cells of
diameter at most $\eta$, and replace the fields by their values at
representatives. For a measurable row restriction, take representatives
in the restricted cells. The separated products converge in operator
norm as $\eta\downarrow0$, as do the Fourier replacements by uniform
convergence of each fixed phase and dominated convergence against
the finite measures. By \eqref{wv:support}, any nonzero block has
representatives at distance at most $h|t|+2\eta$. The scalar bounds
extend to the closures of the restricted sets by continuity, and the
cutoffs leave a strict margin. Compactness therefore gives agreement
on all such blocks for sufficiently small $\eta$.

Now exhaust the input by compact sets away from the Gaussian null set
$\{P=0\}$. Since $v_\nu q\in L^2(\gamma)$ and $u_\nu$ is bounded on
each compact output set under consideration, the original expression
converges in $L^2$ there. Exhausting the output and using the uniform
norm bound gives the estimate on polynomials, hence by density on
$L^2(\gamma)$.

\subsubsection*{A polynomial correction for the logarithmic slopes}

Let $\kappa>0$ be a small absolute constant to be chosen below, and
take $C_{\mathrm r}=C_{\mathrm r}(\kappa)$ as in
Lemma~\ref{lem:slopes}. Outside a set of Gaussian measure
$O_\kappa(\delta)$ we have $P(x)\ne0$, $v(x)-\log|P(x)|\le1$ and
\begin{equation}\label{wv:cost}
 \sum_{k\ge0}\frac{U_k(x)}{\Lambda_k}\le\kappa,\qquad
 U_k(x)=\log\sup_{|z|\le \varrho_k}
       \left(\frac{|P(x+z)|}{|P(x)|}e^{-g_k(x)\cdot z}\right).
\end{equation}
The identity $g_k=\sum_{j\ge k}\nabla(w_j-w_{j+1})$ suggests
compensating for the linear growth of $P(y)/P(x)$ with the factor
$\exp(w_k(x)-w_k(y))$. We need a single polynomial correction for
all wave times. We therefore truncate the Hermite expansion of each
increment $w_j-w_{j+1}$ and approximate its exponential by an even power.

The truncation degree $m_j$ must be large enough to suppress the
Hermite tail, which decays at rate $\varrho_j^2$. The exponent $N_j$
must grow with $\varrho_j/\ell$ so that the approximation improves
on smaller balls. Dividing this exponent by $D^8$ limits the growth
of the polynomial on larger balls. We start at
$\varrho_{j_0}\ge\ell D^{20}$ to keep $N_{j_0}\ge D^{12}$ while
omitting only $O(\log D)$ increments. More precisely, take the first
such $j_0$, which satisfies $2^{j_0}\asymp D^{21}/\sigma=o(d)$
and hence $j_0\le J$ for large $d$. For $j_0\le j\le J$ put
\begin{align*}
 m_j&=\lceil D^2/\varrho_j^2\rceil,&
 p_j&=\sum_{i=0}^{m_j} E_i(w_j-w_{j+1}),&
 N_j&=2\left\lceil\frac{\varrho_j}{2\ell D^8}\right\rceil .
\end{align*}
Here $E_i$ projects onto Hermite level $i$. Define
the differences $t_j(x,y)=p_j(y)-p_j(x)$ and the corrected ratio by
\[
 \mathcal R(x,y)=\prod_{j=j_0}^J(1-t_j(x,y)/N_j)^{N_j},\qquad
 B(x,y)=\frac{P(y)}{P(x)}\mathcal R(x,y).
\]
The even powers ensure $\mathcal R\ge0$ and $\mathcal R(x,x)=1$.
Since $\varrho_J\le C_{\mathrm r}\delta\sigma/D=o(1)$ and
$\varrho_j/\ell\ge D^{20}$, we have $m_j\asymp D^2/\varrho_j^2$
and $N_j\asymp\varrho_j/(\ell D^8)$. Thus
\begin{equation}\label{wv:budget}
 \deg_y\mathcal R\le\sum_j N_j m_j
 \lesssim\sum_j\frac1{\ell D^6\varrho_j}
 \lesssim\frac1{\ell^2 D^{26}}=\frac{M\sigma^2}{D^{28}}=o(M).
\end{equation}
Thus two copies of the corrected ratio and a cutoff of degree at most
$M/2$ stay within degree $M$, allowing transfer from $\rho$ to $\gamma$
in \eqref{wv:integrated}.

To control Taylor expansions on the balls define
\[
 b_j^2=\sum_{m=1}^{m_j}(2m_j)^{1-m}|\nabla^m p_j|^2,\qquad
 e_j=|\nabla p_j-(g_j-g_{j+1})|.
\]
Then
\begin{equation}\label{wv:energy}
 \gamma\sum_j b_j^2\lesssim d/\ell,\qquad
 \gamma\sum_j e_j^2\lesssim e^{-2D^2}d/\ell .
\end{equation}
For the first bound, $\gamma|\nabla^m p_j|^2\le
m_j^{m-1}\gamma|\nabla p_j|^2$ by Hermite expansion. Projection
decreases gradient energy, and the slope increments have total energy
$O(d/\ell)$ by Lemma~\ref{lem:slopes}. For the second, on each Hermite
level $i>m_j$ the omitted multiplier has modulus at most
$e^{-\varrho_j^2 i}$. For fixed $i$, the sum of the squares of these
bounds over $j$ with $i>m_j$ is $O(e^{-2D^2})$, since
$\varrho_j^2 i>D^2$ and the successive arguments grow by a factor
of four. Summing over Hermite levels gives the second estimate by
$\gamma|\nabla v|^2\lesssim d/\ell$.

Let $X$ be the set retained in \eqref{wv:cost}, including the bound on
$v-\log|P|$, with the additional restriction
\begin{equation}\label{wv:good}
 \sum_{j=0}^J|g_j-g_{j+1}|^2+
 \sum_{j=j_0}^J(b_j^2+e^{D^2}e_j^2)\le\ell^{-2}.
\end{equation}
By \eqref{sl:energy}, \eqref{wv:energy} and Markov's inequality,
this restriction excludes a set of Gaussian measure $O(d\ell)$, so
$\gamma(X^c)\lesssim_\kappa\delta$.
For $x\in X$ and $|y-x|\le\varrho_k$, Taylor's formula gives
\begin{align}
 |t_j|&\le b_j\varrho_k e^{C D\varrho_k/\varrho_j}, \label{wv:taylor}\\
 |t_j-\nabla p_j(x)\cdot(y-x)|
 &\le C b_j\varrho_k(D\varrho_k/\varrho_j)e^{C D\varrho_k/\varrho_j}. \notag
\end{align}
Here we used $|\nabla^m p_j|\le b_j(2m_j)^{(m-1)/2}$ and
$\sqrt{2m_j}\lesssim D/\varrho_j$.

\subsubsection*{Operator bounds from finite propagation}

Working with Gaussian inputs on $L^2(\gamma)$, we estimate the Schur
products of $C_t$ with the multipliers
\begin{equation}\label{wv:multipliers}
 1-B,\qquad (1-B)^2,\qquad t_j\quad(j_0\le j\le J).
\end{equation}
On $\Lambda_k/2\le |t|\le\Lambda_k$, each extra convolution of the
cutoff with the uniform law of radius $1/\Lambda_k$ reduces the
Fourier amplitude by a fixed factor. We therefore estimate the
logarithm of the operator norm and sum with weights $1/\Lambda_k$.
Put $W_k=\varrho_k/\ell$ for every $k\ge0$,
$k_1=\lceil2\log_2 M\rceil$ and $l_D=\lceil14\log_2 D\rceil$.
For $k\le k_1$ and $|t|\le\Lambda_k$, split the indices
$j_0\le j\le J$ into
\[
 F_k=\{j:j\ge k+l_D\},\qquad I_k=\{j:j< k+l_D\}.
\]
On the propagation ball the factors with $j\in F_k$ approximate
exponentials. The separation $\varrho_j/\varrho_k\ge D^{14}$
offsets the $D^8$ in $N_j$ and leaves a factor $D^{-6}$ in the
error. We treat the remaining factors as polynomials. To account
for them and for the missing slope increments, define
\[
 b(k)=
 \sum_{k\le j\le\min(J,\max(j_0,k+l_D))}
        |g_j-g_{j+1}|+\sum_{\substack{j\in I_k\\ j\ge k}} b_j .
\]
By \eqref{wv:good} and Cauchy--Schwarz,
\begin{equation}\label{wv:b}
 \sum_{k=0}^{k_1} b(k)\lesssim(\log D)\sqrt D/\ell ,
\end{equation}
since each summand occurs in $O(\log D)$ sums and $J=O(D)$.

We estimate $B^q$ for $q=1,2$ on any set of
rows in $X$ with $U_k\le U$ and $b(k)\le b$. All pointwise bounds
below concern $|y-x|\le\varrho_k$, which suffices by \eqref{wv:support}.
For $j\in F_k$, \eqref{wv:taylor} gives
$|t_j|\le2b_j\varrho_k\le 2 W_k$ and $|t_j|/N_j\lesssim D^{-6}$.
Factor
\[
 (1-t_j/N_j)^{qN_j}
   =e^{-q t_j}\exp\bigl(qN_j(\log(1-t_j/N_j)+t_j/N_j)\bigr).
\]
For the second factor extend its logarithm by multiplying it by a
smooth cutoff equal to one for $|t_j|\le3W_k$ and zero for
$|t_j|\ge4W_k$. After scaling by $W_k$, the function and its first
two derivatives are $O(W_k^2/N_j)$ by the Taylor expansion at zero.
The product of the second factors thus has Schur norm at most the
exponential of
\begin{equation}\label{wv:small}
 C W_k^2\sum_{j\in F_k}N_j^{-1}\lesssim W_k D^{-6}.
\end{equation}
The last inequality follows by summing $N_j^{-1}\le 2^{k-j}D^8/W_k$
over $2^{j-k}\ge D^{14}$.

Combine the first factors with the power of $P(y)/P(x)$. After
splitting signs, the result up to sign is $\exp(q(\psi(y)-\psi(x)))$
where $\psi=\log|P|-\sum_{j\in F_k}p_j$. On the propagation ball,
\begin{equation}\label{wv:slope}
 \psi(y)-\psi(x)\le U+\varrho_k b+C W_kD^{-6}.
\end{equation}
To see the cancellation, sum $\nabla(w_j-w_{j+1})$ over $F_k$.
The sum telescopes to $g_k$ up to missing increments of total norm
at most $b(k)$. By \eqref{wv:good} and \eqref{wv:taylor}, the
projection and Taylor errors in the differences sum to at most
$C W_k(\sqrt D e^{-D^2/2}+D^{-13})$. Subtracting the resulting
linear term in \eqref{wv:cost} yields \eqref{wv:slope}.
If $A$ is the right side of \eqref{wv:slope}, the scalar function
$e^{q u}$ can be cut off smoothly above $A+1$, with no change below
$A+1/2$. Its $\mathcal A$ norm is $O(e^{q A})$ by translation.
This gives the bound for the combined first factors and the ratio.

For $j\in I_k$, let
\[
 A_j'=\varrho_k e^{C D\varrho_k/\varrho_j}
     \begin{cases}
       \ell^{-1},& j<k,\\
       b,& j\ge k .
     \end{cases}
\]
By \eqref{wv:taylor}, $|t_j|\le A_j'$. Extend the identity function
using a smooth cutoff equal to one for $|t_j|\le 3A_j'/2$ and zero
for $|t_j|\ge2A_j'$. The
extension has $\mathcal A$ norm $O(A_j')$, with a zero bound obtained
by a limit of positive bounds. The binomial theorem then bounds the
Schur norm of $(1-t_j/N_j)^{qN_j}$ by $(1+C A_j'/N_j)^{qN_j}$.
The sum of the logarithms is controlled by
\begin{equation}\label{wv:large}
 \sum_{j\in I_k}N_j\log(1+C A_j'/N_j)
       \lesssim W_kD^{-6}+(\log D)\varrho_k b.
\end{equation}
The exponential in $A_j'$ contributes at most
$C N_j D\varrho_k/\varrho_j\lesssim W_k D^{-7}$ per index on the
left, and there are at most $2D+1$ indices for sufficiently large $d$.
For $j<k$ the remaining sum is bounded by
\[
 C W_k D^{-8}\sum_{m\ge1}2^{-m}\log(1+C D^8 2^m)
       \lesssim W_k D^{-8}\log D .
\]
For $j\ge k$ in $I_k$ each remaining term is bounded by
$C\varrho_k b$, and there are $O(\log D)$ of them, yielding
\eqref{wv:large}. A single $t_j$ in \eqref{wv:multipliers} has a
Schur extension of norm at most $C W_k$ for $j\in F_k$. For $j\in I_k$ use
$1+C A_j'\le (1+C A_j'/N_j)^{N_j}$.

For $k>k_1$ the slope $g_k$ vanishes, and we can use $U_k$ directly
for the logarithm of the absolute ratio as in \eqref{wv:slope}.
At these times it suffices to bound the full Taylor polynomial by
$|t_j|\le(C\Lambda_k)^{2m_j}$. In fact
$b_j\le\ell^{-1}\le\sqrt M$, $\sqrt{2m_j}\lesssim\sqrt M$, and
each degree $m$ term is bounded by $(C\Lambda_k)^m/m!$.
After cutting off each $t_j$ on this larger interval,
\eqref{wv:budget} bounds the product of the Schur norms of the
polynomial factors by $\exp(CM(1+k))$.

Collect these estimates in the nonnegative function
\begin{equation}\label{wv:A}
 A_k(x)=U_k(x)+
 \begin{cases}
  W_kD^{-6}+(\log D)\varrho_k b(k)+\log(1+W_k),& k\le k_1,\\
  M(1+k),& k>k_1 .
 \end{cases}
\end{equation}
For $m\in\Z_{\ge0}$ let $X_{k,m}=X\cap\{m\le A_k<m+1\}$.
On this set the estimates apply simultaneously with $U=m+1$
and, when $k\le k_1$, $b=(m+1)/(\varrho_k\log D)$. Expanding the powers
of $1-B$ and using the preceding Schur bounds gives, for each
multiplier $Z$ in \eqref{wv:multipliers},
\begin{equation}\label{wv:band}
 \|\mathbf 1_{X_{k,m}}(Z C_t)\|_{\gamma\to\gamma}
       \le C e^{C m}\qquad (|t|\le\Lambda_k).
\end{equation}
The constants in the exponent are absolute for all sufficiently large
$d$ with $C_{\mathrm r}$ fixed, since then $J\le 2D$.

Using \eqref{wv:cost}, \eqref{wv:b}, and $2^{k_1}\ge M^2$ we obtain
on $X$
\begin{align}
 \sum_{k\ge0}\frac{A_k}{\Lambda_k}
 &\le \kappa+
  C\left(
   \frac{h\log M}{\ell D^6}
   +\frac{h\sqrt D(\log D)^2}{\ell}
   +\frac{h(1+\log D)}{\ell}
   +\frac{\log M}{M}
   \right) \notag\\
 &\le \kappa+o(1).                                         \label{wv:sum}
\end{align}
For the term $\log(1+W_k)$ split the sum at $\Lambda_k=\ell/h$
and use the geometric tail. The hypothesis $\log M\le D^4$ controls
the accumulated $W_k D^{-6}$ term in the first range.

For short times we need the norm itself to be small. Call an index $k$ short if
$W_k=h\Lambda_k/\ell\le1/12$. Then $k\le k_1$ and all correction
indices belong to $F_k$, since $\varrho_{j_0}/\varrho_k\ge12D^{20}$.
On the ball of radius $\varrho_k$ at $x\in X$,
\[
 \left|\frac{P(y)}{P(x)}-1\right|
 \le e\sum_{m=1}^d \frac{W_k^m}{m!}
 \le e(e^{W_k}-1)<1/2 .
\]
This uses $|\nabla^mP(x)|\le\ell^{-m}V_\ell(x)$.
Hence signs agree and the absolute value of the log ratio is
$O(W_k)$. Also $|\sum_j t_j|\lesssim W_k$ by the Taylor and projection
errors used in \eqref{wv:slope}, since the gradient sum before
projection equals $g_{j_0}$ and $|g_{j_0}|\le\ell^{-1}$.
Thus $|\psi(y)-\psi(x)|\lesssim W_k$. A smooth extension of $e^u-1$
supported on a fixed enlargement of this interval has $\mathcal A$
norm $O(W_k)$ by rescaling. By \eqref{wv:small}, the product of the
remaining exponentials differs from one by $O(W_kD^{-6})$ in Schur
norm. Hence $1-B$ and $(1-B)^2$ have Schur extensions of norm
$O(W_k)$ and $O(W_k^2)$, respectively, on the propagation region.
Together with the $O(W_k)$ bound for each $t_j$, this yields
\begin{equation}\label{wv:short}
 \|\mathbf 1_X(Z C_t)\|_{\gamma\to\gamma}
     \lesssim W_k\qquad(|t|\le \Lambda_k,\ W_k\le 1/12).
\end{equation}

\subsubsection*{A cutoff adapted to the propagation bounds}

The bound \eqref{wv:band} can grow exponentially in $A_k(x)$.
To offset this growth we smooth the spectral cutoff separately at
each output point $x$. Equation~\eqref{wv:sum} limits the resulting
widening of its support, while \eqref{wv:short} lets us leave short
times out of the construction. The latter keeps the change in the
operator small enough to return to the common cutoff.

Recall the common cutoff of \eqref{loc:cutoff} in the wave variable,
\begin{equation}\label{wv:common}
             \phi(u)=\chi_*(M u^2),\qquad
             \phi(h\sqrt L)=\chi_*(L).
\end{equation}
The total convolution radius in relative degree is at most $9/256$.
Thus $\phi$ is even, equals one on $[-0.53,0.53]$ and vanishes for
$|u|\ge0.67$. Differentiating the fixed smooth density in
\eqref{loc:cutoff} before taking the remaining probability averages
and composing with $u^2$ gives uniform bounds on derivatives of
each fixed order. In particular, integration by parts gives
$\int_{\R}(1+|t|)|\widehat\phi(t)|\,dt\lesssim1$.

For each $x\in X$ and each $k$ with $W_k>1/12$ and $A_k(x)\ge1$,
convolve $\phi$ with $\lceil C_1 A_k(x)\rceil$ centered uniform probability measures
of radius $1/\Lambda_k$. Denote the result by $\phi_x$. The sum of all
radii is at most $(C_1+1)\sum_k A_k(x)/\Lambda_k$. Choose $C_1$ a
large absolute constant depending on the exponent in \eqref{wv:band},
then $\kappa$ small enough in \eqref{wv:sum} that this bound
is less than $0.02$ for sufficiently large $d$. This fixes $\kappa$ as
an absolute constant, so $\gamma(X^c)\lesssim\delta$.
The independent translations sum absolutely, and finite approximations
give measurability in $x$. The resulting even cutoff equals one on
$[-1/2,1/2]$ and vanishes for $|u|\ge1/\sqrt2$. By \eqref{wv:sum}
the total variance of the translations is at most
\[
 C\sum_{W_k>1/12}\frac{A_k(x)}{\Lambda_k^2}
 \lesssim\frac h\ell\sum_{k\ge0}\frac{A_k(x)}{\Lambda_k}
 \lesssim h/\ell .
\]
Taylor's theorem on $\phi'$ and the zero mean of the translations
give $\sup_{x\in X,u\in\R}|\phi_x'(u)-\phi'(u)|\lesssim h/\ell$.

Let $\mathcal K(x,y)$ be the kernel of $\phi_x(h\sqrt L)$ evaluated
at the row $x$, freezing the cutoff parameter, and take $\phi_x=\phi$
off $X$. Since each $\phi_x$ is smooth and vanishes on
$[1/\sqrt2,\infty)$, applying Lemma~\ref{lem:exchange} to the
derivative bound above gives, for $\rho\in\{\gamma,\mu\}$,
\begin{equation}\label{wv:exchange}
 \|\mathcal K-K_*\|_{\rho\to\gamma}\lesssim h/\ell .
\end{equation}

Use the convention $\phi(u)=\int_{\R}\widehat\phi(t)\cos(tu)\,dt$.
The added factors in $\widehat\phi_x$ are $\sin(t/\Lambda_k)/(t/\Lambda_k)$.
Their absolute values are bounded by one, and uniformly below one on
$\Lambda_k/2\le|t|\le\Lambda_k$. With $C_1$ sufficiently large this
gives, for $x\in X$ and $W_k>1/12$ in this time interval,
\begin{equation}\label{wv:decay}
 |\widehat\phi_x(t)|\le C|\widehat\phi(t)|e^{-C_2 A_k(x)}
\end{equation}
with $C_2$ larger than the exponent constant in \eqref{wv:band}
by at least two. The factor $C$ accounts for $A_k<1$.

We now pass from a matching input law $\rho\in\{\gamma,\mu\}$ to
Gaussian space and integrate the wave bounds \eqref{wv:band} and
\eqref{wv:short}. For every $Z$ from \eqref{wv:multipliers} the
resulting operator satisfies
\begin{equation}\label{wv:integrated}
 \|\mathbf 1_X Z\mathcal K\|_{\rho\to\gamma}
       \lesssim h/\ell .
\end{equation}
It is essential to use moment matching before Fourier inversion.
For fixed $x\in X$, \eqref{wv:budget} gives
\[
 \deg_y\bigl(Z(x,y)\mathcal K(x,y)\bigr)
       \le M/2+2\Bigl(d+\sum_j N_jm_j\Bigr)\le M .
\]
For $f\in L^2(\rho)$ the polynomial $q=f^{[M]}$ satisfies
$\|q\|_{2,\gamma}\le\|f\|_{2,\rho}$ and $\gamma(pq)=\rho(pf)$ for
all $p$ of degree at most $M$. Replacing $f\,d\rho$ by $q\,d\gamma$
and expanding $Z$ into a finite sum of separated factors gives
\[
 \int Z(x,y)\mathcal K(x,y) f(y)\,d\rho(y)
    =\int_{\R}\widehat\phi_x(t)\,((Z C_t)q)(x)\,dt .
\]
Here the waves act on polynomials times $q$, with finite Hermite
expansions. Their degrees may exceed $M$ since all remaining
operations use the Gaussian law. This verifies the identity pointwise
on $X$ even for a singular input law.

Partition time into $|t|\le1$ for $k=0$ and
$\Lambda_k/2<|t|\le\Lambda_k$ for $k\ge1$. On the short intervals use
\eqref{wv:short}, $|\widehat\phi_x|\le|\widehat\phi|$ and
$W_k\le (h/\ell)(1+2|t|)$. On the other intervals sum
\eqref{wv:band} against \eqref{wv:decay} over $m\ge0$. The series
is geometric, so the integrand has $L^2(\gamma)$ norm at most
$C|\widehat\phi(t)|\|q\|_{2,\gamma}$. These intervals have
$|t|>\ell/(24h)$, since $k=0$ is short for large $d$.
Integrating the norms on both ranges gives the bound in
\eqref{wv:integrated}, since their sum is at most
\[
 C\frac h\ell\|q\|_{2,\gamma}
        \int_{\R}(1+|t|)|\widehat\phi(t)|\,dt
 \lesssim \frac h\ell\|q\|_{2,\gamma}.
\]

\subsubsection*{From the corrected ratio to the sign difference}

With \eqref{wv:integrated} established for $\rho\in\{\gamma,\mu\}$,
the remaining Schur-multiplier steps act directly from $L^2(\rho)$ to
$L^2(\gamma)$. On pairs with opposite signs we express $1$ in terms of
$1-B$ and $(1-B)^2$ using bounded multipliers. To do so we first
restrict $t_j$ to intervals on which $\log\mathcal R$ is the sum
of a separated difference and an error with small Schur norm.
Let $\chi$ be the normalized autocorrelation of a real smooth nonzero
function supported in $[-1/2,1/2]$. Then $\chi(0)=1$ and $\chi$ is
supported in $[-1,1]$.
Its Fourier density is a positive constant times the squared modulus
of the Fourier transform of that function. Thus its Fourier measure
is a probability with finite first absolute moment. Put
\[
 \Xi(x,y)=\prod_{j=j_0}^J \chi(t_j(x,y)/N_j^{1/4}).
\]
Each factor is a Schur contraction. Since
$1-e^{iu}=-iu\int_0^1 e^{i\alpha u}\,d\alpha$, a telescoping expansion
and \eqref{wv:integrated} give
\begin{align}
 \|\mathbf 1_X(1-\Xi)\mathcal K\|_{\rho\to\gamma}
 &\lesssim\sum_j N_j^{-1/4}
                   \|\mathbf 1_X t_j\mathcal K\|_{\rho\to\gamma}
 \lesssim D^{-3}h/\ell .                                    \label{wv:gate}
\end{align}
The last inequality uses $N_j\ge 2^{j-j_0}D^{12}$.

On the support of $\Xi$ each $1-t_j/N_j$ is positive, so
\[
 \log\mathcal R=-\sum_j t_j+\sum_j L_j(t_j),\qquad
 L_j(u)=N_j\bigl(\log(1-u/N_j)+u/N_j\bigr).
\]
Extend $L_j$ using a smooth cutoff at radius $2N_j^{1/4}$ which
equals one through $N_j^{1/4}$. Rescaling as in \eqref{wv:small} gives
$\|L_j\|_{\mathcal A}\lesssim N_j^{-1/2}$. Consequently the Schur
norm of $\sum_j L_j(t_j)$ is at most
$\omega=C\sum_j N_j^{-1/2}=o(1)$.

On pairs with opposite nonzero signs and $\Xi\ne0$, put
$r=|P(y)/P(x)|\mathcal R(x,y)$, so $1-B=1+r$. We use the identity
\[
 1=(1-B)+(1-B)^2 F(\log r),\qquad
 F(u)=-\frac{e^u}{(1+e^u)^2}.
\]
The function $F$ is holomorphic for
$|\Im u|<\pi$ and decays exponentially at both real ends uniformly
on $|\Im u|\le1$. Shifting the contour to $\Im u=\pm1$ gives
$|\widehat F(\xi)|\lesssim e^{-|\xi|}$. Set
$\psi_0=\log|P|-\sum_j p_j$ off the zero set, arbitrarily extended
to that set. On the indicated pairs
\[
 \log r=\psi_0(y)-\psi_0(x)+\sum_j L_j(t_j).
\]
In the Fourier representation of $F$ the first difference gives
unit phases on the two sides. The exponential of the remaining sum
has Schur norm at most $e^{|\xi|\omega}$ by the power series.
Integration gives a Schur multiplier of bounded norm agreeing with
$F(\log r)$ on all required pairs.

Multiply the identity by $\mathbf 1_X\Xi\mathcal K$ on each of the
two rectangles of opposite nonzero signs. On $P(y)=0$ we have
$1-B=1$, and $s_y-s_x$ has Schur norm at most two by separation
for every allowed tie convention. Equal nonzero signs make no
contribution, and $P(x)\ne0$ on $X$. Combining \eqref{wv:integrated}
with \eqref{wv:gate} gives
\[
 \|\mathbf 1_X(s_y-s_x)\mathcal K\|_{\rho\to\gamma}
     \lesssim h/\ell .
\]
By \eqref{wv:exchange}, replacing $\mathcal K$ by $K_*$ changes the
operator norm by at most $O(h/\ell)$ even after multiplication by
$s_y-s_x$. Since $h/\ell=\sigma/D\lesssim D^{-1/4}$ and
$\gamma(X^c)\lesssim\delta$, we obtain \eqref{wv:goal}.
\end{proof}

\section{A distinguished direction from the spatial jet}\label{sec:jets}

On $E=\{|a_*|\le1/2\}$, of Gaussian measure $O(dDh)$, we seek
a direction along which $P$ may vary rapidly. We take the normal
to a level set of a scalar function $\Phi$. Integration over the
levels in Section~\ref{sec:tangent} requires a lower bound on
$|\nabla\Phi|$. The normal displacement in Section~\ref{sec:transport}
requires small higher derivatives at scale $h$ even after division
by $|\nabla\Phi|$. We obtain both bounds by projecting a normalized
spatial jet and choosing its radius according to the distribution
of its mass among derivative orders.

\paragraph{Choice of scales.}
Throughout this section and Sections~\ref{sec:tangent}
and~\ref{sec:transport}, $d$ is sufficiently large and
\begin{equation}\label{jets:range}
 M\ge C d^5D^{480},\qquad h=M^{-1/2}\le d^{-5/2}D^{-240}.
\end{equation}
For $1\le T\le4D$ set
\begin{equation}\label{jets:parameters}
 a=D^{12},\qquad b=C_1Th,\qquad r_0=D^{80}h,\qquad
 m=16d^2,\qquad \omega=d^{-1}D^{-72},
\end{equation}
where $C_1=128$. We will choose one $r$ in
$[dD^{120}h,2dD^{120}h]$. The degree bound $m$ and derivative
parameter $\omega$ enter the displacement estimate in
Section~\ref{sec:transport}. Table~\ref{tab:jets-scales} collects the
scales used in this argument.

\begin{table}[tbp]
\caption{Scales for the high moment bound. Section~\ref{sec:tangent}
fixes the absolute constant $C_0$ in $t_0$.}
\label{tab:jets-scales}
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Value or order & Role \\
\midrule
$h$ & $M^{-1/2}$ & Hermite localization scale \\
$H$ & $C_*Dh$ & Full jet defining $E$ \\
$b$ & $128Th$ & Spatial scale for normal derivatives \\
$a$ & $D^{12}$ & Gain for each tangential derivative \\
$t_0$ & $C_0ab$ & Comparison with a polynomial jet \\
$r_0$ & $D^{80}h$ & Support of the smooth cutoff \\
$R$ & $r/D^{22}$ & Local graphs of the level curves \\
$R_1$ & $r/D^{12}$ & Complex angular bidisk \\
$r$ & $\asymp dD^{120}h$ & Spatial jet defining $\Phi$ \\
\bottomrule
\end{tabular}
\end{table}

The powers of $D$ separate the scales uniformly in $T$.
We have $h\le b\lesssim H$ and $H=o(ab)$. In the list
\[
                ab,\quad r_0,\quad R,\quad R_1,\quad r,\quad d^{-1/2}
\]
each term is $o(1)$ times the next as $d$ grows.
The radius $r_0$ localizes the direction estimates to a set of measure
$O(dr_0)$ while keeping the gradient of the outer cutoff bounded
by $C/r_0$. The larger radius $r$ supplies a factor $h/r$ for each
additional derivative of the displacement, but also increases our
bound on $1/|\nabla\Phi|$. Combined with the intersection count in
Section~\ref{sec:tangent}, the latter bound contributes
$O(d^{5/2}hD^{137})$ relative to $dh$.
Condition~\eqref{jets:range} makes this $O(D^{-103})$ and ensures
$dr_0^2\le dr^2\le4d^{-2}D^{-240}\le1$.

\paragraph{The coordinate.}
Recall the spatial jet $R_r=(r^j\nabla^jP)_{j=0}^d$,
$V_r=|R_r|$, $u_r=R_r/V_r$ and $\theta_r^2=1-P^2/V_r^2$.
We use Hilbert norms with ordered derivative indices.
The tensor square $u_r^{\otimes2}$ has a polynomial denominator
$V_r^2$ and preserves the size of the derivative up to a constant.
Since $u_r$ is orthogonal to each of its first derivatives,
$|\nabla(u_r^{\otimes2})|=\sqrt2\,|\nabla u_r|$.
Let $\Xi$ be a standard real Gaussian vector in the tensor square
of the value space of $R_r$, independent of $x\sim\gamma$. Set
\begin{equation}\label{jets:coordinate}
 \begin{aligned}
  \sigma&=r|\nabla u_r|,& B&=V_r^2,& A&=\langle \Xi,R_r^{\otimes2}\rangle,\\
  \Phi&=A/B,& Z&=\nabla\Phi,&
  q&=B^4|Z|^2=|B\nabla A-A\nabla B|^2 .
 \end{aligned}
\end{equation}
Thus $\Phi=\langle \Xi,u_r^{\otimes2}\rangle$, and the levels
$\Phi=v$ are given by $A-vB=0$ since the top derivative ensures
$B>0$. The degrees of $A,B,q$ are at most $2d,2d,8d$, respectively.
Subscripts $x,y$ on a field denote evaluation.
For $Z_x\ne0$ we clear the moving denominator in $\Phi_y-\Phi_x$
to obtain a polynomial displacement $t_x$ in $y$. The two polynomial
ratios below track changes in the denominator and gradient.
\begin{equation}\label{jets:ratios}
 \begin{aligned}
 \beta&=B_y/B_x,\qquad \zeta=q_y/q_x,\\
 t=t_x(y)&=\frac{A_y-\Phi_x B_y}{h|Z_x|B_x}
            =\beta\,\frac{\Phi_y-\Phi_x}{h|Z_x|}.
 \end{aligned}
\end{equation}
We write $\delta Y=x\cdot Y-\operatorname{div}Y$ for Gaussian
divergence in $x$, retaining all auxiliary indices. For fields
depending on $\Xi$ the norm $\|\cdot\|_p$ includes both $x$ and $\Xi$.

\begin{lemma}[Choice of the normal direction]\label{lem:direction}
One can choose $r$ and a measurable set $\mathcal Y$ of pairs $(x,\Xi)$
with $x\in E$ such that
\[
      \Pr\{x\in E,\ (x,\Xi)\notin\mathcal Y\}\lesssim dh.
\]
There exist a smooth cutoff $0\le\eta\le1$ equal to one on
$\mathcal Y$ and a smooth field $e$ of norm at most one. On a
neighborhood of $\supp\eta$ we have $Z\ne0$ and $e=Z/|Z|$.
Write $\Pi=I-ee^\top$ there. On $\supp\eta$,
\begin{equation}\label{jets:support}
 \theta_{r_0}\ge\tfrac12,\qquad
 \sigma\gtrsim(\sqrt d\,D)^{-1},\qquad
 r|Z|\gtrsim \sigma/D,\qquad |\Phi|\lesssim D .
\end{equation}
In particular $|Z|^{-1}\lesssim\sqrt d\,D^2 r$ on this support.
The fields satisfy
\begin{equation}\label{jets:orientation}
 \begin{aligned}
 \|\eta\nabla e\|_2^2&\lesssim D^2 d r_0/r^2,\\
 \|\nabla\eta\|_2^2+\|\eta\delta e\|_2^2
                     &\lesssim d/r_0+D^2d r_0/r^2 .
 \end{aligned}
\end{equation}
For $(x,\Xi)\in\mathcal Y$ we have $P_x\ne0$, and at $y=x$ the
following estimates hold for $k=j+2l\le100d^2$.
\begin{equation}\label{jets:displacement}
 \begin{aligned}
 t_x(x)&=0,\qquad h\nabla_y t_x(x)=e(x),\\
 h^k|\nabla_y^j L_y^l t|&\le(\omega/4)^{k-1}
                                                &&(k\ge2),\\
 h^k\big(|\nabla_y^jL_y^l(\beta-1)|
       +|\nabla_y^jL_y^l(\zeta-1)|\big)&\le(\omega/4)^k
                                                &&(k\ge1).
 \end{aligned}
\end{equation}
\end{lemma}

We use $ee^\top=ZZ^\top/|Z|^2$ in rational expressions on
$\{q>0\}$. The smooth extension in the lemma is only needed for
estimates with the cutoff.

\subsection{Gaussian divergence and powers of the number operator}

The coordinate involves only spatial derivatives, whereas the Hermite
cutoff also tests powers of $L=\delta\nabla$. Bounding the trace
in $L$ pointwise by the Hilbert norm of the Hessian would introduce
a factor $\sqrt n$. The following estimate allows us to pass from
spatial derivatives to powers of $L$ in $L^p(\gamma)$ with a bound
independent of the dimension.

\begin{lemma}[Gaussian divergence]\label{lem:divergence}
Let $Y$ be a smooth field on $\R^n$ with values in
$\R^n\otimes\mathcal H$, where $\mathcal H$ is a finite-dimensional
real Hilbert space. Suppose $Y$ and its derivatives have at most
polynomial growth. Then
\begin{equation}\label{jets:divergence}
 \|\delta Y\|_2^2
   =\|Y\|_2^2+\sum_{i,j}\int
       \langle\partial_iY_j,\partial_jY_i\rangle\,d\gamma
   \le\|Y\|_2^2+\|\nabla Y\|_2^2.
\end{equation}
For every power of two $p\ge2$,
\begin{equation}\label{jets:divp}
        \|\delta Y\|_p\lesssim p^3(\|Y\|_p+\|\nabla Y\|_p).
\end{equation}
The implicit constant is independent of $n$ and $\mathcal H$.
\end{lemma}

For fields depending on $\Xi$, we apply the lemma at fixed $\Xi$ and
integrate. Appendix~\ref{app:divergence} tracks the dependence on $p$
using Pisier's rotation argument for Meyer's inequality~\cite{Pisier}.
A dyadic estimate for the circle Hilbert transform suffices here.
Pichorides~\cite{Pichorides} gives the sharp scalar bound.

\subsection{Weighted moments of the coordinate derivatives}

The displacement divides a centered difference by $|Z_x|$, for which
\eqref{jets:support} gives only a lower bound of order $\sigma/(Dr)$.
We retain a factor $\sigma$ in each derivative of the centered numerator and
two such factors in derivatives of $r^2q$. This cancellation will
allow us to bound the higher derivatives after normalization.

For any radius $r>0$, abbreviate $u=u_r$, $V=V_r$, $\theta=\theta_r$
and put
\[
                  J^{(r)}_{j,l}=r^{j+2l}\nabla^j L^l .
\]

\begin{lemma}[Weighted derivative moments]\label{lem:moments}
Let $r>0$ satisfy $dr^2\le1$, and form $\sigma,B,A,\Phi,q$ as in
\eqref{jets:coordinate} at radius $r$. For every power of two $p\ge2$
and all integers $j,l\ge0$ with $k=j+2l\ge1$,
\begin{equation}\label{jets:moments}
\begin{aligned}
 &\left\|\frac{J^{(r)}_{j,l}P}{V}\right\|_p
     +\left\|\frac{J^{(r)}_{j,l}B}{B}\right\|_p\\
 &\quad +\left\|\frac{\theta\big(J^{(r)}_{j,l}A-
                           \Phi J^{(r)}_{j,l}B\big)}{\sigma B}\right\|_p
       +\left\|\frac{\theta J^{(r)}_{j,l}(r^2q)}
                                      {\sigma^2 B^4}\right\|_p
              \le (Cp^4)^k(Cdr)^{1/p}.
\end{aligned}
\end{equation}
In the third term $J^{(r)}_{j,l}$ acts on $A$ and $B$ with $\Phi$
held fixed.
\end{lemma}

\begin{proof}
The shift operator $S$ sends block $i+1$ of a jet to block $i$,
moving one derivative index into a new vector slot. It sets the
last output block to zero. Thus $S$ discards the initial scalar
and preserves the norm on the other blocks. In particular
$r\nabla R_r=SR_r$ and $|Su|=\theta$.
Contracting all jet indices gives the vector
$\lambda=r\nabla\log V=\langle u,Su\rangle$, so
\begin{equation}\label{jets:shift}
 r\nabla u=Su-u\otimes\lambda,\qquad
 |\lambda|^2+\sigma^2=\theta^2,\qquad
 |S^j u-u\otimes\lambda^{\otimes j}|\le j\sigma .
\end{equation}
For the last bound telescope the shifts, keeping the new indices
as tensor factors. Each shift and each multiplication by $\lambda$
has norm at most one.
The map $u\mapsto Su-u\otimes\langle u,Su\rangle$ is $4$-Lipschitz
on the unit ball. Differentiating this map and $\theta=|Su|$ gives
\begin{equation}\label{jets:sigma}
              r|\nabla\sigma|\le4\sigma,\qquad
              r|\nabla\theta|\le\sigma .
\end{equation}
The quantity $\sigma V^2$ is the norm of the array
$(R_r\wedge r\partial_iR_r)_i$, with the exterior norm for which an
orthonormal pair has wedge of norm one.
Choose $i_1,\ldots,i_d$ with $\partial_{i_1}\cdots\partial_{i_d}P\ne0$.
In $R_r\wedge r\partial_{i_d}R_r$, the coordinate for this index tuple
and its length-$(d-1)$ prefix has modulus
$(r^d\partial_{i_1}\cdots\partial_{i_d}P)^2$, a positive constant.
Thus $\sigma>0$, and its reciprocal grows at most polynomially.
The top block also gives $\theta>0$.
By \eqref{jets:shift} and \eqref{jets:sigma}, the four weights
\[
                  V,\quad B,\quad B\sigma/\theta,\quad
                           B^4\sigma^2/\theta
\]
have logarithmic gradients of norm at most $1/r,2/r,7/r,17/r$,
respectively.
All reciprocals and their derivatives have at most polynomial growth
for fixed $P,r$.
By Lemma~\ref{lem:jet}, $\gamma\theta^p\le\gamma\theta^2\lesssim dr$.

\smallskip
\noindent\emph{Cancellation in the spatial derivatives.}
For $j\ge1$, iterating the shift gives $r^j|\nabla^jR_r|\le V\theta$,
so the first two ratios in
\eqref{jets:moments} at $l=0$ are at most $2^j\theta$ each.
For the third ratio fix $x$ and hold $\Phi_x$ constant
during differentiation. The tensor projected by $\Xi$ is
\[
          r^j\nabla_y^j\big(R_r(y)^{\otimes2}
                                -u(x)^{\otimes2}B_y\big)\big|_{y=x}.
\]
In each product term, divide each factor by $V_x$ and replace
$S^i u$ by $u\otimes\lambda^{\otimes i}$.
The errors sum to at most $2j\sigma$ per term by \eqref{jets:shift}.
After replacement both tensors equal
$u^{\otimes2}\otimes\lambda^{\otimes j}$ up to index order, because
the two value slots in the expression for $B$ contract to $|u|^2=1$.
Cauchy--Schwarz bounds the norm of this contraction on the error
terms by the product of the tensor norms. Applying the Gaussian
moment bound
$\|\langle \Xi,\mathcal T\rangle\|_{L^p(\Xi)}\lesssim\sqrt p\,|\mathcal T|$
to the difference gives
\begin{equation}\label{jets:centered}
  \left\|\frac{r^j(\nabla^j A-\Phi_x\nabla^jB)}{B_x}
                  \right\|_{L^p(\Xi)}\le C^j\sqrt p\,\sigma
                       \qquad(j\ge1)
\end{equation}
at $x$. In $r(B\nabla A-A\nabla B)$ we may replace $A$
throughout by $A-\Phi_x B$ before applying $j$ spatial derivatives.
At $x$ the undifferentiated difference vanishes.
By the product rule and \eqref{jets:centered},
\[
 \left\|\frac{r^j\nabla^j[r(B\nabla A-A\nabla B)]}{B^2}
                \right\|_{L^p(\Xi)}
             \le C^{1+j}\sqrt p\,\sigma \qquad (j\ge0).
\]
Applying H\"older's inequality at exponent $2p$ to the derivatives
of the squared norm yields
\[
       \left\|\frac{r^j\nabla^j(r^2q)}{B^4}\right\|_{L^p(\Xi)}
                       \le C^{1+j}p\,\sigma^2 \qquad(j\ge0).
\]
Integrating in $x$ with $\gamma\theta^p\lesssim dr$ now gives
\eqref{jets:moments} for $l=0$.

\smallskip
\noindent\emph{Iteration in $L$.}
Fix one of the pairs
$(F,W)=(P,V),(B,B),(r^2q,B^4\sigma^2/\theta)$
and put $U_{j,l}=J^{(r)}_{j,l}F/W$.
Since $\nabla^j L=(L+j)\nabla^j$ and $L=\delta\nabla$,
\begin{align*}
 U_{j,l+1}&=r\delta U_{j+1,l}
       -r\nabla\log W\cdot U_{j+1,l}+jr^2 U_{j,l},\\
 r\nabla U_{j+1,l}&=U_{j+2,l}-U_{j+1,l}\otimes r\nabla\log W .
\end{align*}
The contractions use the new derivative index.
By \eqref{jets:divp} we obtain
\begin{equation}\label{jets:iteration}
 \|U_{j,l+1}\|_p\le Cp^3
  \big(\|U_{j+2,l}\|_p+\|U_{j+1,l}\|_p\big)+jr^2\|U_{j,l}\|_p .
\end{equation}
The last term is absent for $j=0$.
For nonzero spatial derivatives we have $j\le8d$, hence $jr^2\le8$.

For the centered expression write $B_{j,l}=J^{(r)}_{j,l}B$ and set
\[
 U_{j,l}=(J^{(r)}_{j,l}A-\Phi B_{j,l})/W,\qquad W=B\sigma/\theta .
\]
The multiplier $\Phi$ is fixed inside $J^{(r)}_{j,l}$ and varies
when we differentiate the whole quotient. Since $\nabla\Phi=Z$,
\begin{align*}
 U_{j,l+1}&=r\delta U_{j+1,l}
       -r\nabla\log W\cdot U_{j+1,l}+jr^2 U_{j,l}
       -rZ\cdot B_{j+1,l}/W,\\
 r\nabla U_{j+1,l}&=U_{j+2,l}-U_{j+1,l}\otimes r\nabla\log W
       -B_{j+1,l}\otimes rZ/W .
\end{align*}
By \eqref{jets:centered} with $j=1$, the conditional $L^p(\Xi)$
norm of $rZ/\sigma$ is at most $C\sqrt p$.
Since $B_{j+1,l}/B$ depends only on $x$ and $\theta\le1$, the two
new terms add at most $Cp^{7/2}\|B_{j+1,l}/B\|_p$ to the right
side of \eqref{jets:iteration}.

Fix $k$ and, for each $l$, maximize the four norms over
$1\le j+2l\le k$. The initial maximum at $l=0$ is at most
$C^{1+k}p(Cdr)^{1/p}$. At each increment of $l$ the maximum
increases by a factor of at most $Cp^{7/2}$, because the recurrence
never calls on the term of order zero. There are at most
$\lfloor k/2\rfloor$ increments, so
$1+(7/2)\lfloor k/2\rfloor\le4k$ yields \eqref{jets:moments}
for all $l$.
\end{proof}

\subsection{A lower bound on the gradient by choice of radius}

\begin{proof}[Proof of Lemma~\ref{lem:direction}]
If $\sigma$ is small, \eqref{jets:shift} says that $Su$ is close
to $u\otimes\lambda$. On the part of $E$ where $|P|/V_r$ is small,
$|\lambda|$ must then be close to one. This near invariance under a
shift of the derivative order forces the mass of the jet to spread
over many orders. We first select a radius that limits this spread.

Give index $i$ probability equal to the squared norm of block $i$
of $u_r$. Let $v_r$ be the variance of this index and let $\mathcal N$
multiply block $i$ by $i$. The factor $r^i$ in the jet gives
\[
   \frac{d}{d\log r}\langle u_r,\mathcal N u_r\rangle=2v_r .
\]
Since the mean lies in $[0,d]$, the integral of $v_r$ in $d\log r$
over our interval is at most $d/2$ for every $x$. We average
over this interval of logarithmic length $\log 2$ and over $x\in E$.
By Lemma~\ref{lem:jet}, $\gamma E\le(4/3)\gamma\theta_*^2\lesssim dDh$,
so Markov's inequality gives a single $r$ such that
\begin{equation}\label{jets:variance}
 \gamma(E\cap\{v_r>dD^2\})
      \le\frac{\gamma E}{2D^2\log 2}\lesssim dh/D .
\end{equation}

For each $r'\in\{r,r_0\}$ take $p$ to be the smallest power of two
at least $\max(2,1+\log(r'/h))$. Then $p\lesssim D$.
Require the pointwise norm of each ratio in \eqref{jets:moments}
at radius $r'$ to be at most $(C'p^4)^k$ for all $k=j+2l\ge1$.
Taking $C/C'\le e^{-2}$, Markov's inequality and a union bound
give a failure probability at most
\[
       Cdr'\sum_{k\ge1}(k+1)(C/C')^{kp}\lesssim dh .
\]
The condition for $P$ alone depends only on $x$. On $E$ the squared
norm of the noninitial part of $\mathcal J_H$ is at least $3P^2$,
so this condition implies
\[
 \frac{3P^2}{V_{r'}^2}
 \le\sum_{k\ge1}(k+1)(C'p^4H/r')^{2k}
 \lesssim (p^4H/r')^2.
\]
Thus $|P|/V_r\lesssim d^{-1}D^{-115}$ and $|P|/V_{r_0}\lesssim D^{-75}$.
In particular $|P|/V_r\le 1/d$ and $\theta_{r_0}\ge\sqrt3/2$
for all sufficiently large $d$.
We may discard the Gaussian null set $P=0$.

Return to \eqref{jets:shift} at the chosen radius $r$. If
$|\lambda|<1/2$, then $\sigma^2=1-P^2/V_r^2-|\lambda|^2\ge1/2$
for large $d$. Otherwise contract the new index of $S$ against
$\lambda/|\lambda|$ and denote the resulting operator by $S_0$.
It lowers the index by one and satisfies
\begin{align*}
 [S_0,\mathcal N]&=S_0,&
 \langle u,S_0u\rangle&=|\lambda|,\\
 |(S_0-|\lambda|I)u|&\le\sigma,&
 |(S_0^*-|\lambda|I)u|&\le\sqrt{1-|\lambda|^2}.
\end{align*}
The first error bound follows by contracting $r\nabla u$ in
\eqref{jets:shift}, and the second by expanding the square with
$\langle S_0^*u,u\rangle=|\lambda|$ and $\|S_0^*\|\le1$.
Subtracting the mean index from $\mathcal N$ and $|\lambda|I$
from $S_0$ leaves their commutator unchanged. Pairing it with $u$
and applying Cauchy--Schwarz yields
\[
 \tfrac12\le|\lambda|\le
     \sqrt{v_r}\left(\sigma+\sqrt{\sigma^2+P^2/V_r^2}\right).
\]
Outside the exception in \eqref{jets:variance},
$\sqrt{v_r}|P|/V_r\le D/\sqrt d=o(1)$. The displayed inequality
therefore forces $\sigma\ge c/(\sqrt d\,D)$.

\smallskip
\noindent\emph{The Gaussian projection.}
At each fixed $x$, the centered Gaussian vector $rZ/\sigma$ has
covariance of trace $r^2|\nabla(u^{\otimes2})|^2/\sigma^2=2$.
This alone controls the probability of a small gradient, even
when the covariance has rank one.
If $\nu_i$ are the covariance eigenvalues, apply Markov's inequality
to $\exp(-|rZ|^2/(\sigma^2\tau^2))$. For $\tau>0$ this gives
\[
  \Pr_\Xi\{|rZ|/\sigma\le \tau\}
    \le \exp(1)\prod_i(1+2\nu_i/\tau^2)^{-1/2}\lesssim\tau .
\]
Here the product before the inverse square root is at least
$1+2\sum_i\nu_i/\tau^2=1+4/\tau^2$.
Conditionally on $x$, $\Phi$ is standard normal as well.
Consequently the two requirements
\[
        r|Z|/\sigma\ge c/D,\qquad |\Phi|\le CD
\]
exclude a further set of pairs over $E$ of joint probability at most
$C\gamma E/D=O(dh)$. These probability bounds use the full law of
$\Xi$ at fixed $x$, before intersection with the derivative conditions.
Let $\mathcal Y$ consist of the pairs over $E$ satisfying all the
preceding requirements. It is measurable since the derivative tests
are countable.

\smallskip
\noindent\emph{The displacement.}
By \eqref{jets:ratios} and $\nabla A-\Phi\nabla B=BZ$,
$t_x(x)=0$ and $h\nabla_y t_x(x)=e(x)$ with $e=Z/|Z|$.
Using $\theta\ge1/2$ and $r|Z|\ge c\sigma/D$ at the retained points,
the bounds for the centered expression, $B$ and $r^2q$ give
\begin{align*}
 h^k|\nabla_y^jL_y^l t|
   &\le CD(C'p^4)^k(h/r)^{k-1} \qquad (k\ge2),\\
 h^k\big(|\nabla_y^jL_y^l(\beta-1)|
           +|\nabla_y^jL_y^l(\zeta-1)|\big)
   &\le CD^2(C'p^4)^k(h/r)^k \qquad (k\ge1)
\end{align*}
at $y=x$. In the last term we used $q_x=B_x^4|Z_x|^2$.
Since $p\lesssim D$ and $h/r\le d^{-1}D^{-120}$, dividing by the
respective bounds in \eqref{jets:displacement} gives at most
$C^kD^{49-44k}$ for $k\ge2$ and $C^kD^{2-44k}$ for $k\ge1$.
Both are at most one uniformly in the indicated orders for large $d$.

\smallskip
\noindent\emph{Localization of the unit normal.}
Take $\eta$ to be a product of smooth cutoffs in
\[
               \theta_{r_0},\qquad \sqrt d\,D\,\sigma,\qquad
                 Dr|Z|/\sigma,\qquad \Phi/D .
\]
Choose scalar cutoffs with bounded derivatives, taking values in
$[0,1]$ and equal to one on the retained ranges. Support the first in
$[1/2,\infty)$, halve the lower bounds for the next two, and double
the upper bound on the modulus for the last. Then \eqref{jets:support}
holds, and the cutoff involving $|Z|$ vanishes near $Z=0$. We extend
$e=Z/|Z|$ smoothly by multiplying by a slightly wider cutoff in
$Dr|Z|/\sigma$ and setting $e=0$ near $Z=0$.

To bound the derivatives of these fields, combine
\eqref{jets:centered} at orders one and two with
\[
 \nabla^2\Phi
     =\frac{\nabla^2 A-\Phi\nabla^2B}{B}
        -Z\otimes\nabla\log B-\nabla\log B\otimes Z ,
\]
to see that $r|Z|/\sigma$ and $r^2|\nabla^2\Phi|/\sigma$ have bounded
conditional second moments in $\Xi$.
On $\supp\eta$ we have $|\nabla e|\le|\nabla^2\Phi|/|Z|$ and
$1/|Z|\lesssim Dr/\sigma$, giving $\|\eta\nabla e\|_{L^2(\Xi)}\lesssim D/r$.
The four contributions to $\nabla\eta$ have conditional $L^2(\Xi)$ norms
at most $C/r_0,C/r,CD/r,C/(Dr)$, respectively. For the first two use
\eqref{jets:sigma} and $\sqrt d\,D\,\sigma\asymp1$ on the transition
of the second cutoff. For the third use the two conditional moment
bounds above and $r|\nabla\log\sigma|\le4$. The fourth uses
$\nabla\Phi=Z$ and $\sigma\le1$. These conditional estimates integrate
over the original law of $\Xi$ at fixed $x$.
All these fields vanish unless $\theta_{r_0}\ge1/2$,
an event of Gaussian measure at most $Cdr_0$ by Lemma~\ref{lem:jet}.
Integrating in $x$ bounds $\|\eta\nabla e\|_2^2$ by $CD^2dr_0/r^2$
and $\|\nabla\eta\|_2^2$ by $C(d/r_0+D^2dr_0/r^2)$.
Finally $\eta\delta e=\delta(\eta e)+\nabla\eta\cdot e$ and
\eqref{jets:divergence} imply
\[
 \|\eta\delta e\|_2^2\lesssim \|\eta e\|_2^2+\|\eta\nabla e\|_2^2
                                      +\|\nabla\eta\|_2^2 .
\]
Since $\|\eta e\|_2^2\lesssim dr_0\le d/r_0$, this is the remaining
bound in \eqref{jets:orientation}.
\end{proof}

\section{Complex level curves and intersection bounds}\label{sec:tangent}

On the support of the cutoff in Lemma~\ref{lem:direction}, the field
$e=\nabla\Phi/|\nabla\Phi|$ is a unit normal to the level sets of
$\Phi$. We will control the derivatives of $P$ at scale $b$ in this
direction and at the larger scale $ab$ along the tangent space.
The displacement in Section~\ref{sec:transport} also requires a
second-order operator whose diffusion acts only in that tangent space.
For a fixed unit vector $e$ let
\[
   T_e=L+\partial_e^2=x\cdot\nabla-\Pi:\nabla^2,
   \qquad \Pi=I-ee^\top .
\]
The contraction $\Pi:\nabla^2$ is the trace of the Hessian on
$e^\perp$, while the drift in $T_e$ acts in every direction.

\begin{lemma}\label{lem:tangent}
Suppose that $d$ is sufficiently large and $M\ge C d^5D^{480}$.
For each $1\le T\le4D$, use $a=D^{12}$ and $b=C_1Th$ as in
\eqref{jets:parameters}. There are a radius $r$, a realization $\Xi$
of the Gaussian tensor in \eqref{jets:coordinate} and a measurable
set $X_T\subset E$ such that
\[
  \gamma(E\setminus X_T)\lesssim Tdh,\qquad
  (x,\Xi)\in\mathcal Y,\quad P(x)\ne0\quad (x\in X_T).
\]
The bounds \eqref{jets:displacement} hold on $X_T$.
At each $x\in X_T$, freeze $e=e(x)$ before applying the operators.
For all integers $0\le k\le j$ and $l\ge0$,
\begin{equation}\label{tan:desired}
 b^{j+2l}a^{k+2l}
       \big|\Pi^{\otimes k}\nabla^j T_e^lP(x)\big|
                       \le 3|P(x)|.
\end{equation}
Here $\Pi^{\otimes k}$ projects the first $k$ spatial indices.
\end{lemma}

\subsection{A weighted norm for tangential derivatives}

We first keep $r$ fixed as in Lemma~\ref{lem:direction} and let
$\Xi$ be random, writing $\|\cdot\|_2$ for the joint $L^2$ norm in
$x,\Xi$. To control all the derivatives on the same set of points,
we collect them in a single array with the weights of \eqref{tan:desired}.
For $0\le k\le j\le d$ and $0\le l\le 2d$ define
\[
 F_{j,k,l}=b^{j+2l}a^{k+2l}\Pi^{\otimes k}\nabla^j T_e^lP,
 \qquad W=|F|,\qquad S=F/W .
\]
We use the Hilbert norm of the direct sum and set entries with $j>d$
to zero. In each entry we apply the operators at constant $e$ before
substituting $e=e(x)$. When we subsequently differentiate the field
$F$, the variation of this parameter contributes to the derivative.
The entries with $k=l=0$ form $R_b$, so $W\ge V_b>0$.

To define $F$ on all of $\{q>0\}$, we use $e=Z/|Z|$ there. This
agrees with the smooth extension of Lemma~\ref{lem:direction} on a
neighborhood of $\supp\eta$, where we differentiate the field.
Each projection and each factor of $T_e$ uses the parameter
only through $ee^\top$. We extend products containing $\eta$ by
zero outside $\{q>0\}$. On $\supp\eta$, \eqref{jets:support} bounds
$|Z|$ away from zero for fixed $d,r$, and the top spatial derivative
does the same for $V_b,V_r$. Consequently the cutoff products used
in Gaussian integration by parts and their derivatives have at most
polynomial growth.

The relative size of the tangential derivative of this array is
$\mathcal L=|\Pi\nabla F|/W$ on $\{q>0\}$, where $\Pi$ acts on the
new spatial index, and $\mathcal L=0$ elsewhere.

\begin{lemma}[Truncated tangential derivative]\label{lem:truncated}
Under the hypotheses of Lemma~\ref{lem:tangent}, fix $r$ and $\eta$ as
in Lemma~\ref{lem:direction} and let $\Xi$ be the independent Gaussian
tensor from \eqref{jets:coordinate}. Then
\begin{equation}\label{tan:truncated}
  \E_{x,\Xi}\left[1_{\{\eta>0\}}\min\{1,(ab\mathcal L)^2\}\right]
                                    \lesssim dhD^{-70}.
\end{equation}
\end{lemma}

Each entry with a projected derivative comes from differentiating
a lower-order entry along a level set, up to terms involving
$\nabla e$. Thus Lemma~\ref{lem:truncated} and \eqref{jets:orientation}
will control all such entries, and Gaussian divergence will then recover
the powers of $T_e$.

To prove Lemma~\ref{lem:truncated}, we restrict $\Phi$ to a Gaussian
rotation in two angles. The tangent to a level curve samples a Gaussian
direction in $e^\perp$. On the complex extension of the curve,
nearby zeros of a scalar projection of $F$ control its logarithmic
derivative. Counting these zeros directly would introduce the
denominators of the moving projection $ee^\top$. Each entry of $F$
can involve $O(d)$ copies of this rational matrix, whose numerator
and denominator have degree $O(d)$. Clearing denominators in this
way gives an $O(d^2)$ degree bound for the zero equation. A direct
application of B\'ezout's theorem would then give only an $O(d^3)$
bound for the isolated intersections with the level curve.

\subsection{Comparison with a polynomial jet}

We use Jensen's formula to compare the expected zero count
with that of a projection of the fixed polynomial jet
$\mathcal J_{t_0}$ from \eqref{loc:jet}. Its entries have degree at
most $d$ regardless of the number of derivatives, which will give
an $O(d^2)$ bound for the intersections. The comparison requires an
upper bound for $|F|$ at complex points and a bound on the mean
logarithmic gap at real points.

Take $t_0=C_0ab$ with a sufficiently large absolute constant $C_0$.
We continue polynomial entries holomorphically and use the Hermitian
norm of each complex vector. In particular, the polynomial $B$ in
$\Phi$ continues as $R_r^\top R_r$, with no conjugation. At a
complex point $V_b$ denotes the Hermitian norm of $R_b$.
In the array $F$ we continue $ee^\top$ as the matrix
\[
       \Omega=\frac{ZZ^\top}{Z^\top Z}
\]
with bilinear products. Wherever this expression is defined
and $|\Omega|\le2$ in Hilbert norm,
\begin{equation}\label{tan:compare}
              V_b\le |F|\le|\mathcal J_{t_0}|.
\end{equation}
The lower bound uses the entries with $k=l=0$. For the upper bound
expand $(L+\Omega:\nabla^2)^l$ at the frozen parameter and move the
spatial derivatives to the left. Process the factors from right to
left. Each new factor adds a matrix contraction or acts by $L$,
which gives two terms by $L\nabla^{2v}=\nabla^{2v}(L-2v)$.
There are at most $3^l$ terms. A term with $v$ matrix contractions,
$u$ remaining powers of $L$ and $w$ scalar corrections satisfies
$v+u+w=l$. Each scalar has modulus at most $4d$, and contraction
against $\Omega$ has operator norm at most two.
Since $|I-\Omega|_{\op}\le3$, an entry of order
$N=j+2l$ is bounded by a sum of terms
\[
        C^N (ab)^N d^w|\nabla^{j+2v}L^uP|,
\]
where the number of terms can be absorbed in $C^N$.
For each nonzero term the corresponding entry of $\mathcal J_{t_0}$
has scale $t_0^{N-2w}$.
Relative to that entry the factor is at most
$(C/C_0)^N(dt_0^2)^w$, and $dt_0^2\le1$.
For $N>0$ we always have $N-2w>0$, since a nonzero scalar correction
requires a spatial derivative that remains in the expression.
There are at most $(N+1)^3$ entries of order $N$. Choosing $C_0$
so that $\sum_{N\ge1}(N+1)^3(C/C_0)^{2N}\le1$ bounds the norm of
the positive-order part of $F$ by that of $\mathcal J_{t_0}$.
Adding the common initial entry $P$ gives \eqref{tan:compare}.

On the real space put $\psi=\log(|\mathcal J_{t_0}|/V_b)\ge0$. Then
\begin{equation}\label{tan:mean}
                    \gamma\psi\lesssim d^2t_0 .
\end{equation}
To bound this gap, take $t_1=C_2t_0$ for a sufficiently large absolute
constant $C_2$. Since $dt_1^2\le1$, we can use \eqref{jets:moments}
at radius $t_1$ with $p=2$ for $P$. The ratio $t_0/t_1$ makes the
sum over positive orders geometrically convergent, giving
\[
 \gamma\log^+\frac{|\mathcal J_{t_0}|}{V_{t_1}}
 \le\frac12\sum_{j+2l\ge1}
          t_0^{2j+4l}\gamma\frac{|\nabla^jL^lP|^2}{V_{t_1}^2}
 \lesssim dt_1 .
\]
Here the initial term satisfies $P^2\le V_{t_1}^2$. The weights of
the spatial derivatives give $\partial_{\log v}\log V_v\le d\theta_v^2$,
so Lemma~\ref{lem:jet} bounds the remaining logarithm by
\[
 \gamma\log(V_{t_1}/V_b)
 \le d\int_b^{t_1}\gamma\theta_v^2\,\frac{dv}{v}\lesssim d^2t_1.
\]
Adding the two bounds yields \eqref{tan:mean}.

\subsection{Gaussian rotations on a complex bidisk}

We use two angular radii. On the larger bidisk the derivatives at
its center control the analytic continuation of the jet. On the
smaller bidisk Cauchy's estimates will control the variation of the
angular gradient of $\Phi$ along the rotation. Set
\[
       K=C_3 D^4/r,\qquad R_1=r/D^{12},\qquad R=r/D^{22}.
\]
These choices give $KR_1=C_3D^{-8}$ and $R/R_1=D^{-10}$.
Outside a set of joint probability $O(dhD^{-100})$ in $\{\eta>0\}$,
for every $j,l$ with $j+2l\ge1$ we have
\begin{equation}\label{tan:center}
  |\nabla^j L^l U(x)|\le N_U K^{j+2l}
\end{equation}
for the three pairs
\[
 (U,N_U)=(P,V_r(x)),\quad (B,B(x)),\quad
          (A-\Phi(x)B,\sigma(x)B(x)).
\]
We hold $\Phi(x)$ fixed during differentiation. Since
$\theta_r\ge\theta_{r_0}\ge1/2$ on this support, Markov's inequality
applied to \eqref{jets:moments} with a power of two $p\in[D,2D]$
bounds the failure probability
of each order-$k$ inequality by $Cdr(C/C_3)^{kp}$, where $k=j+2l$.
There are at most $3(k+1)$ inequalities at each order, so choosing
$C_3$ large bounds the sum of these probabilities by
$Cdr\exp(-5D)\lesssim dhD^{-100}$.
Call a pair $(x,\Xi)$ admissible if $\eta(x,\Xi)>0$ and
\eqref{tan:center} holds for all three pairs and all such $j,l$.

For independent standard Gaussian vectors $X_{ij}$ in $\R^n$,
also independent of $\Xi$, use the rotation
\[
 X(z)=\sum_{i,j=0}^1 X_{ij}v_i(z_1)v_j(z_2),
 \qquad (v_0(s),v_1(s))=(\cos s,\sin s).
\]
At every real angle $z\in(\R/2\pi\Z)^2$, orthogonality makes
$X,\partial_1X,\partial_2X,\partial_1\partial_2X$ independent standard
Gaussians. The angle addition formulas recover the same rotation
centered there with these four vectors as inputs. Taking the chosen
center as the origin and conditioning on $X(0)=x$, write
\[
 X(z)=c(z)x+Y(z),\qquad c(z)=\cos z_1\cos z_2 .
\]
Here $Y=\sum_{\nu=1}^3 u_\nu Y_\nu$ with
$(Y_1,Y_2,Y_3)=(X_{10},X_{01},X_{11})$ in the recentered coordinates and
\[
 u=(\sin z_1\cos z_2,\ \cos z_1\sin z_2,\ \sin z_1\sin z_2).
\]
Then $u^\top u=1-c^2$ even at complex angles. On $|z_i|\le2R_1$
the Hermitian norm satisfies $|u|\lesssim R_1$ and
$|1-c|\lesssim R_1^2$. For an admissible pair $(x,\Xi)$, taking
the suprema over $|z_i|\le R_1$ gives
\begin{align}
 \E_Y\sup |U(X(z))-U(x)|&\lesssim N_U K R_1,\notag\\
 \E_Y\sup |\nabla U(X(z))-\nabla U(x)|
                         &\lesssim N_U K^2 R_1,\label{tan:rotation}\\
 \E_Y\sup |\mathcal J_{t_0}(X(z))|&\lesssim V_r(x).\notag
\end{align}

The Hermite expansion in the three Gaussian inputs avoids a dependence
on the ambient dimension that would arise from estimating $|Y|$.
For a polynomial vector $U_0$, write $m$ for the Hermite order in
this expansion and let $c^L$ multiply Hermite degree $j$ by $c^j$.
Then
\begin{equation}\label{tan:mehler}
 U_0(X(z))=\sum_{m\ge0}\frac{1}{m!}
     \left\langle(c^L\nabla^m U_0)(x),
                           {:Y(z)^{\otimes m}:}\right\rangle_{\mathrm{bil}} .
\end{equation}
Here $\mathopen{:}Y^{\otimes m}\mathclose{:}$ denotes the projection
of $Y^{\otimes m}$ onto Hermite degree $m$ in the three independent
Gaussian inputs. Equivalently these Wick tensors are defined by
\[
 \exp(\xi\cdot Y-(1-c^2)\xi\cdot\xi/2)
 =\sum_{m\ge0}\frac{1}{m!}
    \left\langle\xi^{\otimes m},{:Y^{\otimes m}:}\right\rangle_{\mathrm{bil}} .
\]
For real angles, Gaussian integration by parts in the independent
inputs $Y_\nu$ gives the order $m$
coefficient tensor of $U_0(cx+Y)$ as
$u^{\otimes m}\otimes\E_Y\nabla^m U_0(cx+Y)$ up to a permutation of
indices. By the Hermite generating function the expectation equals
$(c^L\nabla^m U_0)(x)$. Pairing the coefficient with the order $m$
Hermite tensor and dividing by $m!$ gives \eqref{tan:mehler}.
The identity extends to complex angles by analytic continuation.
For a deterministic tensor $A_0$, the contraction in the $m$th term
with $A_0$ in place of the first argument has $L^2(Y)$ norm at most
$\sqrt{m!}(C R_1)^m|A_0|$. The factor $\sqrt{m!}$ comes from the
Hermite isometry on the symmetric part of the coefficient tensor,
and the remaining factor uses $|u|\le CR_1$. The isometry follows
by comparing coefficients in the inner product of two generating
functions.

For $U_0=\nabla^iL^l U$ and $m+i+2l>0$,
\[
 |(c^L\nabla^m U_0)(x)|
 \le |c|^{-m-i}\,N_U K^{m+i+2l}\exp(|\log c|K^2)
 \lesssim N_U K^{m+i+2l}.
\]
For the first inequality we use
$c^L\nabla^{m+i}=c^{-m-i}\nabla^{m+i}c^L$ and apply \eqref{tan:center}
term by term to the expansion $c^L=\exp((\log c)L)$, using the
branch of $\log c$ vanishing at $z=0$.
The second uses $m+i\le2d$ for nonzero terms,
$dR_1^2\lesssim d^{-2}D^{-264}$ and $KR_1=C_3D^{-8}$.
For $m=0$ the difference from $U_0(x)$ has norm at most
$C N_U K^{i+2l} K^2 R_1^2$, also when $i=l=0$. The positive powers
in the exponential contribute a factor $O(K^2 R_1^2)$, while
$|c^{-i}-1|\lesssim i R_1^2$ with $i\le2d\le K^2$.
The sum of the $L^2(Y)$ norms of the remaining terms of
\eqref{tan:mehler} is bounded by $C N_U K^{i+2l} K R_1$, since
$\sum_{m\ge1}(C K R_1)^m/\sqrt{m!}\lesssim K R_1$.
For the full jet, use the same bounds for $U=P$, $0\le i\le d$
and $0\le l\le 2d$. Weight by $t_0^{i+2l}$ and sum, using
$|P(x)|\le V_r(x)$ and $t_0K\lesssim d^{-1}D^{-103}$.
For any of the holomorphic differences or arrays $H_0$ in
\eqref{tan:rotation}, the two Cauchy kernels give
\[
 \sup_{|z_i|\le R_1}|H_0(z)|
 \le 4\operatorname{avg}_{|z_1|=|z_2|=2R_1}|H_0(z)|.
\]
Take expectations and apply the pointwise bounds on the larger
bidisk to obtain \eqref{tan:rotation}.

\subsection{Local parametrization of complex level curves}

Fix an admissible pair $(x,\Xi)$ and set $\lambda=|Z(x)|$ and
$g=\Phi\circ X$. By Markov's inequality, with conditional probability
at least $1-10^{-3}$ all the suprema in \eqref{tan:rotation} satisfy
the indicated bounds up to an absolute factor. On this event
$B(X(z))/B(x)=1+O(KR_1)$, and
\[
  |g(z)-g(0)|\lesssim \sigma K R_1,\qquad
  |Z(X(z))-Z(x)|\lesssim \sigma K^2 R_1 .
\]
These estimates follow from $g-g(0)=(U/B)\circ X$ and
$Z=\nabla U/B-U\nabla B/B^2$ with $U=A-\Phi(x)B$ and $\sigma=\sigma(x)$.
Since $\lambda\gtrsim\sigma/(Dr)$, the last bound is
$O(D^{-3}\lambda)$. It follows that the bilinear square
$Z(X(z))^\top Z(X(z))$ differs from $\lambda^2$ by
$O(D^{-3}\lambda^2)$. Thus $\Omega(X(z))$ is holomorphic with
Hilbert norm at most two on the bidisk.
By Cauchy estimates the angular second derivatives of $g$ are bounded by
$C\sigma K/R_1$ on the half bidisk. Its angular gradient varies by
at most $C\sigma KR/R_1\lesssim D^{-5}\lambda$ on $|z_i|\le100R$.
We take this variation to be at most $\lambda/100$.

To sample the tangential derivative we also require
\begin{equation}\label{tan:angular}
 \lambda/2\le|\nabla g(0)|\le2\lambda,\qquad
 |\partial_\tau(F\circ X)(0)|\ge|\Pi\nabla F(x)|/2 ,
\end{equation}
where $g_j=\partial g/\partial z_j$ and, for $\nabla g(0)\ne0$,
\[
             \tau=\frac{(-g_2(0),g_1(0))}{|\nabla g(0)|}.
\]
The entries of $\nabla g(0)/\lambda$ are the projections of
$\partial_1X,\partial_2X$ onto $e$. They are independent standard
Gaussians. Conditioning on them fixes the unit tangent $\tau$ and
leaves the two tangential components $\Pi\partial_jX$ independent
with covariance $\Pi$. Since $e\cdot\partial_\tau X=0$,
$\partial_\tau X$ is conditionally centered Gaussian with covariance
$\Pi$. The first condition has probability greater than $1/2$.
For the second, the squared norm of $\partial_\tau(F\circ X)(0)$
has conditional expectation $|\Pi\nabla F(x)|^2$ and conditional
second moment at most three times the square of that expectation.
Paley--Zygmund gives conditional probability at least $3/16$ when
the expectation is positive, and the condition holds automatically
when it vanishes.

Call an angular center good if its pair is admissible and both
\eqref{tan:angular} and the supremum bounds hold in the recentered
rotation. Given an admissible pair the probability of a good center
is at least $3/32-10^{-3}$, also when the center is chosen uniformly
on the torus.

Order the two coordinates so that $|g_2(0)|\ge|g_1(0)|$,
keeping the original order in a tie.
At a good center the complex level $g=g(0)$ has a graph
\begin{equation}\label{tan:chart}
      z_1=w,\qquad z_2=b_1(w),\qquad
      |w|<4R,\qquad |b_1'|\le4 .
\end{equation}
Since $|g_2(0)|\ge\lambda/(2\sqrt2)$, the gradient variation implies that
$z_2\mapsto z_2-(g(w,z_2)-g(0))/g_2(0)$ has Lipschitz constant at
most $\alpha=2\sqrt2/100$ on $|z_2|\le20R$. Its value at zero has
modulus at most $4R(1+\alpha)$, so it preserves this closed disk.
Iteration from zero converges locally uniformly to the unique fixed
point $b_1(w)$, holomorphic in $w$ and real for real $w$.
Implicit differentiation gives $|b_1'|\le(1+\alpha)/(1-\alpha)\le4$.
On the real graph $|\nabla g|$ stays comparable to its value at the
center. We use local lifts of the angular torus throughout.
The conditions on good centers are measurable since the derivative
tests are countable and the suprema can be taken on a countable
dense subset of the bidisk. The coordinate ordering, iteration from
zero and Cauchy's formula make $b_1$ and its derivatives measurable
in the center and the Gaussian inputs.

\subsection{Logarithmic derivatives and Jensen's formula}

On such a graph put $\mathcal F=F\circ X$ and $J=\mathcal J_{t_0}\circ X$,
with the parametrization \eqref{tan:chart} implicit. Both vectors
are holomorphic without common zeros among their respective entries,
since each contains a nonzero constant spatial derivative.
Take an independent standard circular complex Gaussian vector
$\Upsilon=(H_1+iH_2)/\sqrt2$, where $H_1,H_2$ are independent
standard real Gaussian vectors, so $\E|\Upsilon_j|^2=1$ for each
coordinate. Write $f=\Upsilon\cdot\mathcal F$ with the bilinear
product. At each good center, with probability bounded below by
an absolute constant,
\begin{equation}\label{tan:projection}
 |f(0)|\asymp W(x),\qquad |f'(0)|\gtrsim|\Pi\nabla F(x)|,\qquad
                  \sup_{|w|\le2R}|f(w)|\lesssim V_r(x).
\end{equation}
The real tangent vector $(1,b_1'(0))$ is a multiple of $\tau$ up
to the coordinate order and has length at least one. Thus
$|\mathcal F'(0)|\ge|\partial_\tau(F\circ X)(0)|$. The scalar
Gaussian laws of $f(0)$ and $f'(0)$ have second moments $W(x)^2$
and $|\mathcal F'(0)|^2$. Their marginal bounds and a union bound
give the first two assertions together with probability at least $9/10$.
For the last assertion, Cauchy's formula and
$\E_{\Upsilon}|f(w)|\le|\mathcal F(w)|\le|J(w)|$ from
\eqref{tan:compare} bound the expected supremum by
$C\sup_{|w|\le3R}|J(w)|\lesssim V_r(x)$ at a good center.
Markov's inequality then gives \eqref{tan:projection} with positive
absolute probability.

Let $c_1=10^{-4}$ and let $w_i$ be the zeros of $f$ in $|w|\le c_1R$,
with multiplicities. Under \eqref{tan:projection} we have
\begin{equation}\label{tan:logder}
 \mathcal L(x)\lesssim \frac{|f'(0)|}{|f(0)|}
       \lesssim \frac{dD}{R}+\sum_i\frac{1}{|w_i|}.
\end{equation}
The first inequality follows from \eqref{tan:projection}.
For the second, $V_r/V_b\le(r/b)^d\le\exp(CdD)$ implies
$\log|f/f(0)|\le CdD$ on the disk of radius $2R$.
Divide $f/f(0)$ by all the factors $1-w/w_i$.
On $|w|=2c_1R$ each factor has modulus at least one, so the quotient
has the same logarithmic upper bound by the maximum principle.
In $|w|<c_1R$ it has a holomorphic logarithm vanishing at zero.
Write $H_0$ for this logarithm. On the circle of radius $c_1R/2$
the first Fourier coefficient of $CdD-\Re H_0$ has modulus
$c_1R|H_0'(0)|/4$. It is bounded by the mean $CdD$ since the
function is nonnegative. Restoring the factors gives \eqref{tan:logder}.

For a holomorphic vector $V$ with no common zero, write
\[
                 m_V=(2\pi)^{-1}\Delta\log|V|
\]
in a complex chart, using the planar Laplacian.
This is the expected zero counting measure of a scalar projection
by a standard circular complex Gaussian vector. At each point the
projection has the law of $|V|$ times a standard circular complex
Gaussian, so its expected logarithmic modulus is $\log|V|$ plus a
universal constant. The expected absolute logarithm is locally bounded
since $|V|$ is bounded above and away from zero on compact subsets.
Fubini's theorem thus applies against the Laplacian of a smooth
compactly supported test function. Local factorization and
$\Delta\log|w|=2\pi\delta_0$ give the assertion, including multiplicities.
The last identity follows by integration by parts off a circle
shrinking to zero. These positive measures agree under holomorphic
changes of coordinate.

Apply \eqref{tan:logder} on the event \eqref{tan:projection},
which has probability bounded below at each good center. Taking
expectations in $\Upsilon$ gives
\begin{equation}\label{tan:point}
 \min(1,(ab\mathcal L)^2)\lesssim
 \left(\frac{ab\,dD}{R}\right)^2
 +\int_{|w|\le c_1R}\min\left(1,\frac{ab}{|w|}\right)
                                     \,dm_{\mathcal F}(w).
\end{equation}
For nonnegative numbers we used
$\min(1,(u+\sum_i v_i)^2)\le 2u^2+2\sum_i\min(1,v_i)$.
Dropping the restriction \eqref{tan:projection} from the nonnegative
sum allows us to use the unconditional expected zero measure.
The projection $\Upsilon$ is local to this center and is averaged out
here, so both $m_{\mathcal F}$ and $m_J$ below are deterministic
measures on the chart.

To gain the factor $ab$ up to a logarithmic factor, we will first
integrate the weighted term of \eqref{tan:point} over real centers
along a fixed level, and only then use \eqref{tan:jensen} below for
the total mass.
We now bound the mass of $m_{\mathcal F}$ on a disk by the mass
of $m_J$ on a larger disk and an average of the real logarithmic
gap $\psi$.
Set $R_2=R/100$ and let $\mathcal D(u,s)$ be the planar disk of center
$u$ and radius $s$. For real $|u|\le R_2$, Jensen's formula and
\eqref{tan:compare} imply
\begin{align*}
 (\log 2)m_{\mathcal F}(\mathcal D(u,2R_2))
 &\le \operatorname{avg}_{|w-u|=4R_2}\log|\mathcal F(w)|
                                         -\log|\mathcal F(u)|\\
 &\le \psi(X(u))+
       \int_{\mathcal D(u,4R_2)}\log\frac{4R_2}{|w-u|}\,dm_J(w).
\end{align*}
Here $X(u)$ denotes the real point on the graph at parameter $u$.
The formula follows by integrating the circular mean derivative,
which by Green's formula is the mass of the disk divided by its radius.
Average the inequality over $-R_2\le u\le R_2$. The left disks all
contain $\mathcal D(0,R_2)$. Replacing $w$ by $\Re w$ bounds the
averaged positive logarithmic kernel by
\[
 \frac{1}{2R_2}\int_{-4R_2}^{4R_2}\log\frac{4R_2}{|s|}\,ds=4 .
\]
We obtain
\begin{equation}\label{tan:jensen}
 m_{\mathcal F}(\mathcal D(0,R_2))
 \lesssim \frac1R\int_{-R_2}^{R_2}\psi(X(u))\,du
                  + m_J(\mathcal D(0,5R_2)).
\end{equation}

\subsection{Counting intersections on complex level curves}

On a fixed level, the images of the graphs through all good centers
in exponential coordinates lie on the same algebraic curve. We will
count intersections on this curve once for the entire level.
Fix the four Gaussian vectors
defining $X$ and the tensor $\Xi$, and write $X,g$ in the original
angle coordinates. For a nonnegative measurable function $\varphi$
on the real torus, integration along regular levels gives
\begin{equation}\label{tan:coarea}
 \int_{\{|\nabla g|>0\}} \varphi(z)\,dz
   =\int_{\R}\int_{\{g=v,\ |\nabla g|>0\}}
                    \varphi(z)\,\frac{d\ell(z)}{|\nabla g(z)|}\,dv .
\end{equation}
Here $dz$ is Lebesgue measure in the two angles and $d\ell$ is
arclength. On a chart with $g_2\ne0$ use coordinates $(z_1,g)$,
whose Jacobian has modulus $|g_2|$. The arclength element on the
level is $|\nabla g|\,|dz_1|/|g_2|$. The other coordinate order
covers the remaining regular points. Partitioning a countable
chart cover into disjoint measurable pieces proves the formula.

On each real level $g=v$, the integral of the second term of
\eqref{tan:point} over good centers with respect to
$d\ell/|\nabla g|$ is at most
\begin{equation}\label{tan:fiber}
 C abD\left(
   \frac1R\int_{\{g=v,\ |\nabla g|>0\}}
                           \psi(X)\frac{d\ell}{|\nabla g|}
      +d^{5/2}D^2r\right).
\end{equation}
Assume the level has a good center. For each coordinate order take a
maximal collection of good centers of that order separated by $R/1000$
in the sup metric on the torus. It is finite by compactness, and the
neighborhoods of radius $R/1000$ cover all good centers of this order.

Fix one such neighborhood and use its chosen graph \eqref{tan:chart}.
Write $\Lambda$ for the angular gradient norm at the chosen center.
Integrate only over good centers of the same order on this level.
By uniqueness, each such center in the neighborhood is $(u,b_1(u))$
in this lift, with $u$ real and $|u|\le R/1000$.
Its graph at parameter $\xi$, $|\xi|\le c_1R$, has first coordinate
$w=u+\xi$ and second coordinate within $4c_1R$ of $b_1(u)$.
It therefore stays in the uniqueness domain of the chosen graph
and equals $(w,b_1(w))$. In particular $|w|<R_2$. Translation of
the first coordinate identifies the zero measures and the distance
in \eqref{tan:point} is exactly $|w-u|$. Since $d\ell\le5\,du$
and $|\nabla g|\asymp\Lambda$, the integral over these centers
is at most
\[
 \frac{C ab}{\Lambda}\big(1+\log(R/(ab))\big)
                  m_{\mathcal F}(\mathcal D(0,R_2)).
\]
To see the logarithmic factor, use Tonelli's theorem to integrate
$\min(1,ab/|u-\Re w|)$ in $u$ over an interval of length at most
$2R$, splitting at distance $ab$ from $\Re w$. Our choice of radii
gives $R/(ab)>1$ and $\log(R/(ab))=O(D)$.

Apply \eqref{tan:jensen}. The graphs over disks of radius $5R_2$
have bounded overlap. The two real parts of any point in a lifted
graph differ from the center coordinates by at most $5R_2$ and
$20R_2$, respectively, by \eqref{tan:chart}. The centers of each
order are separated by $R/1000$, so packing gives a uniform bound
even modulo $2\pi$. Along the real arcs the gradient remains
comparable to $\Lambda$. Thus
the first term on the right of \eqref{tan:jensen}, summed with
weights $\Lambda^{-1}$, is at most a constant times the first
term in parentheses in \eqref{tan:fiber}.

To control the second term on the right of \eqref{tan:jensen}, we bound
the total mass of $m_J$ across all chosen graphs.
Kane~\cite[Lemma~7]{KaneJac} combines Gaussian rotations on a sphere
with an algebraic bound on the number of preimages. Here we count
intersections on the complexified angular level.

\begin{lemma}[Intersection count at a fixed level]\label{lem:count}
Fix $\Xi$, the four Gaussian vectors defining $X$, and a real level $v$
that contains at least one good center. For each coordinate order, let
the chosen graphs be the local charts \eqref{tan:chart} centered at a
maximal collection of good centers of that order on $\{g=v\}$ separated
by $R/1000$ in the sup metric on the torus. Then
\begin{equation}\label{tan:count}
        \sum_{\text{chosen graphs}} m_J(\mathcal D(0,5R_2))
                                               \lesssim d^2 .
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{tan:point} the projection $\Upsilon\cdot\mathcal F$ was local
to each center and averaged there. For this fixed level $v$, we realize
every term of the sum with a single independent circular complex
Gaussian projection of $\mathcal J_{t_0}$ shared by all chosen graphs
of both orders.

In the variables $(e^{iz_1},e^{iz_2})$ the components of $X$ are
Laurent polynomials with exponents in $[-1,1]^2$. Thus the level
equation $A(X)-vB(X)=0$ has exponents in $[-2d,2d]^2$, and the
projected jet equation has exponents in $[-d,d]^2$.
The level equation is nontrivial since it has a regular point.
Conditioning on all projection coefficients except one multiplying
a nonzero constant entry leaves a random constant shift with a
continuous density. On each of the finitely many irreducible
components of the level in $(\C^\times)^2$, evaluation at one point
shows that at most one shift can make the projected jet vanish
identically on the component. On each chosen disk the
unshifted restriction is either constant or has at most countably
many critical values. Thus almost surely the two equations share
no component in $(\C^\times)^2$, and every zero of the shifted
restriction on every chosen graph is simple.

To clear negative powers, multiply the level equation by
$(e^{iz_1}e^{iz_2})^{2d}$ and the projected jet equation by
$(e^{iz_1}e^{iz_2})^d$. The resulting polynomials have total
degrees at most $8d$ and $4d$, respectively. Their only possible
common irreducible factors are the coordinate variables, which are
units on $(\C^\times)^2$.
Dividing out the greatest common divisor therefore preserves every
intersection on our graphs.
By B\'ezout's theorem for plane curves the coprime polynomials have
at most $32d^2$ common points in $\C^2$, with none if one polynomial
is a nonzero constant.

The exponential coordinates are injective on each of the small
lifted graphs, with overlaps of distinct graphs counted only a
bounded number of times. Hence the total number of zeros on the
disks is $O(d^2)$ almost surely. Taking expectation in this single
projection at the fixed level gives \eqref{tan:count}.
\end{proof}

Combining Lemma~\ref{lem:count} with $\Lambda^{-1}\lesssim\sqrt d\,D^2r$
from \eqref{jets:support} and \eqref{tan:angular} gives the remaining
term of \eqref{tan:fiber}.

\begin{proof}[Proof of Lemma~\ref{lem:truncated}]
The integrand in \eqref{tan:truncated} depends only on $(x,\Xi)$.
Given an admissible pair, the conditional probability of a good
angular center is bounded below by an absolute constant. Rotation
invariance therefore bounds the expectation in \eqref{tan:truncated}
by $O(dhD^{-100})$ plus a constant times
\[
 \E_{\Xi,(X_{ij})}\int_{\{\text{good centers}\}}
                        \min(1,(ab\mathcal L(X(z)))^2)\,dz .
\]
Here we suppress the parameter $\Xi$ of $\mathcal L$ and absorb the
area of the torus in the constant. For the first term in
\eqref{tan:point} we use $\Pr\{\eta>0\}\lesssim dr_0$, by
\eqref{jets:support} and Lemma~\ref{lem:jet}. For the second term
we integrate \eqref{tan:fiber} by \eqref{tan:coarea} over $|v|\le CD$,
the range of $g$ at good centers by \eqref{jets:support}.
The integral in \eqref{tan:point} is measurable by the graph
construction and the smooth density of $m_{\mathcal F}$, and both
sides of \eqref{tan:fiber} are independent of the auxiliary covers
and projections. Since $X$ is standard Gaussian at every real angle,
the real integral involving $\psi$ averages to at most $C\gamma\psi$.
Together with \eqref{tan:mean} this gives the upper bound
\[
 C\left[
     dhD^{-100}
      +dr_0\left(\frac{ab\,dD}{R}\right)^2
      +abD\left(\frac{d^2 t_0}{R}+d^{5/2}D^3r\right)
   \right].
\]
With $ab,t_0\lesssim D^{13}h$, $R\asymp dD^{98}h$ and
$r\asymp dD^{120}h$, the last three terms divided by $dh$
are bounded by $C D^{-88}$, $C D^{-71}$ and
$C d^{5/2}hD^{137}\lesssim D^{-103}$, respectively, as required
in \eqref{tan:truncated}.
\end{proof}

\subsection{Derivatives of the moving projection}

Lemma~\ref{lem:truncated} controls the derivative of the
whole field $F$. To extract the frozen derivatives in
\eqref{tan:desired}, we separate the terms in which the direction
varies. On a neighborhood of $\supp\eta$ the field $e$ has unit
length. Appending the new spatial index last, write
\begin{equation}\label{tan:remainder}
          b\nabla F_{j,k,l}=F_{j+1,k,l}+\mathcal R_{j,k,l}.
\end{equation}
The first term differentiates the polynomial at fixed $e$.
For the remainder and the contraction needed for Gaussian divergence
we will show
\begin{equation}\label{tan:field}
 \frac{|\mathcal R|}{W}
   +\frac1W\left(\sum_{j,l}|\Pi:\mathcal R_{j+1,0,l}|^2\right)^{1/2}
                      \lesssim db a^2|\nabla e|.
\end{equation}
In the second term $\Pi$ pairs the last old spatial index with the
new one. Estimating this contraction by the Hilbert norm of $\Pi$
would introduce a dependence on the ambient dimension.

Differentiating one projection in $F_{j,k,l}$ gives a tensor bounded
in norm by $2a|\nabla e|\,|F_{j,k-1,l}|$, since
$\nabla\Pi=-\nabla(ee^\top)$ and the other projected indices can be
permuted to the front. There are at most $d$ choices of projection
and the index shift is injective on the contributing entries.
For the remaining terms, write $A_\xi=\partial_\xi\partial_e$ for
the spatial operator corresponding to a parameter variation $\xi$.
The identities $D_e T_e[\xi]=2A_\xi$ and $[T_e,A_\xi]=-2A_\xi$
give, for $1\le l\le2d$,
\begin{align*}
 D_e(T_e^l)[\xi]
   &=2\sum_{s=0}^{l-1}A_\xi(T_e-2)^s T_e^{l-1-s}\\
   &=2\sum_{w=0}^{l-1}(-2)^w\binom{l}{w+1} A_\xi T_e^{l-1-w}.
\end{align*}
The second equality uses $\sum_{s=w}^{l-1}\binom sw=\binom{l}{w+1}$.
The term indexed by $w$ uses $F_{j+2,k,l-1-w}$ with weight ratio
$a^2(ab)^{2w}$. Since this shift is injective for fixed $w$, the
direct sum bound uses the largest absolute coefficient for each
shift. The sum of these coefficients satisfies
\[
 2a^2\sum_{w=0}^{2d-1}\binom{2d}{w+1}(2a^2b^2)^w
     \le4d a^2(1+2a^2b^2)^{2d-1}\lesssim d a^2 .
\]
Here $d(ab)^2=o(1)$ by \eqref{jets:range} and \eqref{jets:parameters}.
Taking $\xi$ successively equal to the spatial derivatives of $e$
thus bounds this part of $|\nabla F|$ by $Cda^2|\nabla e|W$.
In the contraction in \eqref{tan:field}, $k=0$ so there is no
projection to differentiate. Up to a permutation, the coefficient
contracted against the last old and two additional spatial indices is
\[
               \left(\sum_m\Pi_{im}(\partial_m e)_p e_q\right)_{i,p,q}.
\]
Its Hilbert norm is at most $|\nabla e|$ since $\Pi$ acts as a
contraction on the derivative index and $|e|=1$. The same sum of
coefficient bounds therefore applies, giving \eqref{tan:field}
after restoring the factor $b$.

The map $(j,k,l)\mapsto(j+1,k,l)$ selects a subarray. Consequently
\begin{align}
 b|\nabla\log W|&\le 1+Cdb a^2|\nabla e|, \label{tan:log}\\
 b\nabla S_{j,k,l}
     &=S_{j+1,k,l}+\mathcal R_{j,k,l}/W
                       -bS_{j,k,l}\otimes\nabla\log W .
                      \label{tan:normalized}
\end{align}

\paragraph{Entries with a tangential derivative.}

Let $S_+$ denote the subarray with $k\ge1$. Apply
\eqref{tan:remainder} to $(j-1,k-1,l)$ and project the new spatial
index. Each predecessor occurs only once, so the projected derivatives
form a subarray of $\Pi\nabla F$ up to permutations of the spatial
indices. Multiplying by $a/W$ and using \eqref{tan:field} gives
\[
                  |S_+|\le ba\mathcal L+Cdb a^3|\nabla e|.
\]

For the two terms in \eqref{jets:orientation} put
\[
       I_0=d/r_0,\qquad I_1=D^2d r_0/r^2.
\]
Thus $\|\eta\nabla e\|_2^2\lesssim I_1$, while
$\|\nabla\eta\|_2^2+\|\eta\delta e\|_2^2\lesssim I_0+I_1$.
Combining the truncated estimate with the bounds for the field and
cutoff leads to the quantity
\[
  \mathcal E^2=dhD^{-70}+d^2b^2a^6 I_1+b^2 I_0 .
\]
It controls both $S_+$ and its first derivative in the form
\begin{equation}\label{tan:positive}
        \|\eta S_+\|_2^2+b^2\|\nabla(\eta S_+)\|_2^2
                                \lesssim \mathcal E^2 .
\end{equation}
Since $|S_+|\le1$ and $0\le\eta\le1$, the inequality
$\min(1,u+v)^2\le2\min(1,u^2)+2v^2$ for $u,v\ge0$ lets us apply
\eqref{tan:truncated} to the first term of the pointwise bound
for $|S_+|$. The second contributes at most $Cd^2b^2a^6 I_1$ to
$\|\eta S_+\|_2^2$.
For the derivative, the shift in \eqref{tan:normalized} with $k\ge1$
stays within $S_+$. The term with $\nabla\log W$ has norm at most
$|S_+|+Cdb a^2|\nabla e|$ by \eqref{tan:log}. The remainders satisfy
\eqref{tan:field}, while the derivative on the cutoff contributes
at most $b|\nabla\eta|$. Squaring and integrating gives
\eqref{tan:positive}.

\subsection{Recovering operator powers by Gaussian divergence}

For $0\le j\le d$ and $0\le l<2d$ write $Y=S_{j+1,0,l}$, using the
last spatial index as a vector index. Then $a\Pi Y$ is $S_{j+1,1,l}$
up to a permutation. To recover $S_{j,0,l+1}$ from this projection
we use $\operatorname{div}\Pi=-(\operatorname{div}e)e-\partial_e e$
to write
\[
 x\cdot Y-\Pi:\nabla Y
     =\delta(\Pi Y)+(\delta e)(e\cdot Y)-(\partial_e e)\cdot Y .
\]
Here $\partial_e e$ denotes the derivative of the field in the
direction $e(x)$. At fixed parameter
$\nabla^j T_e=(T_e+j)\nabla^j$, which gives
\[
 S_{j,0,l+1}=ba^2 x\cdot Y-a^2\Pi:S_{j+2,0,l}
                         +jb^2a^2 S_{j,0,l}.
\]
Substitute
$S_{j+2,0,l}=b\nabla Y-\mathcal R_{j+1,0,l}/W
                    +bY\otimes\nabla\log W$
from \eqref{tan:normalized}. Using the divergence identity and
$\eta\delta(\Pi Y)=\delta(\eta\Pi Y)+\nabla\eta\cdot\Pi Y$ gives
\begin{align}
 \eta S_{j,0,l+1}
    ={}& ba^2\delta(\eta\Pi Y)+ba^2\nabla\eta\cdot\Pi Y
                                                        \notag\\
       &+ba^2\eta\big[(\delta e)(e\cdot Y)-(\partial_e e)\cdot Y
                           -\nabla\log W\cdot\Pi Y\big]\notag\\
       &+a^2\eta\,\Pi:\mathcal R_{j+1,0,l}/W
                            +jb^2a^2\eta S_{j,0,l}.
                    \label{tan:time}
\end{align}
For $j=d$ all terms with $j+1$ spatial indices are zero.

Take the direct sum over $j,l$. The arrays $a\Pi Y$ form a subarray
of $S_+$ up to permutation, an identity that persists after
differentiation. Thus \eqref{jets:divergence} and \eqref{tan:positive}
bound the squared $L^2$ norm of the first term by $Ca^2\mathcal E^2$.
The part of the logarithmic derivative estimated by $1/b$ in
\eqref{tan:log} satisfies the same bound. Since the direct sum of
the $Y$ has norm at most one, the other part has squared $L^2$ norm
at most $Cd^2b^2a^8 I_1$, as does the remainder by \eqref{tan:field}.
The derivatives of $\eta$ and $e$ in \eqref{tan:time} contribute at
most $Cb^2a^4(I_0+I_1)$ by \eqref{jets:orientation}, and the scalar
term contributes at most $d^2b^4a^4$. Summing these bounds yields
\begin{equation}\label{tan:total}
 \sum_{j=0}^d\sum_{l=1}^{2d}\|\eta S_{j,0,l}\|_2^2
       \lesssim a^2\mathcal E^2 + b^2 a^4 I_0
                         + d^2 b^2 a^8 I_1 + d^2 b^4 a^4 .
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:tangent}]
We verify that the right sides of \eqref{tan:positive} and
\eqref{tan:total} are $O(dh)$. Recall
\[
 b\lesssim Dh,\quad a=D^{12},\quad r_0=D^{80}h,\quad
 r\asymp dD^{120}h,\quad h\le d^{-5/2}D^{-240}.
\]
The term from \eqref{tan:truncated} contributes at most
$a^2 dhD^{-70}=dhD^{-46}$.
For the direction estimates the two ratios are bounded by
\[
       \frac{b^2a^4 I_0}{dh}\lesssim D^{-30},\qquad
       \frac{d^2 b^2a^8 I_1}{dh}\lesssim D^{-60}.
\]
The remaining term satisfies $d^2 b^4a^4/(dh)\lesssim dh^3D^{52}=o(1)$.

Since $\eta=1$ on $\mathcal Y$, Markov's inequality excludes a
subset of joint measure $O(dh)$ on which the squared norm of the
subarray with $k+l>0$ exceeds $1/2$. At each retained point the
remaining entries of $S$ have squared norm $V_b^2/W^2\ge1/2$, so
$W\le\sqrt2\,V_b$. Lemma~\ref{lem:jet} bounds the measure of
$\{V_b>2|P|\}$ by $O(db)$. Combining these exclusions with
Lemma~\ref{lem:direction} and averaging over $\Xi$ gives a single
$\Xi$ and a set $X_T\subset E$ with $\gamma(E\setminus X_T)\lesssim Tdh$.
On $X_T$ we have $(x,\Xi)\in\mathcal Y$ and $0<W\le 3|P|$, which
gives \eqref{tan:desired} through $l=2d$.

Section~\ref{sec:transport} also uses higher powers. We extend the
bound by interpolation at fixed $e=e(x)$. On polynomials of degree
at most $d$, $T_e$ is the sum of the Gaussian number operator on
$e^\perp$ and the Euler operator
in the coordinate along $e$. Products of Hermite polynomials in
$e^\perp$ and monomials along $e$ give an eigenbasis with eigenvalues
in $\{0,\ldots,d\}$. Put $\kappa=(ab)^2$. For $l>2d$, interpolate
$z^l$ at the nodes $i\kappa$, $0\le i\le d$.
The Newton coefficient of order $s$ has modulus at most
$\binom ls(d\kappa)^{l-s}$ by the divided difference mean value
theorem. The corresponding product of $s$ linear factors has
coefficient sum in absolute value at most $(1+d\kappa)^s$.
The total coefficient sum is therefore at most
\[
 2^l(1+d\kappa)^d(d\kappa)^{l-d}
   =[4d\kappa(1+d\kappa)]^d(2d\kappa)^{l-2d}\le1 ,
\]
since $d\kappa\le 1/8$ for large $d$ and $l>2d$. Applying the interpolant to
$\kappa T_e$ gives $(\kappa T_e)^l$ exactly. Taking the spatial
derivatives and projecting at the fixed parameter proves
\eqref{tan:desired} for every $l$.
\end{proof}

\section{Normal transport and the sharp bound}\label{sec:transport}

In Lemma~\ref{lem:tangent}, each tangential derivative of $P$ gains a
factor $a^{-1}$ and each application of $T_e$ gains $a^{-2}$. A normal
derivative has no such gain. Applying the Newton expansion of
Lemma~\ref{lem:normal} directly
to $P(y)/P(x)$ would therefore leave the higher normal derivatives
with factors of $D$ from the divided differences.

To use the tangential estimates, we translate $y$ along the normal
$e=e(x)$ by $h(v-t_x(y))$. With $v$ fixed, the differential of this
map at $y=x$ is the tangential projection, since
$h\nabla_y t_x(x)=e$. The chain rule for $L$ then brings in $T_e$,
with errors controlled by $h$ and the higher derivatives of $t_x$.
Once we have estimated the kernels, Schur multipliers let us set
$v=t_x(y)$ and recover $P(y)$ without differentiating $t_x$ again.
Section~\ref{sec:assembly} sums the following bounds over dyadic $T$.

\begin{proposition}\label{prop:transport}
Suppose that $d$ is sufficiently large and $M\ge C d^5D^{480}$.
For each $1\le T\le 4D$ there is a measurable $X_T\subset E$ such that
\[
 \gamma(E\setminus X_T)\lesssim Tdh,\qquad
 \|1_{X_T}D_\rho\|_{L^2(\rho)\to L^2(\gamma)}\lesssim T^{-4}
 \quad(\rho=\mu,\gamma).
\]
\end{proposition}

\subsection{Tangential derivatives after normal displacement}

Choose $X_T$, the scale $r$ and the tensor $\Xi$ as in
Lemma~\ref{lem:tangent}, with the parameters of \eqref{jets:parameters},
\[
 a=D^{12},\qquad b=C_1Th,\qquad m=16d^2,\qquad
 \omega=d^{-1}D^{-72}.
\]
We take $C_1=128$ so that a normal displacement of length at most
$8Th$ changes $P(x)$ by less than $|P(x)|/4$, as verified below.
The same $r,\Xi$ work for all rows $x\in X_T$ and both input laws,
so $B(y),q(y)$ and $\Phi(y)$ depend only on the column. This will
allow us to separate the variables in the Schur multipliers.
For later use, \eqref{jets:range} implies
\begin{equation}\label{trsp:size}
 \begin{aligned}
  m h^2/\omega^2&\le16d^{-1}D^{-336},&
   h^2(1+16T)&=o(\omega^2),&
   8dh^2&\le\omega^2,\\
  dh&\le a^{-1},&
  m&\le M/16,&
  m/M&\le a^{-1}.
 \end{aligned}
\end{equation}
At each $x\in X_T$, both $P(x)$ and $q(x)$ are nonzero.
With $e=Z(x)/|Z(x)|$ and $\Pi=I-ee^\top$ fixed, recall the
polynomials in $y$ from \eqref{jets:ratios},
\[
 \beta=\frac{B(y)}{B(x)},\qquad \zeta=\frac{q(y)}{q(x)},\qquad
 t=t_x(y)=\frac{A(y)-\Phi(x)B(y)}{h|Z(x)|B(x)}
   =\beta\frac{\Phi(y)-\Phi(x)}{h|Z(x)|}.
\]
Write $J_{j,l}F=h^{j+2l}(\nabla_y^jL_y^lF)(x)$, always differentiating
with the row $x$ fixed. By \eqref{jets:displacement},
$t(x)=0$, $J_{1,0}t=e$, $\beta(x)=\zeta(x)=1$, and for $N=j+2l\le100d^2$,
\begin{align}
 |J_{j,l}t|&\le(\omega/4)^{N-1} &&(N\ge2),\notag\\
 |J_{j,l}(\beta-1)|+|J_{j,l}(\zeta-1)|
   &\le(\omega/4)^N &&(N\ge1).
 \label{trsp:small}
\end{align}

For a polynomial $F$ and $v\in\C$ with $|v|\le16T$, define the
translation and its two error coefficients by
\[
 (\mathcal E_v F)(y)=F\big(y+he(v-t)\big),\quad
 u=h\nabla t-e,\quad c=h^2(t-v-Lt).
\]
Here $u(x)=0$. For $N\le4m$ the derivatives of $t$ needed below have
order at most $4m+2=64d^2+2\le100d^2$, so \eqref{trsp:small} yields
\begin{equation}\label{trsp:uc}
 |J_{j,l}u|\le\omega^N\quad(N\ge1),\qquad
 |J_{j,l}c|\le\omega^{N+1}\quad(N\ge0).
\end{equation}
For the first estimate, commuting $L^l$ past $\nabla$ by
$L^l\nabla=\nabla(L-1)^l$ bounds $|J_{j,l}u|$ for $N\ge1$ by
\[
 \sum_{s=0}^l\binom ls h^{2s}(\omega/4)^{N-2s}
 =(\omega/4)^N(1+16h^2/\omega^2)^l .
\]
When $N=2s$ we used $|J_{1,0}t|=1$, and the last factor is at
most two by \eqref{trsp:size} since $l\le2m$. For $c$, apply
\eqref{trsp:small} and \eqref{trsp:size} to
\[
 J_{j,l}c=h^2J_{j,l}t-h^2 v\,1_{\{N=0\}}-J_{j,l+1}t.
\]

Write $g(y)=y+he(v-t)$. Then $L_yg-g=he(t-v-Lt)$ and
\[
 Dg=\Pi-eu^\top,\qquad
 Dg(Dg)^\top=\Pi-\Pi u e^\top-eu^\top\Pi+|u|^2ee^\top .
\]
The chain rule, with bilinear contractions, therefore gives
\begin{align}
 h\nabla\mathcal E_v F
   &=\mathcal E_v(h\Pi\nabla F)-u\,\mathcal E_v(h\partial_e F),
       \notag\\
 h^2L\mathcal E_v F
   &=\mathcal E_v(h^2T_e F)+c\,\mathcal E_v(h\partial_e F)
       \notag\\
   &\quad+2u\cdot\mathcal E_v(h^2\Pi\nabla\partial_e F)
           -|u|^2\mathcal E_v(h^2\partial_e^2 F).
       \label{trsp:chain}
\end{align}
Here $T_e=L+\partial_e^2$, and $u$ is real even for complex $v$.
Every explicit normal derivative on the right is accompanied by a
factor of $u$ or $c$. Thus \eqref{trsp:uc} compensates for precisely
the derivatives that lack a tangential gain in \eqref{tan:desired}.

Subtract the value of the translated ratio at $y=x$ by setting
\[
 p_x(v)=\frac{P(x+hve)}{P(x)},\qquad
 \mathcal R_v(x,y)=\frac{(\mathcal E_v P)(y)}{P(x)}-p_x(v).
\]
This residual vanishes on the diagonal. The two powers needed for the
sign comparison satisfy the following derivative bound.

\begin{lemma}[Displaced residual derivatives]\label{lem:composition}
Under the hypotheses of Proposition~\ref{prop:transport}, choose
$X_T,r,\Xi$ as in Lemma~\ref{lem:tangent}. For every $x\in X_T$, every
$v\in\C$ with $|v|\le16T$, and $i\in\{2,4\}$,
\begin{equation}\label{trsp:composition}
 |J_{j,l}(\mathcal R_v^i)|\le(C/a)^N\qquad(1\le N=j+2l\le4m),
\end{equation}
uniformly in $x$ and $v$.
\end{lemma}

\begin{proof}
Expand the product using \eqref{trsp:chain}. Apart from the constants
$p_x(v)$, each factor
involving $P$ has the form
\begin{equation}\label{trsp:factor}
 \frac{1}{P(x)}\mathcal E_v
   \big[(h\Pi\nabla)^k(h\partial_e)^p(h^2T_e)^sP\big].
\end{equation}
At $y=x$, expand this tensor in powers of $hv$ along $e$. The term
of order $i'$ has $k$ projected slots among $k+p+i'$ spatial slots
and $s$ powers of $T_e$. Since terms of spatial order above $d$
vanish, \eqref{tan:desired} bounds the norm of \eqref{trsp:factor} by
\[
 3a^{-k-2s}(h/b)^{k+p+2s}
       \sum_{i'\ge0}\frac{(|v|h/b)^{i'}}{i'!}
       \le 3e^{16/C_1}a^{-k-2s}.
\]
Taking $k=p=s=0$ also bounds $|p_x(v)|$ by $3e^{16/C_1}$.

At derivative orders as high as $64d^2$, a factorial bound on the
number of terms would overwhelm the gain $a^{-N}$. We therefore
count separately the differentiations falling on $u$ or $c$, where
\eqref{trsp:uc} gives the stronger factor $\omega$ per order.
These factors are scaled derivatives $h^{j'+2l'}\nabla^{j'}L^{l'}$
of $u$ or $c$.
The product rule for $h^2L$ either acts on one factor or contracts
two $h\nabla$ derivatives on distinct factors with coefficient $-2$.
Moving $h^2 L$ past $j'$ spatial derivatives produces the scalar
correction $-j'h^2$. In \eqref{trsp:factor}, moving $h^2T_e$ to the
right of the spatial derivatives produces $-(k+p)h^2$.

For each term let $N_P$ be the sum of $k+2s$ in \eqref{trsp:factor},
let $N_u,N_c$ count all $u,c$ factors, including differentiated ones,
and let $N_D$ be the sum of their $j'+2l'$. Let $N_s$ count the
scalar corrections. The two identities in \eqref{trsp:chain} increase the
following total by one and two respectively, so
\begin{equation}\label{trsp:count}
 N=N_P+N_u+2N_c+N_D+2N_s.
\end{equation}
Indeed, applying $h\nabla$ to \eqref{trsp:factor} via \eqref{trsp:chain}
raises $N_P$ by $1$ in the first term and $N_u$ by $1$ in the second.
Likewise, the four terms of $h^2L$ on \eqref{trsp:factor} raise
$(N_P,N_u,N_c)$ by $(2,0,0)$ (or $N_s$ by $1$ on commuting $h^2T_e$),
$(0,0,1)$, $(1,1,0)$, and $(0,2,0)$. Differentiating an existing $u$ or
$c$ factor leaves $N_u,N_c$ fixed and raises $N_D$ by $1$ under
$h\nabla$ and by $2$ (or $N_s$ by $1$) under $h^2L$. Each cross term of
$h^2L$ applies $h\nabla$ to two distinct factors.
Since $u(x)=0$, every term nonzero at $y=x$ satisfies $N_D\ge N_u$.
Each new $u$ or $c$ comes with a normal derivative on the corresponding
factor \eqref{trsp:factor}, and this derivative persists in all
subsequent steps. Each of the at most four factors of the form
\eqref{trsp:factor} permits at most $d$ such derivatives, so at
every stage a surviving term contains at most $4d$ factors of type
$u,c$.

The sum of absolute coefficients for any fixed counts is bounded by
$C^N d^{N_D+2N_s}$. At each step the operation and the type of factor
admit only a bounded number of choices. There are at most four
$P$-factors to choose from. Choosing a factor of type $u,c$ allows up
to $4d$ possibilities but increases $N_D$ by at least one unless we
take a scalar correction. In a cross term we count the choices for
the two derivatives separately. For a scalar correction, both the
number of available factors and the absolute value of the integer
coefficient are at most $Cd$, since $u,c$ have degree at most $2d$
and $k+p\le d$ for a surviving factor. This accounts for the exponent
$N_D+2N_s$, with the sequences of operation types absorbed into $C^N$.

The contractions introduce no dependence on dimension. Every
contracted index joins distinct factors, with $|u|^2$ regarded as a
contraction of two copies of $u$. Merging two factors and contracting
all their shared indices at once gives a tensor whose Hilbert norm
is at most the product of the two norms by Cauchy--Schwarz. Iterating
this step bounds the full contraction by the product of all the norms.

By \eqref{trsp:uc} the contribution for these counts is thus at most
\[
 C^N a^{-N_P}(d\omega)^{N_D}
                       \omega^{N_c}(dh)^{2N_s}.
\]
Since $d\omega\le a^{-2}$ and $dh\le a^{-1}$, the exponent of
$a^{-1}$ is at least $N_P+2N_D+2N_c+2N_s\ge N$ by
\eqref{trsp:count} and $N_D\ge N_u$. Absorbing the at most
$(N+1)^5$ choices of counts into $C^N$ yields \eqref{trsp:composition}.
\end{proof}

\subsection{Kernel estimates for the displaced polynomial}

Fix $\rho=\mu$ or $\gamma$. Denote by $\mathcal K_\rho(F)$ the operator
from $L^2(\rho)$ to $L^2(\gamma)$ with kernel
$1_{X_T}(x)K_*(x,y)F(x,y)$, and use $\|\cdot\|$ for its operator norm.
We need three estimates. The first controls the residual for fixed
$v$, the second lets us localize both ratios near $1$, and the third
will give the decay $T^{-4}$ away from $|t|\lesssim T$.
\begin{align}
 \sup_{|v|\le16T}\|\mathcal K_\rho(\mathcal R_v^i)\|
    &\lesssim a^{-1} &&(i=2,4),\label{trsp:fixed}\\
 \|\mathcal K_\rho((z-1)^i)\|
    &\lesssim a^{-1} &&(z=\beta,\zeta,\ i=1,2),\label{trsp:ratios}\\
 \|\mathcal K_\rho(t^4)\|&\lesssim 1 .\label{trsp:fourth}
\end{align}
The choice $m=16d^2$ accommodates all the $y$-degrees here.
Both $t$ and $\beta$ have degree at most $2d$, while
$q=|B\nabla A-A\nabla B|^2$ has degree at most $8d$.
Composing $P$ with the displacement gives degree at most $2d^2$,
so $\mathcal R_v^4$ has degree at most $8d^2$.
Since $m\le M/16$ and $m\le16d^2$, we may apply the Newton expansion
of Lemma~\ref{lem:normal}. At each index $0\le k\le2m$, the expansion
of $\mathcal K_\rho(F)$ contains at most $3^k$ terms, each with
operator norm bounded by \eqref{loc:normalcost}, namely
\begin{equation}\label{trsp:newton}
 C^k D^{(k-4)_+}(m/M)^w
             \sup_{x\in X_T}|J_{j,l}F|,\qquad w=k-j-l\ge0 .
\end{equation}
Here $N=j+2l\le2k\le4m$ and $N+w\ge k$. Since every $F$ in
\eqref{trsp:fixed}--\eqref{trsp:fourth} vanishes at $y=x$, the
term at $k=0$ drops out. For \eqref{trsp:fixed}, combining
Lemma~\ref{lem:composition} with $m/M\le a^{-1}$ bounds the sum by
$\sum_{k\ge1}(C/a)^k D^{(k-4)_+}\lesssim a^{-1}$.

For \eqref{trsp:ratios} and \eqref{trsp:fourth}, the same product
rule now involves at most four factors, with no new factors created.
A scalar correction has size at most $8dh^2\le\omega^2$, so
\eqref{trsp:small} gives $|J_{j,l}((z-1)^i)|\le C^N\omega^N$.
Since $\omega\le a^{-1}$, the preceding sum also bounds the norms
in \eqref{trsp:ratios}.

The fourth power in \eqref{trsp:fourth} matches the four orders in
\eqref{trsp:newton} that are free of $D$. All four copies of $t$
must be differentiated for a term to survive at $y=x$. Hence
$J_{j,l}(t^4)$ vanishes for $N<4$ and has norm at most
$C^N\omega^{N-4}$ otherwise. The terms with $k\le4$ in
\eqref{trsp:newton} are therefore bounded by an absolute constant.
For $k>4$, the inequality $(N-4)+w\ge k-4$ bounds the remaining
sum by $\sum_{k>4}C^k(D/a)^{k-4}\lesssim1$, as required in
\eqref{trsp:fourth}.

\subsection{Substitution via Schur multipliers}

The uniform bound in \eqref{trsp:fixed} is for a single value of
$v$ throughout the kernel. To substitute $v=t_x(y)$ we will expand
in powers of $v$ and bound the Schur norms of the corresponding
powers of $t_x(y)$ after localization. The key feature of
\eqref{jets:ratios} is that both $\log\beta$ and $\Phi(y)-\Phi(x)$
are differences of a column function and a row function.

The Schur norm of a multiplier is the least constant by which
multiplying a kernel can increase its $L^2(\rho)\to L^2(\gamma)$
operator norm. For $f(x)g(y)$ this is at most
$\|f\|_\infty\|g\|_\infty$. More generally, consider a multiplier
$F_x(U(y)-V(x))$ with $U,V$ taking values in $\R^k$. Suppose Fourier
inversion holds pointwise and the Fourier transforms are jointly
measurable with $|\widehat F_x(\lambda)|\le A_0(\lambda)$ for all
rows and some integrable $A_0$. Since each Fourier phase separates
into two factors of modulus one and the coefficient depends only
on the row, the Schur norm is at most
\begin{equation}\label{trsp:schur}
                   C_k\int_{\R^k} A_0(\lambda)\,d\lambda .
\end{equation}

This Fourier argument also works when $\rho$ has atoms. Each kernel in
\eqref{trsp:fixed}--\eqref{trsp:fourth} is a polynomial in $y$ of
degree at most $M/2+m\le M$. Its coefficients in a real orthonormal
basis of $\Pi_M$ for $\rho$ are the images of the basis vectors under
the bounded operator. Thus the kernel belongs to
$L^2(\gamma\otimes\rho)$, as do finite linear combinations and
products with bounded multipliers. In a matrix coefficient against
$g\in L^2(\gamma)$ and $f\in L^2(\rho)$, Cauchy--Schwarz makes the
product of the kernel with $\overline{g(x)}f(y)$ integrable.
The envelope $A_0$ then justifies interchanging Fourier and spatial
integrals by Fubini's theorem.

For $k=1,2$ and fixed compact support, uniform bounds on derivatives
through order four suffice. Applying $(1-\Delta)^2$ gives an envelope
$C(1+|\lambda|^2)^{-2}$ in both cases. The same argument applies to
smooth functions with uniform $L^1$ bounds on the function and its
derivatives through order four.

First restrict to pairs for which $|Z(x)|$ and $|Z(y)|$ are
comparable. Choose a smooth $\psi$ supported in $[1/2,2]$, equal
to one near one, and set $\Psi=\psi(\beta)\psi(\zeta)$. The part
outside this cutoff satisfies
\begin{equation}\label{trsp:restriction}
 \|\mathcal K_\rho(1-\Psi)\|\lesssim a^{-1}.
\end{equation}
To see how \eqref{trsp:ratios} controls this part, write for
$z=\beta,\zeta$
\[
 1-\psi(z)=(1-z)(1-\psi(z))
             +(1-z)^2\frac{z(1-\psi(z))}{(1-z)^2},
\]
with the quotient set to zero near $1$. Using both powers of $1-z$
keeps the coefficients regular at both ends of the logarithmic
scale. For $z>0$ the first coefficient is a constant plus a smooth
compactly supported function of $\log z$, while the second and its
derivatives decay exponentially at both ends. Each $\log z$ is a
difference of a column and a row function. On the separate column set
$\{\zeta=0\}$ the two coefficients are $1,0$. Expanding
$1-\Psi=(1-\psi(\beta))+\psi(\beta)(1-\psi(\zeta))$ now yields
\eqref{trsp:restriction} by \eqref{trsp:ratios} and \eqref{trsp:schur}.

On the support of $\Psi$,
\[
 \frac{|Z(y)|}{|Z(x)|}=\frac{\sqrt\zeta}{\beta^2}
           \in[1/(4\sqrt2),4\sqrt2] .
\]
Group the rows by $L_0\le |Z(x)|<2L_0$ for $L_0\in 2^\Z$.
For kernels retaining the factor $\Psi$, it suffices to obtain a
uniform bound on each such group. The row sets are disjoint, while
the corresponding column sets
$\{L_0/(4\sqrt2)\le|Z(y)|\le8\sqrt2 L_0\}$ have overlap at most
seven. Summing the squared norms of the restricted inputs therefore
increases the operator norm bound by at most $\sqrt7$.

On a fixed row group, keeping the notation for the restricted
operator, put
\[
 \alpha_x=\frac{L_0}{|Z(x)|}\in(1/2,1],\qquad
 w=\frac{\Phi(y)-\Phi(x)}{hL_0T},\qquad t=T\alpha_x\beta w .
\]
The common scale $L_0$ makes $w$ a difference of a column and a row
function. Choose a smooth $\chi$ supported in $[-2,2]$ and equal to
one near zero. The fourth-power estimate \eqref{trsp:fourth} gives
\begin{equation}\label{trsp:cut}
 \|\mathcal K_\rho(\Psi(1-\chi(w)))\|\lesssim T^{-4}.
\end{equation}
Here the multiplier applied to the kernel in \eqref{trsp:fourth} is
\[
 T^{-4}\alpha_x^{-4}\beta^{-4}\Psi\frac{1-\chi(w)}{w^4}.
\]
Its Schur norm is $O(T^{-4})$ by \eqref{trsp:schur}, since the
quotient and its derivatives are integrable, $\beta^{-4}\psi(\beta)$
is smooth of compact support in $\log\beta$, and $\alpha_x^{-4}\le16$.

It remains to make the substitution where $\Psi\chi(w)$ is supported.
There $|t|\le4T$, well inside the disc $|v|\le16T$ of
\eqref{trsp:fixed}. For $i=2,4$, the operator is a polynomial of
degree at most $4d$ in $v$. Write
\[
 \mathcal K_\rho(\mathcal R_v^i)=
      \sum_{j=0}^{4d} B_j\big(v/(16T)\big)^j .
\]
Discrete Fourier inversion at the $N_0=4d+1$ roots of unity gives
\[
 B_j=\frac{1}{N_0}\sum_{\xi^{N_0}=1}\xi^{-j}
                     \mathcal K_\rho(\mathcal R_{16T\xi}^i)
       \qquad(0\le j<N_0).
\]
The formula holds pointwise for the kernels, and the normalization by
$N_0$ gives $\|B_j\|\lesssim a^{-1}$ uniformly by \eqref{trsp:fixed}.
To reassemble the coefficients at $v=t$, multiply the kernel of
$B_j$ by
\[
 \Psi\chi(w)\big(t/(16T)\big)^j
   =\Psi\chi(w)(\alpha_x\beta w/16)^j .
\]
After separating $\psi(\zeta)$ and $\alpha_x^j$, the remaining
function of $(\log\beta,w)$ has fixed compact support. Since
$|\beta w|\le4$ there, its derivatives through order four are bounded
by $C(1+j)^4 4^{-j}$. By \eqref{trsp:schur} with $k=2$, the same
bound holds for the Schur norm. The geometric decay makes the sum
over $j$ bounded independently of $d$. At $v=t_x(y)$ the displacement
vanishes, so with
\[
 p=p_x(t),\qquad \mathcal R_t(x,y)=P(y)/P(x)-p
\]
we obtain
\begin{equation}\label{trsp:restored}
 \|\mathcal K_\rho(\Psi\chi(w)\mathcal R_t^i)\|\lesssim a^{-1}
                       \qquad(i=2,4).
\end{equation}

\subsection{From polynomial ratios to threshold discrepancies}

\begin{proof}[Proof of Proposition~\ref{prop:transport}]
The normal ratio $p=p_x(t)$ stays positive on the support of
$\Psi\chi(w)$, so a sign change forces the residual $\mathcal R_t$
to have magnitude at least $p$. To make this quantitative, note that
$p_x(0)=1$ and Lemma~\ref{lem:tangent} bounds the coefficient of
$z^j$ in $p_x(Tz)$ by $3C_1^{-j}/j!$ in absolute value.
The support of $\psi(\beta)\chi(w)$ in $(\log\beta,w)$ lies in
$[-\log2,\log2]\times[-2,2]$. On a fixed slightly larger rectangle
we still have $|\alpha_x\beta w|\le8$.
Since $t=T\alpha_x\beta w$, the choice $C_1=128$ gives
$|p-1|\le3(e^{8/C_1}-1)\le1/4$, hence $p\ge3/4$ for real arguments
there. The same coefficient bounds control all derivatives of $p$
through order four in the two variables, uniformly in $x$.

A pointwise lower bound on $|\mathcal R_t|$ alone would not permit
division in operator norm. We use both powers in \eqref{trsp:restored}
to express the sign discrepancy with bounded Schur multipliers.
Split the rows according to the sign of $P(x)$ and the columns
according to positive, negative and zero values of $P(y)$.
On opposite nonzero signs put $z=|P(y)/P(x)|/p$.
Then $\mathcal R_t=-p(1+z)$ and
\begin{equation}\label{trsp:identity}
 \begin{split}
 1&=\mathcal R_t^2p^{-2}+\mathcal R_t^4p^{-4}F(\log z),\\
 F(v)&=(1+e^v)^{-4}-(1+e^v)^{-2}.
 \end{split}
\end{equation}
The subtraction defining $F$ cancels the constant at $-\infty$,
so $F$ and all its derivatives decay exponentially at both ends.
To bound the two coefficients in \eqref{trsp:identity}, multiply
the powers of $p$ by a smooth cutoff supported inside the enlarged
rectangle and equal to one on the smaller rectangle, then extend
by zero. For $p^{-2}$, \eqref{trsp:schur} applies directly.
For $p^{-4}F(\log z)$, Fourier inversion gives an integral with
factors
\[
 |P(y)|^{\mathrm i\lambda}|P(x)|^{-\mathrm i\lambda}
 \,p^{-4-\mathrm i\lambda}.
\]
The first two factors separate and have modulus one. With the smooth
cutoff, the last factor has derivatives through order four bounded by
$C(1+|\lambda|)^4$ in $(\log\beta,w)$, and hence the same bound on
its Schur norm by \eqref{trsp:schur}. This bound is integrable against
$|\widehat F(\lambda)|\,d\lambda$ since $F,F^{(6)}\in L^1(\R)$.
For $P(y)=0$ the first term of \eqref{trsp:identity} alone equals
one, so these columns require no logarithm.

The difference $s_y-s_x$ vanishes on equal nonzero signs and has
Schur norm at most two on every block, including the zero columns
with arbitrary tie values. Applying \eqref{trsp:identity} to
\eqref{trsp:restored} therefore bounds the operator with kernel
factor $\Psi\chi(w)(s_y-s_x)$ by $Ca^{-1}$. Adding \eqref{trsp:cut},
summing the row groups by bounded overlap and finally using
\eqref{trsp:restriction} yields
\[
 \|1_{X_T}D_\rho\|\lesssim a^{-1}+T^{-4}\lesssim T^{-4}.
\]
The last inequality uses $a=D^{12}$ and $T\le4D$, while
Lemma~\ref{lem:tangent} gives $\gamma(E\setminus X_T)\lesssim Tdh$.
\end{proof}

\section{Moment comparison and polynomial sandwiching}\label{sec:assembly}

\subsection{A self-adjoint comparison on Gaussian space}

The identity $(\mu-\gamma)s=\langle 1,D_\mu 1\rangle_\gamma$
expresses the discrepancy in terms of the operator estimated by
waves and transport. On the set $E=\{|a_*|\le1/2\}$ from
Section~\ref{sec:localization}, both methods leave an exceptional
set $F\subseteq E$ of Gaussian outputs. There the bound
$\|D_\mu\|\le 2$ gives
$|\langle 1_F,D_\mu 1\rangle_\gamma|\le 2\sqrt{\gamma(F)}$.
We introduce a second Gaussian variable so that we can use the
stronger estimate whenever either variable lies in $E\setminus F$.
The contribution from $F\times F$ will then be $O(\gamma(F))$.

Write $K_\rho=K_{*,\rho}$ for $\rho\in\{\gamma,\mu\}$ and let $M_s$
denote multiplication by $s$ on either space. The polynomial
$Q=K_\gamma s$ is independent of the values assigned to $s$ on
$\{P=0\}$, since this set is Gaussian null. For each $f\in L^2(\gamma)$,
$K_\rho^*f$ is the same polynomial $K_\gamma f$ evaluated under $\rho$.
Products of two such polynomials have degree at most $2M$, so moment
matching gives $K_\mu K_\mu^*=K_\gamma K_\gamma^*$.

Insert the sign between the two factors and consider the self-adjoint
operator on $L^2(\gamma)$
\[
        S=K_\mu M_s K_\mu^*-K_\gamma M_s K_\gamma^* .
\]
Since $K_\rho^*1=1$ and $D_\rho=K_\rho M_s-M_sK_\rho$, the terms
$M_sK_\rho K_\rho^*$ cancel in the difference, giving
\begin{equation}\label{asm:id}
  \langle1,S1\rangle_\gamma=(\mu-\gamma)s,\qquad
  S=D_\mu K_\mu^*-D_\gamma K_\gamma^*,\qquad
  D_\rho^*1=s-Q .
\end{equation}
Thus the same localized estimates for $D_\rho$ control the mean
discrepancy and the approximation error under each law.

Recall that $\Delta_*=dDh$. For $M\ge C d^2$, apply
\eqref{loc:outside} with $f=K_\rho^*1$ and $f=K_\rho^*1_E$.
In the first case $\|\theta_* f\|_{2,\rho}=\|\theta_*\|_{2,\rho}$,
and in the second $\|\theta_* f\|_{2,\rho}\le\sqrt{\gamma(E)}$
by contractivity. Both are $O(\sqrt{\Delta_*})$ by \eqref{loc:mass},
so
\[
 |\langle 1_{E^c},S1\rangle_\gamma|+
 |\langle 1_{E^c},S1_E\rangle_\gamma|
           \lesssim D^{-2}\Delta_* .
\]
Self-adjointness allows us to interchange the two indicators in the
second term. Applying \eqref{loc:outside} also by duality to
$D_\rho^*1_{E^c}$, we obtain
\begin{equation}\label{asm:restrict}
 \begin{aligned}
  \big|(\mu-\gamma)s-\langle1_E,S1_E\rangle_\gamma\big|
    &\lesssim D^{-2}\Delta_*,\\
  \|s-Q-D_\rho^*1_E\|_{2,\rho}
    &\lesssim D^{-2}\sqrt{\Delta_*}.
 \end{aligned}
\end{equation}

For a finite measurable partition $E=\bigsqcup_j E_j$, put
\[
 m_j=\gamma(E_j),\qquad
 b_j=\max_{\rho\in\{\mu,\gamma\}}
       \|1_{E_j}D_\rho\|_{L^2(\rho)\to L^2(\gamma)} .
\]
In the pairing of $1_{E_i}$ with $S1_{E_j}$, each summand
$D_\rho K_\rho^*$ in \eqref{asm:id} contributes at most
$b_i\sqrt{m_i m_j}$ in absolute value because
$\|K_\rho^*1_{E_j}\|_{2,\rho}\le\sqrt{m_j}$. Interchanging $i$ and $j$
lets us use the better of the two bounds. For the approximation error
we sum the norms of $D_\rho^*1_{E_j}$ directly. The resulting estimates are
\begin{align}
 |\langle1_{E_i},S1_{E_j}\rangle_\gamma|
      &\le 2\min\{b_i,b_j\}\sqrt{m_i m_j},\label{asm:pair}\\
 \|D_\rho^*1_E\|_{2,\rho}
      &\le\sum_j b_j\sqrt{m_j}.\label{asm:sum}
\end{align}

\begin{lemma}[Partition reduction]\label{lem:aggregate}
Suppose $\mu$ matches $\gamma$ through degree $2M$ and $M$ satisfies
the hypothesis of Lemma~\ref{lem:localization}, with
$E=\{|a_*|\le1/2\}$, $\Delta_*=dDh$ and $Q=K_{*,\gamma}s$. For every
finite measurable partition $E=\bigsqcup_j E_j$, with $m_j$ and $b_j$
as defined above,
\begin{equation}\label{asm:aggregate}
 \mathcal E_\mu(s,Q)
 \lesssim D^{-2}\Delta_*+
              \left(\sum_j\sqrt{b_jm_j}\right)^2 .
\end{equation}
\end{lemma}

\begin{proof}
Summing \eqref{asm:pair} over $i,j$ with
$\min\{b_i,b_j\}\le\sqrt{b_i b_j}$ bounds
$|\langle1_E,S1_E\rangle_\gamma|$ by
$2(\sum_j\sqrt{b_j m_j})^2$. In \eqref{asm:sum} use
$b_j\le\sqrt{2b_j}$ since $\|D_\rho\|\le2$. Squaring the norm bounds
and including the errors from \eqref{asm:restrict} yields
\eqref{asm:aggregate}.
\end{proof}

\subsection{The bounds at intermediate and high moment orders}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $C_{\mathrm{loc}}$ be the constant in Lemma~\ref{lem:localization}.
Choose $C_0\ge C_{\mathrm{loc}}$ in \eqref{main:sharp} large enough for
Proposition~\ref{prop:transport}. Theorem~\ref{thm:fixed} supplies
the constant branch of \eqref{main:all} and covers $M<C_{\mathrm{loc}}d^2$,
since $D/\sqrt{\log(eD)}\ge1$. For bounded $d$, \eqref{loc:broad}
gives both rates after adjusting the absolute constants. We may
therefore assume that $d$ is sufficiently large and $M\ge C_{\mathrm{loc}}d^2$.

\emph{Intermediate orders.}
If $M<C_0d^5D^{480}$, then
$\log M\le\log C_0+5\log d+480\log D\le D^4$ for sufficiently large $d$.
Proposition~\ref{prop:waves} therefore applies. Its set $X$ splits
$E$ into two parts. On $E\setminus X$ we can use $\|D_\rho\|\le2$
because \eqref{wv:goal} already bounds the measure at the desired scale,
\[
 \gamma(E\setminus X)\le\gamma(X^c)\lesssim\delta
    \asymp \frac{\Delta_*}{\sqrt{\log(eD)}} .
\]
On $E\cap X$ the operator norm is $O(D^{-1/4})$, so the measure
bound $O(\Delta_*)$ from \eqref{loc:mass} suffices. Applying
Lemma~\ref{lem:aggregate} gives
\[
 \mathcal E_\mu(s,Q)
 \lesssim \delta+D^{-1/4}\Delta_*
 \lesssim \frac{dDh}{\sqrt{\log(eD)}} .
\]

\emph{High orders.}
Suppose $M\ge C_0d^5D^{480}$. Proposition~\ref{prop:transport}
allows an exceptional set of measure $O(Tdh)$ in exchange for an
operator bound $O(T^{-4})$ on the rest of $E$. The faster decay
of the operator norm suggests using all dyadic scales up to $D$.
We group points by the first such scale at which they leave $X_T$.

Let $N=\lceil\log_2 D\rceil$, set $Y_{-1}=E$, and define
\[
 Y_j=Y_{j-1}\cap X_{2^j},\qquad
 E_j=Y_{j-1}\setminus Y_j\quad(0\le j<N),\qquad E_N=Y_{N-1}.
\]
For $0\le j<N$, the scale $2^j$ lies in $[1,D)$ and
$E_j\subseteq E\setminus X_{2^j}$, so $m_j\lesssim 2^jdh$.
For the last part, $m_N\le\gamma(E)\lesssim dDh\le 2^Ndh$.
Every $E_j$ with $j\ge1$ lies in $X_{2^{j-1}}$, so the preceding
scale bounds its operator norm. Including $b_0\le2$, we obtain
\[
 m_j\lesssim 2^jdh,\qquad b_j\lesssim 2^{-4j}
               \qquad(0\le j\le N).
\]
Consequently the terms $\sqrt{b_jm_j}$ in \eqref{asm:aggregate}
decay geometrically, so Lemma~\ref{lem:aggregate} gives
\[
 \mathcal E_\mu(s,Q)
 \lesssim \frac{dh}{D}+dh\left(\sum_{j=0}^N2^{-3j/2}\right)^2
 \lesssim dh .
\]
This is \eqref{main:sharp} and also implies \eqref{main:all} in this
range, since $D/\sqrt{\log(eD)}\ge1$.
\end{proof}

\subsection{Polynomial sandwiching by moment duality}

\begin{proof}[Proof of Corollary~\ref{cor:pointwise}]
The comparison in Theorem~\ref{thm:main} holds for every law with
the prescribed moments. By varying the moments, we can turn such
an expectation bound into a polynomial majorant valid at every
point, including the zeros of $P$.

Let $v(x)$ list the nonconstant monomials of degree at most $2M$,
and let $\mathcal M$ be the convex set of vectors $\nu v$ for
probability laws $\nu$ with finite $2M$th moment. The Gaussian
moment vector $z_\gamma=\gamma v$ is interior to $\mathcal M$.
Otherwise a supporting hyperplane at $z_\gamma$, tested on point
masses, would give a nonzero vector $u$ with
$u\cdot(v(x)-z_\gamma)\ge0$ for every $x$. This polynomial has
Gaussian mean zero, so full support forces it to vanish identically,
contradicting linear independence of the monomials and the constant.

For any real Borel function $g$ with $|g(x)|\le C_g(1+|x|^{2M})$,
define
\[
    F_g(z)=\sup\{\nu g:\nu v=z\},\qquad z\in\mathcal M .
\]
Fixing $z$ fixes the integral of $|x|^{2M}$, so $F_g$ is finite.
Mixing laws shows that it is concave and thus admits a supergradient
$u_g$ at $z_\gamma$ by the supporting hyperplane theorem
\cite[Section~23]{Rockafellar}. Evaluating the affine upper bound
at the moment vector of a point mass gives
\[
 g(x)\le F_g(v(x))
 \le F_g(z_\gamma)+u_g\cdot(v(x)-z_\gamma)=:q_g(x).
\]
The polynomial $q_g$ has degree at most $2M$ and Gaussian mean
$F_g(z_\gamma)$.

The extreme choices at equality are $s_+=2\,1_{\{P\ge0\}}-1$ and
$s_-=2\,1_{\{P>0\}}-1$. Taking $p_+=q_{s_+}$ and $p_-=-q_{-s_-}$
bounds every admissible $s$ between $p_-$ and $p_+$. Since
$\gamma s_+=\gamma s_-$, Theorem~\ref{thm:main} gives
\[
 \gamma(p_+-p_-)=F_{s_+}(z_\gamma)+F_{-s_-}(z_\gamma)
 \le 2\eta .
\]
For the squared error, convexity in $s$ places the maximum at one
of the same two endpoints. Set
\[
          g=\max\{|s_+-Q|^2,|s_--Q|^2\},\qquad W=q_g .
\]
Choosing the maximizing endpoint measurably at each point gives an
admissible sign with squared error $g$, because $Q$ is common to all
choices. Hence $\gamma W=F_g(z_\gamma)\le\eta$, while $W$ bounds
the squared error pointwise for every choice.
\end{proof}

\subsection{Stability under approximate Gaussian moments}\label{sec:stability}

Let $(\psi_j)_{j\ge0}$ be the orthonormal Hermite polynomials for
$\mathcal N(0,1)$, with $\psi_0=1$, $\psi_1(t)=t$, and
$\sqrt j\,\psi_j(t)=t\psi_{j-1}(t)-\sqrt{j-1}\,\psi_{j-2}(t)$ for
$j\ge2$. For $\alpha\in\Z_{\ge0}^n$ with $|\alpha|\le M$, set
$\psi_\alpha(x)=\prod_{r=1}^n\psi_{\alpha_r}(x_r)$, so that the column
vector $\Psi_M(x)=(\psi_\alpha(x))_{|\alpha|\le M}$ of length
$\binom{n+M}{M}$ forms an orthonormal basis of $\Pi_M$ in
$L^2(\gamma)$. For a Borel probability measure $\mu$ on $\R^n$ with
finite $2M$th moments, define its \emph{degree-$M$ orthonormal Hermite
Gram matrix} by
\[
 G_\mu=\int_{\R^n}\Psi_M\Psi_M^\top\,d\mu .
\]
Exact moment matching through degree $2M$ is equivalent to $G_\mu=I$.

\begin{theorem}[Stability under approximate Gaussian moments]\label{thm:stability}
Let $P$ be a nonconstant real polynomial of degree $d\ge1$ on $\R^n$,
let $M\ge1$, and let $Q=K_{*,\gamma}(\sgn P)$ be the cutoff
\eqref{loc:cutoff}, so $Q=\chi_*(L)s$ for every Borel
$s\colon\R^n\to[-1,1]$ equal to $\sgn P$ off $\{P=0\}$. If $\mu$ is a
Borel probability measure on $\R^n$ with finite $2M$th moments and
$\|G_\mu-I\|_{\op}\le\xi\le1/2$, then for absolute constants $C,C_0$,
\begin{align*}
 \mathcal E_\mu(s,Q)&\le C\bigl(\xi+B_d(M)\bigr) &&\text{for all }M,\\
 \mathcal E_\mu(s,Q)&\le C(\xi+dh) &&\text{if }M\ge C_0 d^5 D^{480}.
\end{align*}
\end{theorem}

\begin{proof}
Write $\|\cdot\|_{\rho\to\gamma}$ for the operator norm from
$L^2(\rho)$ to $L^2(\gamma)$. Equip $\Pi_M$ with the $L^2(\gamma)$
inner product, and let $J\colon\Pi_M\to L^2(\mu)$ be the evaluation
map. In the orthonormal basis $\Psi_M$, the operator $J^*J$ has matrix
$G_\mu$, so $\|J^*J-I\|_{\op}=\|G_\mu-I\|_{\op}\le\xi$ and hence
\[
 (1-\xi)\|q\|_{2,\gamma}^2
 \le\|Jq\|_{2,\mu}^2
 \le(1+\xi)\|q\|_{2,\gamma}^2
 \qquad (q\in\Pi_M).
\]
Consequently $\|J\|=\|J^*\|\le\sqrt{1+\xi}\le\sqrt{3/2}$, and the same
bound holds entrywise on vector- or tensor-valued polynomials with
entries in $\Pi_M$. For $f\in L^2(\mu)$, setting $f^{[M]}=J^*f\in\Pi_M$
preserves $\langle q,f^{[M]}\rangle_\gamma=\langle q,f\rangle_\mu$ on
$\Pi_M$ with $\|f^{[M]}\|_{2,\gamma}\le\sqrt{1+\xi}\,\|f\|_{2,\mu}$.
Any integral operator whose kernel $T(x,y)$ has $y$-degree at most $M$
therefore satisfies $T_\mu=T_\gamma J^*$ and
\[
 \|T_\mu\|_{\mu\to\gamma}
 \le\sqrt{1+\xi}\,\|T_\gamma\|_{\gamma\to\gamma}.
\]

\emph{Transfer of operator estimates.}
In Lemma~\ref{lem:comm}, set $u=J^*(W^{-1}f)$ for $f\in L^2(\mu)$ and
$W\in\{B,BV\}$. At $j=0$ in \eqref{loc:weighted}, we have
$c_k(L)(T^\top q)\in\Pi_{M/2}\subseteq\Pi_M$, so the identity
\[
 \langle q,Tc_k(L)u\rangle_\gamma
 =\langle W^{-1}c_k(L)(T^\top q),f\rangle_\mu
\]
remains exact. Expanding via \eqref{loc:newton}--\eqref{loc:order} and
applying $J$ entrywise to $\nabla^{j'}c_{k,v}(L)q$ pulls out a common
factor $\sqrt{1+\xi}$ before the sum over $v$, leaving the constant
$C_*$ unchanged; the terms with $1\le j\le k$ involve only
$L^2(\gamma)$. Since $M/2+6d\le M$ for $M\ge C_2 d^2$ and the Schur
phases have unit modulus, both \eqref{loc:weighted} and
\eqref{loc:comm} hold for $\mu$ with an extra factor $\sqrt{1+\xi}$
whenever $M\ge C_2 d^2$.

In Section~\ref{sec:waves}, the factorization
$\mathcal P_{\mu,u}=\mathcal P_{\gamma,u}J^*$ transfers
Lemma~\ref{lem:exchange} and \eqref{wv:exchange} to $\mu$ with a factor
$\sqrt{1+\xi}$. In Proposition~\ref{prop:waves}, the set $X$, the
function $\phi_x$, and the estimates \eqref{wv:band}, \eqref{wv:short},
and \eqref{wv:decay} depend only on $P$ and $\gamma$. By
\eqref{wv:budget}, $\deg_y(Z\mathcal K)\le M$, so setting $q=J^*f$
preserves \eqref{wv:integrated} with a factor $\sqrt{1+\xi}$. Because
pointwise multiplication by any measurable function of modulus at most
one is contractive on both $L^2(\mu)$ and $L^2(\gamma)$, the Schur and
sign-splitting bounds persist.

Similarly, in Proposition~\ref{prop:transport}, the set $X_T$ and
Lemma~\ref{lem:composition} depend only on $P$ and $\gamma$, and each
kernel $T(x,y)=1_{X_T}(x)K_*(x,y)F(x,y)$ in
\eqref{trsp:fixed}--\eqref{trsp:fourth} has $y$-degree at most
$M/2+m\le M$, giving $\mathcal K_\mu(F)=\mathcal K_\gamma(F)J^*$.
Expanding
$T(x,y)=\sum_{|\alpha|\le M}(\mathcal K_\gamma(F)\psi_\alpha)(x)\psi_\alpha(y)$
and applying $J$ in the $y$ variable yields
\[
 \|T\|_{L^2(\gamma\otimes\mu)}
 \le\sqrt{1+\xi}\sum_{|\alpha|\le M}
    \|\mathcal K_\gamma(F)\psi_\alpha\|_{2,\gamma}
 <\infty,
\]
which justifies Fubini's theorem in \eqref{trsp:schur}. Since
unit-modulus phases preserve Schur norms, both
Propositions~\ref{prop:waves} and~\ref{prop:transport} hold for $\mu$
with the same sets $X$ and $X_T$ and an extra factor $\sqrt{1+\xi}$.

\emph{Localization and broad bounds.}
Write $K=K_\gamma=\chi_*(L)$, which is a self-adjoint contraction on
$L^2(\gamma)$ with range in $\Pi_M$. Then $K_\mu=KJ^*$ and
$K_\mu^*=JK$, so $\|K_\mu\|_{\mu\to\gamma}\le\sqrt{1+\xi}$ and
$\|D_\mu\|_{\mu\to\gamma}\le2\sqrt{1+\xi}$. Because $K1=1$ and $J1=1$,
the identities $K_\mu^*1=1$ and $D_\rho^*1=s-Q$ remain exact for
$\rho\in\{\gamma,\mu\}$, whereas $K_\mu 1-1=K(J^*J-I)1$ implies
$\|K_\mu 1-1\|_{2,\gamma}\le\xi$.

Let $C_{\mathrm{loc}}=C_2$ be the constant from
Lemma~\ref{lem:localization}, and suppose $M\ge C_{\mathrm{loc}}d^2$.
Put $A=\gamma\theta_*^2\lesssim\Delta_*$ and $B=\mu\theta_*^2$.
Testing $\mathcal C_{1,\mu}=a_*K_\mu-K_\mu a_*$ and
$[a_*^2,K_\mu]=a_*\mathcal C_{1,\mu}+\mathcal C_{1,\mu}a_*$ against $1$
with $K_\mu^*1=1$ yields
\begin{align*}
 \langle1,\mathcal C_{1,\mu}1\rangle_\gamma
   &=(\gamma-\mu)a_*+\langle a_*,K_\mu 1-1\rangle_\gamma,\\
 \langle1,[a_*^2,K_\mu]1\rangle_\gamma
   &=B-A+\langle a_*^2,K_\mu 1-1\rangle_\gamma .
\end{align*}
Since $\tau\lesssim D^{-1}$ and $|a_*|\le1$, applying \eqref{loc:comm}
at $p=1$ together with $\|K_\mu 1-1\|_{2,\gamma}\le\xi$ gives
\[
 |B-A|+|(\mu-\gamma)a_*|\le CD^{-1}\sqrt{AB}+2\xi .
\]
Using $CD^{-1}\sqrt{AB}\le B/2+C^2 A/(2D^2)$ yields
$B=\mu\theta_*^2\lesssim\Delta_*+\xi$ and therefore
$\mu(E)\le\frac43 B\lesssim\Delta_*+\xi$. Since $|s-a_*|\le\theta_*^2$
everywhere, it follows that
$|(\mu-\gamma)s|\le A+B+|(\mu-\gamma)a_*|\lesssim\Delta_*+\xi$.

Since \eqref{loc:comm} at $p=2$ holds for $\mu$ up to $\sqrt{1+\xi}$
and $\|\theta_*\|_{2,\gamma}\lesssim\sqrt{\Delta_*}$, the proof of
\eqref{loc:outside} transfers to $\mu$. Note that $\{P=0\}\subseteq E$;
partitioning $E^c$ by $\sgn P$ and the input into $\{P>0\}$,
$\{P<0\}$, and $\{P=0\}$ leaves four rectangles on which
$(a_*(x)-a_*(y))^2=(|a_*(x)|+|a_*(y)|)^2\ge1/4$. Since $K_*$ is a
finite linear combination of $\psi_\alpha(x)\psi_\alpha(y)$ in
$L^2(\gamma\otimes\rho)$ and $|s|\le1$ everywhere, Fubini's theorem
applies to
the Laplace integral in Lemma~\ref{lem:localization}, giving
\begin{equation}\label{stab:outside}
 |\langle 1_{E^c},D_\rho f\rangle_\gamma|
 \lesssim D^{-2}\sqrt{\Delta_*}\,\|\theta_* f\|_{2,\rho}
 \qquad (\rho\in\{\gamma,\mu\},\ f\in L^2(\rho)).
\end{equation}
Since $0\le\theta_*\le1$, duality yields
$\|D_\rho^*1_{E^c}\|_{2,\rho}\lesssim D^{-2}\sqrt{\Delta_*}$, so
\[
 \|s-Q\|_{2,\rho}
 \le\|D_\rho^*1_{E^c}\|_{2,\rho}+\|D_\rho^*1_E\|_{2,\rho}
 \lesssim\sqrt{\Delta_*}
\]
and hence $\mathcal E_\mu(s,Q)\lesssim\Delta_*+\xi$. For all $M\ge1$,
the bounds $\|Q\|_{2,\gamma}\le1$ and $\|Q\|_{2,\mu}\le\sqrt{3/2}$
also give $\mathcal E_\mu(s,Q)\le2+2(1+1)+2(1+3/2)=11$. When
$B_d(M)=1$, this constant bound covers the first estimate; when
$M<C_{\mathrm{loc}}d^2$, we have $dh>C_{\mathrm{loc}}^{-1/2}$ and
$B_d(M)\gtrsim1$, so it covers both. For bounded $d$ with
$M\ge C_{\mathrm{loc}}d^2$, we have $\Delta_*\asymp dh$, so the broad
bound $\mathcal E_\mu(s,Q)\lesssim\Delta_*+\xi$ already yields both
estimates of the theorem.

\emph{Self-adjoint comparison and dyadic assembly.}
Assume now that $d$ is sufficiently large and $M\ge C_{\mathrm{loc}}d^2$.
The self-adjoint operator $S=K_\mu M_s K_\mu^*-K_\gamma M_s K_\gamma^*$
on $L^2(\gamma)$ still obeys $\langle1,S1\rangle_\gamma=(\mu-\gamma)s$.
Substituting $K_\rho M_s=D_\rho+M_s K_\rho$ and
$K_\mu K_\mu^*-K_\gamma K_\gamma^*=K(J^*J-I)K$ yields
\[
 S=D_\mu K_\mu^*-D_\gamma K_\gamma^*+M_s K(J^*J-I)K,
\]
where $\|M_s K(J^*J-I)K\|_{\gamma\to\gamma}\le\xi$. By
self-adjointness,
\[
 (\mu-\gamma)s-\langle1_E,S1_E\rangle_\gamma
 =\langle1_{E^c},S1\rangle_\gamma+\langle1_{E^c},S1_E\rangle_\gamma .
\]
The perturbation term adds at most $2\xi$. For the remaining terms, we
apply \eqref{stab:outside} with $f=K_\rho^*1=1$ and with
$f=K_\rho^*1_E$, using
$\|\theta_*\|_{2,\rho}\lesssim\sqrt{\Delta_*+\xi}$ in the first case
and
$\|\theta_*K_\rho^*1_E\|_{2,\rho}\le\sqrt{1+\xi}\,\sqrt{\gamma(E)}\lesssim\sqrt{\Delta_*}$
in the second. Since $\sqrt{\Delta_*(\Delta_*+\xi)}\le\Delta_*+\xi/2$,
we obtain
\[
 \big|(\mu-\gamma)s-\langle1_E,S1_E\rangle_\gamma\big|
 \lesssim D^{-2}\Delta_*+\xi .
\]

For any finite measurable partition $E=\bigsqcup_j E_j$, put
$m_j=\gamma(E_j)$ and
$b_j=\max_{\rho\in\{\mu,\gamma\}}\|1_{E_j}D_\rho\|_{\rho\to\gamma}$.
Since $\|K_\gamma^*1_{E_j}\|_{2,\gamma}\le\sqrt{m_j}$ and
$\|K_\mu^*1_{E_j}\|_{2,\mu}\le\sqrt{1+\xi}\,\sqrt{m_j}$, we have
\[
 |\langle1_{E_i},S1_{E_j}\rangle_\gamma|
 \le\bigl((1+\sqrt{1+\xi})b_i+\xi\bigr)\sqrt{m_i m_j},
\]
and self-adjointness replaces $b_i$ by
$\min\{b_i,b_j\}\le\sqrt{b_i b_j}$. Summing over $i$ and $j$, applying
\eqref{asm:sum} with $b_j\le2\sqrt{1+\xi}$ so that
$b_j\lesssim\sqrt{b_j}$, and combining with
$\|D_\rho^*1_{E^c}\|_{2,\rho}^2\lesssim D^{-4}\Delta_*\le D^{-2}\Delta_*$
yields
\begin{equation}\label{stab:aggregate}
 \mathcal E_\mu(s,Q)\lesssim D^{-2}\Delta_*
 +\xi\Bigl(1+\Bigl(\sum_j\sqrt{m_j}\Bigr)^2\Bigr)
 +\Bigl(\sum_j\sqrt{b_j m_j}\Bigr)^2.
\end{equation}

Choose $C_0\ge\max\{1,C_{\mathrm{loc}}\}$ large enough for
Proposition~\ref{prop:transport}. When
$C_{\mathrm{loc}}d^2\le M<C_0 d^5 D^{480}$, reuse the partition
$E_1=E\setminus X$ and $E_2=E\cap X$ from the proof of
Theorem~\ref{thm:main}. Then
$(\sqrt{m_1}+\sqrt{m_2})^2\le2\gamma(E)\le2$, while
$m_1\lesssim\delta$, $b_1\le2\sqrt{1+\xi}$, $m_2\lesssim\Delta_*$, and
$b_2\lesssim D^{-1/4}$, so \eqref{stab:aggregate} together with
$\mathcal E_\mu(s,Q)\le11$ gives
$\mathcal E_\mu(s,Q)\lesssim\xi+B_d(M)$. When $M\ge C_0 d^5 D^{480}$,
reuse the dyadic partition $E_0,\dots,E_N$ with
$N=\lceil\log_2 D\rceil$ from Theorem~\ref{thm:main}, which satisfies
$m_j\lesssim2^j dh$ and $b_j\lesssim2^{-4j}$. Since $2^N<2D$ and
$Ddh=dD/\sqrt M\le C_0^{-1/2}d^{-3/2}D^{-239}\le1$, we obtain
\[
 \sum_{j=0}^N\sqrt{m_j}
 \lesssim\sqrt{dh}\sum_{j=0}^N 2^{j/2}
 \lesssim\sqrt{Ddh}\lesssim1,
 \qquad
 \sum_{j=0}^N\sqrt{b_j m_j}
 \lesssim\sqrt{dh}\sum_{j=0}^N 2^{-3j/2}
 \lesssim\sqrt{dh}.
\]
Substituting these bounds into \eqref{stab:aggregate} gives
$\mathcal E_\mu(s,Q)\lesssim\xi+dh$ and hence
$\mathcal E_\mu(s,Q)\lesssim\xi+B_d(M)$.
\end{proof}

Theorem~\ref{thm:stability} depends only on the dimension-free spectral
condition $\|G_\mu-I\|_{\op}\le\xi$. To connect this condition with
downstream algorithms that estimate raw monomial moments directly, such
as testable learning of polynomial threshold functions~\cite{STW}, we
record a sufficient entrywise tolerance.

\begin{corollary}[Sufficient raw-moment tolerance]\label{cor:raw-moments}
Let $\mu$ be a Borel probability measure on $\R^n$ with finite $2M$th
moments and $0\le\xi\le1/2$. If
\[
 \big|(\mu-\gamma)x^\kappa\big|\le\frac{\xi}{2^M\binom{n+M}{M}}
 \qquad (|\kappa|\le2M),
\]
then $\|G_\mu-I\|_{\op}\le\xi$, so Theorem~\ref{thm:stability} applies
to $\mu$.
\end{corollary}

\begin{proof}
Let $A_j$ be the $\ell^1$ sum of the monomial coefficients of $\psi_j$.
Then $A_0=A_1=1$, and the recurrence gives
$A_j\le j^{-1/2}A_{j-1}+\sqrt{1-1/j}\,A_{j-2}$ for $j\ge2$.
Cauchy--Schwarz yields $A_j^2\le A_{j-1}^2+A_{j-2}^2$, so
$A_j\le2^{j/2}$ by induction. Thus $\psi_\alpha$ has coefficient
$\ell^1$ sum at most $2^{|\alpha|/2}$, and $\psi_\alpha\psi_\beta$ has
coefficient $\ell^1$ sum at most $2^M$ whenever
$|\alpha|,|\beta|\le M$. Consequently,
\[
 |(G_\mu-I)_{\alpha,\beta}|
 =|(\mu-\gamma)(\psi_\alpha\psi_\beta)|
 \le\frac{\xi}{\binom{n+M}{M}}.
\]
Bounding $\|G_\mu-I\|_{\op}$ by the
Hilbert--Schmidt norm gives $\|G_\mu-I\|_{\op}\le\xi$.
\end{proof}

\begin{corollary}[Hermite projection, norm transfer, and zero sets]\label{cor:approx-projection}
Under Theorem~\ref{thm:stability}, let $\eta$ be either applicable
bound on $\mathcal E_\mu(s,Q)$ and $R=\Pi_{\le M}^\gamma s$. Then
$\mathcal E_\mu(s,R)\le2(1+\xi)\mathcal E_\mu(s,Q)\le3\eta$, every
$p\in\Pi_M$ satisfies
\[
 \big|\|s-p\|_{2,\mu}-\|s-p\|_{2,\gamma}\big|
 \le\sqrt{2\eta}+\xi\|p-Q\|_{2,\gamma},
\]
$\mu\{P=0\}\le\eta$, and strict and weak threshold probabilities differ
from their Gaussian values by at most $\eta/2$.
\end{corollary}

\begin{proof}
For $Q,R\in\Pi_M$, orthogonality and $\|J\|\le\sqrt{1+\xi}$ give
$\|Q-R\|_{2,\mu}^2\le(1+\xi)(\|s-Q\|_{2,\gamma}^2-\|s-R\|_{2,\gamma}^2)$.
Substituting into
$\|s-R\|_{2,\mu}^2\le2\|s-Q\|_{2,\mu}^2+2\|Q-R\|_{2,\mu}^2$ and adding
$|(\mu-\gamma)s|+\|s-R\|_{2,\gamma}^2$ yields
\[
 \mathcal E_\mu(s,R)
 \le2(1+\xi)\mathcal E_\mu(s,Q)-(1+2\xi)\|s-R\|_{2,\gamma}^2
 \le2(1+\xi)\mathcal E_\mu(s,Q)\le3\eta .
\]
For $r=p-Q\in\Pi_M$, the bound $\|J^*J-I\|_{\op}\le\xi$ gives
$\big|\|r\|_{2,\mu}^2-\|r\|_{2,\gamma}^2\big|\le\xi\|r\|_{2,\gamma}^2$.
When $r\ne0$, dividing by
$\|r\|_{2,\mu}+\|r\|_{2,\gamma}\ge\|r\|_{2,\gamma}$ yields
$\big|\|r\|_{2,\mu}-\|r\|_{2,\gamma}\big|\le\xi\|r\|_{2,\gamma}$, and
the inequality is trivial for $r=0$. Combining this with the reverse
triangle inequality and
$\|s-Q\|_{2,\mu}+\|s-Q\|_{2,\gamma}\le\sqrt{2\eta}$ proves the norm
transfer bound. The zero-set and threshold bounds follow as in
Corollary~\ref{cor:zeros}.
\end{proof}

\appendix
\section{The Gaussian divergence estimate}\label{app:divergence}

\begin{proof}[Proof of Lemma~\ref{lem:divergence}]
We use the adjoint identity
$\langle f,\delta Y\rangle_\gamma=\langle\nabla f,Y\rangle_\gamma$
and the commutation rule
$\partial_i\delta Y=Y_i+\delta(\partial_iY)$.
Applying the adjoint identity twice gives
\[
 \|\delta Y\|_2^2
   =\sum_i\langle Y_i+\delta(\partial_iY),Y_i\rangle_\gamma
   =\|Y\|_2^2+
       \sum_{i,j}\langle\partial_iY_j,\partial_jY_i\rangle_\gamma .
\]
Cauchy--Schwarz in the last sum yields \eqref{jets:divergence}.

For \eqref{jets:divp}, fix a power of two $p\ge2$ and write
$p'=p/(p-1)$. Following the rotation argument of Pisier~\cite{Pisier},
we will bound $\nabla(I+L)^{-1/2}$ on $L^{p'}(\gamma)$ and then apply
this bound twice. All the estimates below hold for functions with
values in any finite-dimensional real Hilbert space.

\smallskip
\noindent\emph{A circle estimate.}
On the circle with probability measure, let $\mathcal H_0$ be the
Hilbert transform with Fourier multiplier $-i\sgn k$ for $k\ne0$
and zero at $k=0$. We need only the linear growth in $p$ of its
$L^p$ norm. For a real trigonometric polynomial $f$, the square of
$f+i\mathcal H_0 f$ has only nonnegative frequencies and constant
term $(\int f)^2$. Comparing its real and imaginary parts gives
\[
 2\mathcal H_0(f\mathcal H_0 f)
          =(\mathcal H_0 f)^2-f^2+\Big(\int f\Big)^2 .
\]
Let $C_p$ be the supremum of the norm ratio over nonzero real
trigonometric polynomials. By H\"older's inequality,
$u=\|\mathcal H_0 f\|_{2p}/\|f\|_{2p}$ satisfies
$u^2\le2C_p u+2$. Since $C_2=1$ and $C_p\ge1$ by testing a cosine,
\[
 C_{2p}\le C_p+\sqrt{C_p^2+2}\le 2C_p+1 .
\]
Induction gives $C_p\lesssim p$. For a vector-valued polynomial,
project onto a standard Gaussian vector and integrate the scalar
inequality in the $p$th power. The same scalar Gaussian moment
occurs on both sides, giving the bound with no dimension factor.
Since $\mathcal H_0$ is skew-adjoint, duality gives the bound $Cp$
also on $L^{p'}$.

\smallskip
\noindent\emph{Gaussian rotations.}
For a polynomial $f$ and an independent standard Gaussian $y$,
the shifted Riesz transform $\mathcal R=\nabla(I+L)^{-1/2}$ satisfies
\[
 \mathcal R f(x)=\frac1{\sqrt\pi}\int_0^{\pi/2}
   \frac{\cos t}{\sqrt{-\log\cos t}}\,
       \E_y\big[y\otimes f(x\cos t+y\sin t)\big]\,dt .
\]
On Hermite level $i\ge1$, Gaussian integration by parts in $y$ gives
$\sin t\,(\cos t)^{i-1}\nabla f(x)$ for the inner expectation.
Substituting $s=-\log\cos t$ then gives the multiplier
$(i+1)^{-1/2}$ on $\nabla f$. Both sides vanish on constants.

Let $K(t)$ be the odd extension of the scalar kernel, including
$1/\sqrt\pi$, divided by two and set to zero for $\pi/2\le|t|\le\pi$.
Define
\[
 (\mathcal A F)(s)=\operatorname{p.v.}\int_{-\pi}^\pi K(t)F(s+t)\,dt.
\]
Near zero the extended kernel is a
constant times $1/t$ plus a bounded remainder, so it differs from
a multiple of $\cot(t/2)$ by an integrable function. The principal
value kernel $\cot(t/2)$ gives the circle Hilbert transform up to
normalization and sign, as one sees on each Fourier mode.
Thus $\mathcal A$ has $L^{p'}$ operator norm at most $Cp$.

Put $F_{x,y}(t)=f(x\cos t+y\sin t)$. This is a finite Fourier sum in
$t$ with polynomial coefficients in $x,y$, so the principal value
may be taken termwise before integration against $y$. Symmetry
under $y\mapsto-y$ gives
$\mathcal R f(x)=\E_y[y\otimes(\mathcal A F_{x,y})(0)]$.
Joint rotation of $x,y$ preserves their law and translates the angle.
Thus, with normalized angular measure,
\[
 \|(\mathcal A F_{x,y})(0)\|_{L^{p'}(x,y)}
  =\|\mathcal A F_{x,y}\|_{L^{p'}(x,y,t)}
  \le Cp\|F_{x,y}\|_{L^{p'}(x,y,t)}
  =Cp\|f\|_{p'} .
\]
The map $g\mapsto\E_y[y\otimes g]$ has norm at most $C\sqrt p$
from joint $L^{p'}$ to $L^{p'}$ in $x$. To see this by duality,
for a deterministic tensor $(w_i)_i$ use
\[
 \Big\|\sum_i y_iw_i\Big\|_{L^p(y)}
       \lesssim\sqrt p\Big(\sum_i|w_i|^2\Big)^{1/2}.
\]
This follows from the scalar Gaussian moment bound in each output
coordinate and the triangle inequality in $L^{p/2}$. Applying it
at each $x$ and integrating gives the stated norm bound. Hence
$\|\mathcal R f\|_{p'}\lesssim p^{3/2}\|f\|_{p'}$.

\smallskip
\noindent\emph{Duality.}
For an $\mathcal H$-valued polynomial $f$, put $f_0=(I+L)^{-1}f$.
Then
\[
 \nabla f_0=\mathcal R(I+L)^{-1/2}f,\qquad
 \nabla^2 f_0=\mathcal R\mathcal R
                         \sqrt{I-(I+L)^{-1}}\,f .
\]
For the second identity, on Hermite level $i\ge2$ the multiplier
on $\nabla^2 f$ is $\sqrt{i/(i+1)}/\sqrt{i(i+1)}=1/(i+1)$.
On levels zero and one both sides vanish.
The negative powers of $I+L$ above are contractions on $L^{p'}$
by integrating $e^{-tL}$ against the corresponding gamma probability
densities. The Hermite generating function gives
$e^{-tL}f(x)=\E_y f(e^{-t}x+\sqrt{1-e^{-2t}}\,y)$, so contractivity
of the semigroup follows from Jensen's inequality. The square root
has norm at most two by the absolute coefficient sum of the binomial
series for $\sqrt{1-z}$. Combining these bounds yields
\[
          \|\nabla f_0\|_{p'}+\|\nabla^2 f_0\|_{p'}
                  \lesssim p^3\|f\|_{p'} .
\]
Using $\nabla f=(L+2)\nabla f_0$ and Gaussian integration by parts,
\[
 \langle f,\delta Y\rangle_\gamma
     =2\langle\nabla f_0,Y\rangle_\gamma
             +\langle\nabla^2 f_0,\nabla Y\rangle_\gamma .
\]
H\"older's inequality now gives \eqref{jets:divp} by polynomial
density in $L^{p'}(\gamma)$. For this density, if an element of
$L^p(\gamma)$ annihilates the polynomials, the measure with that
density has an entire Fourier transform whose derivatives at the
origin all vanish. Fourier uniqueness forces the measure to be zero,
and the same argument applies componentwise.
\end{proof}

\section*{Use of AI and verification}
We used GPT-6.3 Astra both to explore different proof approaches and
to construct counterexamples to intermediate conjectures.
In the course of the investigation, we used Lean~4 to verify selected
auxiliary inequalities for the error in approximating the sign
function.

\end{document}